\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d0a0baeea52e81928449c007ed4e09b0bdb64034e392fe3366543f36067af6e8}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\Hil}{\mathcal H}
\newcommand{\Isom}[1]{\mathcal U(#1)}
\newcommand{\Bool}{\mathbb B}
\newcommand{\tru}{\mathsf T}
\newcommand{\fls}{\mathsf F}
\newcommand{\rad}{\mathrm r}
\newcommand{\Ex}{\mathbb E}
\newcommand{\had}{\odot}
\newcommand{\lle}{\preceq}
\newcommand{\lge}{\succeq}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diag}{diag}

\newcommand{\gk}[2]{\Gamma_{#1}(#2)}
\newcommand{\en}[2]{E_{#1}(#2)}
\newcommand{\ec}[2]{\mathcal C(#1,#2)}
\newcommand{\hK}[1]{h_{#1}}
\newcommand{\trunc}[2]{#1^{\le #2}}
\DeclareMathOperator{\Ent}{S}
\newcommand{\nml}{\eta}
\DeclareMathOperator{\breg}{br}
\newcommand{\ist}[1]{\rho_{#1}}
\newcommand{\str}[1]{T_{#1}}
\newcommand{\kp}[1]{K_{#1}}
\newcommand{\disc}[2]{D(#1,#2)}
\newcommand{\thc}{\vartheta}
\newcommand{\ctw}{c_{2}}
\newcommand{\lav}[2]{A_{#1,#2}}
\DeclareMathOperator{\lpr}{LP}
\DeclareMathOperator{\sw}{sw}
\newcommand{\WM}{\mathbb W}
\DeclareMathOperator{\se}{st}
\DeclareMathOperator{\wlk}{walk}
\DeclareMathOperator{\pwk}{pre}
\DeclareMathOperator{\swk}{suf}
\DeclareMathOperator{\nsg}{ns}
\newcommand{\bp}[1]{\beta_{#1}}
\newcommand{\pmat}[1]{P_{#1}}
\newcommand{\ml}[1]{L_{#1}}
\DeclareMathOperator{\Nc}{N}
\newcommand{\alst}{\alpha^{\ast}}
\newcommand{\swp}[2]{P_{#1#2}}
\newcommand{\Ham}[2]{H_{#1}(#2)}
\DeclareMathOperator{\pot}{\Phi}

\title{Spectral sparsification of Cayley graphs with logarithmically many generators}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Spectral sparsification of Cayley graphs}

\hypersetup{
  pdftitle={Spectral sparsification of Cayley graphs with logarithmically many generators},
  pdfauthor={Yifeng Li},
  pdfsubject={For every finite group G of order N >= 2, all s(1), ..., s(m) in G, all weights w(i) >= 0 and every epsilon in (0,1) there are weights w'(i) >= 0, zero where w(i) is zero and at most C ln N / epsilon\textasciicircum 2 of them nonzero, where C = 2\textasciicircum 76, that approximate the energies sum w(i) ||pi(s(i))v - v||\textasciicircum 2 within the factors 1 - epsilon and 1 + epsilon for every unitary representation pi of G on a complex Hilbert space and every vector v, and they can be chosen to do so for every function of negative type on G, these being exactly the functions g -> ||pi(g)v - v||\textasciicircum 2; a reweighting approximates the Laplacian of the weighted Cayley graph in the Loewner order if and only if it satisfies these inequalities for all pi and v; applied to the symmetric group this gives reweightings with at most C n ln n / epsilon\textasciicircum 2 terms of the Hamiltonians sum over i < j of w(i,j)(I - P(i,j)) on the n-fold tensor power of C\textasciicircum d, simultaneously for all d; the shares of the generators in the energies sum to at most 256 ln N even when every index has its own representation and vector; and for every m >= 2 there are m pairwise commuting Laplacians of perfect matchings with connectivity threshold 3 for which every (1 +- epsilon) reweighting has at least ln m / ln(2/(1 - epsilon)) nonzero weights},
  pdfkeywords={spectral sparsification, Cayley graphs, finite groups, unitary representations, functions of negative type, discrepancy, von Neumann entropy, quantum cut sparsifiers, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a finite group of order $N\ge2$, let $s_0,\dots,s_{m-1}\in G$, let $w_0,\dots,w_{m-1}\ge0$ and let
$0<\varepsilon<1$. We prove that there are weights $w'_i\ge0$, with $w'_i=0$ whenever $w_i=0$ and at most
$C\varepsilon^{-2}\ln N$ of them nonzero, where $C=2^{76}$, such that
\[
(1-\varepsilon)\sum_iw_i\nrm{\pi(s_i)v-v}^2\le\sum_iw'_i\nrm{\pi(s_i)v-v}^2\le(1+\varepsilon)\sum_iw_i\nrm{\pi(s_i)v-v}^2
\]
for every unitary representation $\pi$ of $G$ on a complex Hilbert space and every vector $v$. The weights
can be chosen so that the same inequalities hold for every function of negative type on $G$ in place of
$g\mapsto\nrm{\pi(g)v-v}^2$, and the functions of negative type on $G$ are exactly these functions $g\mapsto\nrm{\pi(g)v-v}^2$. A
reweighting approximates the Laplacian of the weighted Cayley graph within the factors $1\pm\varepsilon$ in
the Loewner order if and only if it satisfies these inequalities for all $\pi$ and $v$, and such
reweightings exist with the same bound on the support. For the symmetric group we obtain, for
every $n\ge2$ and all weights $w_{ij}\ge0$, a reweighting with at most $C\varepsilon^{-2}n\ln n$ nonzero
terms of the Hamiltonian $\sum_{i<j}w_{ij}(I-P_{ij})$ on $(\C^d)^{\otimes n}$, where $P_{ij}$ exchanges the
tensor factors $i$ and $j$, that approximates it within the factors $1\pm\varepsilon$ in the Loewner order
for all $d$ at once. For unitary representations $\pi_i$ of $G$ on complex Hilbert spaces and vectors $v_i$,
one for each $i$, we write $E_i=\sum_jw_j\nrm{\pi_i(s_j)v_i-v_i}^2$ and prove
\[
\sum_{i:\,E_i>0}\frac{w_i\nrm{\pi_i(s_i)v_i-v_i}^2}{E_i}\le256\ln N .
\]
For every $m\ge2$ we give $m$ pairwise commuting Laplacians of perfect matchings with connectivity
threshold $3$ for which every reweighting within the factors $1\pm\varepsilon$ has at least
$\ln m/\ln(2/(1-\varepsilon))$ nonzero weights. All results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $G$ be a finite group, let $s_0,\dots,s_{m-1}\in G$ and let $w_0,\dots,w_{m-1}\ge0$. For a unitary
representation $\pi$ of $G$ on a complex Hilbert space $\Hil$ and a vector $v\in\Hil$, the energy
$\sum_iw_i\nrm{\pi(s_i)v-v}^2$ measures how far the weighted generators move $v$. This paper is about
reweightings $w'$ with few nonzero entries that preserve all these energies within the factors
$1-\varepsilon$ and $1+\varepsilon$, for all representations at once. There are reweightings with the support bound
of \cref{thm:cayley} that approximate the Laplacians of the weighted Cayley graphs and Schreier graphs of $G$ in the
Loewner order (\cref{cor:loewner-representations}).

\subsection{Spectral sparsifiers of Cayley graphs}\label{sec:intro-context}

Batson, Spielman and Srivastava prove that for every $d>1$ every undirected weighted graph on $n$ vertices
with Laplacian $L$ has a reweighted subgraph with at most $\lceil d(n-1)\rceil$ edges whose Laplacian lies
between $L$ and $((\sqrt d+1)/(\sqrt d-1))^2L$ in the Loewner order \cite[Theorem~1.1,
p.~2]{BatsonSpielmanSrivastava2012}. For a Cayley graph one asks in addition that the sparsifier be a
Cayley graph of the same group, and one counts generators instead of edges. Hsieh, Lee, Mohanty,
Putterman and Zhang call $\mathrm{Cay}(G,\tilde S,\tilde w)$ a $(1\pm\varepsilon)$ spectral sparsifier of
$\mathrm{Cay}(G,S,w)$ if for every $x\in\R^G$ the weighted sum of $(x_u-x_v)^2$ over the edges of the
first graph lies between $1-\varepsilon$ and $1+\varepsilon$ times the same sum for the second
\cite[Definition~1.2]{HsiehLeeMohantyPuttermanZhang2026}. They observe that some abelian groups, such as
$\mathbb F_2^n$, need $\Omega(\log\card G)$ generators for a connected Cayley graph, so that sparsifying
the complete Cayley graph needs $\Omega(\log\card G)$ generators, and they ask, as the central open
question, whether $O(\log\card G/\varepsilon^2)$ reweighted generators always suffice
\cite[Remark~2.7, pp.~11--12]{HsiehLeeMohantyPuttermanZhang2026}. For random generators, Alon and Roichman
prove that for every $\delta\in(0,1)$ there is $c(\delta)>0$ such that for every group $G$ of order $n$
and a set $S$ of $c(\delta)\log_2n$ elements of $G$ chosen independently and uniformly at random, the
expected value of the second largest eigenvalue in absolute value of the normalised adjacency matrix of
the Cayley graph of $G$ with respect to $S\cup S^{-1}$ is less than $1-\delta$
\cite[Theorem~1]{AlonRoichman1994}.

Basu, Kothari, Liu and Meka study sparsification of sums of positive semidefinite matrices
$A_0,\dots,A_{r-1}$ through the connectivity parameter $\Nc(\alpha;A)$, the least integer such that every
set $T$ of at least that many indices contains an $i$ with $\alpha A_i\lle\sum_{j\in T\setminus\{i\}}A_j$,
and the connectivity threshold $N^*(A)=\Nc(\alst;A)$ with $\alst=(\sqrt{7/3}-1)/2$
\cite[Definitions~1.3 and~1.4, p.~5]{BasuKothariLiuMeka2026}. They ask whether, for every such family and
a constant $\varepsilon$ (they suggest $0.9$), every sum of matrices of the family can be sparsified to
$O(N^*(A))$ elements \cite[Question~1.12, p.~9]{BasuKothariLiuMeka2026}.

Basu, Brakensiek, Kothari and Putterman consider the quantum cut Hamiltonian of a weighted graph on $n$
vertices, the sum over the edges $\{i,j\}$ of the weighted two-qubit terms
$(\lvert01\rangle-\lvert10\rangle)(\langle01\rvert-\langle10\rvert)$ on the factors $i$ and $j$ of
$(\C^2)^{\otimes n}$, tensored with the identity, and call a reweighted subgraph an $\varepsilon$ quantum
cut sparsifier if its Hamiltonian lies between $1-\varepsilon$ and $1+\varepsilon$ times the original one
in the Loewner order \cite[Section~1 and Definition~1.1, pp.~3--4]{BasuBrakensiekKothariPutterman2026}.
They report that Basu, Brakensiek and Putterman ask whether quantum cut sparsifiers with
$\tilde O_\varepsilon(n)$ edges exist \cite[Section~1]{BasuBrakensiekKothariPutterman2026}, and state that
their Theorem~1.2 resolves Question~10.2 of \cite{BasuBrakensiekPutterman2026}
\cite[Section~9, p.~35]{BasuBrakensiekKothariPutterman2026}. For $i\ne j$
the term on the factors $i$ and $j$, tensored with the identity, equals $I-\swp ij$, where $\swp ij$
exchanges the tensor factors $i$ and $j$. So their Hamiltonian is $\Ham2w$, where for general $d$ we
consider the Hamiltonian $\Ham dw=\sum_{i<j}w_{ij}(I-\swp ij)$ on $(\C^d)^{\otimes n}$ of \cref{def:swap}.

For Cayley graphs and quantum cut Hamiltonians we work with functions of negative type on $G$
(\cref{def:negtype}): every energy $g\mapsto\nrm{\pi(g)v-v}^2$ is of negative type
(\cref{prop:negtype}(iii)), and we sparsify the energies of all functions of negative type
simultaneously.

\subsection{Main results}\label{sec:intro-results}

The conventions of \cref{sec:conventions} apply throughout: tuples are indexed from $0$,
$\supp w=\{i:w_i\ne0\}$, $\ln$ is the natural logarithm and $x/0=0$. A unitary representation of $G$ on a
complex Hilbert space $\Hil$ is a group homomorphism $\pi\colon G\to\Isom\Hil$.

\begin{theorem}[Logarithmic Cayley sparsifiers]\label{thm:cayley}
Let $G$ be a finite group with $\card G\ge2$, let $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for
all $i\in\nset m$, and let $\varepsilon\in\R$ with $0<\varepsilon<1$. Then there is $w'\in\R^m$ such that
\begin{enumerate}[label=(\roman*)]
\item $w'_i\ge0$ for all $i\in\nset m$;
\item $w'_i=0$ for every $i$ with $w_i=0$;
\item $\card{\supp w'}\le2^{76}\ln\card G/\varepsilon^2$;
\item for every complex Hilbert space $\Hil$, every unitary representation $\pi\colon G\to\Isom\Hil$ and
every $v\in\Hil$,
\[
(1-\varepsilon)\sum_{i<m}w_i\nrm{\pi(s_i)v-v}^2\le\sum_{i<m}w'_i\nrm{\pi(s_i)v-v}^2
\quad\text{and}\quad
\sum_{i<m}w'_i\nrm{\pi(s_i)v-v}^2\le(1+\varepsilon)\sum_{i<m}w_i\nrm{\pi(s_i)v-v}^2 .
\]
\end{enumerate}
\end{theorem}

The weights $w'$ depend only on $G$, $s$, $w$ and $\varepsilon$. By \cref{prop:negtype}(iii),
\cref{thm:cayley} is the special case of \cref{thm:sparsifier}, which gives the inequalities of (iv) for
every function of negative type on $G$ in place of $g\mapsto\nrm{\pi(g)v-v}^2$.

\begin{theorem}[Quantum cut sparsifiers with $n\ln n$ terms]\label{thm:quantum}
Let $n\in\N$ with $n\ge2$, let $w\colon\nset n\times\nset n\to\R$ with $w_{ij}\ge0$ for all $i,j$, and let
$\varepsilon\in\R$ with $0<\varepsilon<1$. Then there is $w'\colon\nset n\times\nset n\to\R$ such that
\begin{enumerate}[label=(\roman*)]
\item $w'_{ij}\ge0$ for all $i,j\in\nset n$;
\item $w'_{ij}=0$ for all $i,j$ with $w_{ij}=0$;
\item $\card{\{(i,j)\in\nset n\times\nset n:i<j,\ w'_{ij}\ne0\}}\le2^{76}n\ln n/\varepsilon^2$;
\item for every $d\in\N$, $\Ham d{w'}-(1-\varepsilon)\Ham dw\lge0$ and
$(1+\varepsilon)\Ham dw-\Ham d{w'}\lge0$.
\end{enumerate}
\end{theorem}

The weights $w'$ are chosen before $d$, so one reweighting serves every local dimension.

\begin{theorem}[Total importance]\label{thm:importance}
Let $G$ be a finite group with $\card G\ge2$, let $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for
all $i\in\nset m$. For each $i\in\nset m$ let $\Hil_i$ be a complex Hilbert space,
$\pi_i\colon G\to\Isom{\Hil_i}$ a unitary representation and $v_i\in\Hil_i$. Then
\[
\sum_{i<m}\frac{w_i\nrm{\pi_i(s_i)v_i-v_i}^2}{\sum_{j<m}w_j\nrm{\pi_i(s_j)v_i-v_i}^2}\le256\ln\card G .
\]
\end{theorem}

By the convention $x/0=0$, the summands whose denominator vanishes are $0$. The summand of index $i$ is
the share of the generator $s_i$ in the energy of $v_i$, and every index may be tested in its own
representation and with its own vector.

\begin{theorem}[Bounded connectivity threshold, logarithmic support]\label{thm:matching}
Let $m\in\N$ with $m\ge2$. There are real $\nset{4(m+1)}\times\nset{4(m+1)}$ matrices
$A_0,\dots,A_{m-1}$ such that
\begin{enumerate}[label=(\roman*)]
\item for each $i\in\nset m$ there is a permutation $\tau$ of $\nset{4(m+1)}$ with $\tau(\tau(x))=x$ and
$\tau(x)\ne x$ for all $x$ and $A_i=\ml\tau$;
\item $A_iA_j=A_jA_i$ for all $i,j\in\nset m$;
\item $\Nc(\alst;A_0,\dots,A_{m-1})=3$;
\item for every $\varepsilon\in\R$ with $0<\varepsilon<1$ and every $\mu\in\R^m$ with $\mu_i\ge0$ for all
$i$ such that $\sum_i\mu_iA_i-(1-\varepsilon)\sum_iA_i\lge0$ and $(1+\varepsilon)\sum_iA_i-\sum_i\mu_iA_i\lge0$,
\[
\frac{\ln m}{\ln\bigl(2/(1-\varepsilon)\bigr)}\le\card{\supp\mu} .
\]
\end{enumerate}
\end{theorem}

Here $\ml\tau$, $\Nc$ and $\alst$ are as in \cref{def:connectivity}; the matrices are the Laplacians of
$m$ pairwise commuting perfect matchings of a set of $4(m+1)$ points.

The regular representation connects \cref{thm:cayley} with the Laplacians of Cayley graphs. By
\cref{cor:loewner-representations}, every reweighting $w'$ of $s$ whose weighted Cayley graph has a
Laplacian between $1-\varepsilon$ and $1+\varepsilon$ times that of the weighted Cayley graph of $(s,w)$
in the Loewner order satisfies the inequalities of \cref{thm:cayley}(iv) for every unitary representation
on a complex inner product space, and conversely a reweighting that satisfies them for all unitary
representations on complex Hilbert spaces has this property; the same corollary gives reweightings with the properties (i) to (iii)
of \cref{thm:cayley} that approximate in this sense the Laplacians of the weighted Schreier graphs of all
actions of $G$ on finite sets at once, and reweightings with the properties (i) to (iii) that satisfy
(iv) without the completeness of $\Hil$. For the quantum
application, \cref{cor:quantum-factorial} reweights sums of the Laplacians $2I-P-P^{\mathsf T}$ of
arbitrary permutations $P$ of the tensor factors of $(\C^d)^{\otimes n}$, for all $d$ at once, with at
most $2^{76}\ln(n!)/\varepsilon^2$ nonzero weights, and gives \cref{thm:quantum} with $\ln(n!)$ in place
of $n\ln n$. In the bounds of \cref{thm:cayley} and of \cref{cor:quantum-factorial}, \cref{cor:subgroup}
replaces the order of the group by the order of the subgroup generated by the elements of positive
weight, when this subgroup has at least two elements, and for the quantum cut Hamiltonian, when some pair
has positive weight, $\ln(n!)$ by $\sum_C\ln(\card C!)$, where $C$ runs over the connected components of
the graph of the pairs of positive weight.

\subsection{Comparison with earlier work}\label{sec:intro-comparison}

\paragraph{Cayley graphs.} Hsieh, Lee, Mohanty, Putterman and Zhang prove that every undirected Cayley
graph of a finite group with polynomially bounded weights has a $(1\pm\varepsilon)$ spectral sparsifier
on a reweighted symmetric subset of $O(\log^5\card G/\varepsilon^2)$ generators, found by a randomised
algorithm in time polynomial in $\card G$ \cite[Theorem~1.3, p.~3]{HsiehLeeMohantyPuttermanZhang2026}.
Basu, Kothari, Liu and Meka obtain, for every finite group of order $N$ and every symmetric generating set
$S$ with unit weights, a symmetric weighted set of $O(\varepsilon^{-2}\log^3N\log\card S)$, hence
$O(\varepsilon^{-2}\log^4N)$, generators \cite[Theorem~1.6, p.~6, and Theorem~4.1,
p.~21]{BasuKothariLiuMeka2026}, and, for a nonzero symmetric weight function with ratio $W$ between the
largest and the smallest nonzero weight, $O(\varepsilon^{-2}\log^4N\log W)$ generators
\cite[Theorem~4.3, p.~22]{BasuKothariLiuMeka2026}. For abelian groups, Khanna, Putterman and Sudan prove
that every weighted Cayley graph on $\mathbb F_2^k$ has a weighted sparsifier on $\tilde O(k/\varepsilon^2)$
of its generators, with $\tilde O$ hiding polylogarithmic factors in its argument
\cite[Theorem~1.4, p.~6]{KhannaPuttermanSudan2024}, and Basu, Kothari, Meka and Tudose prove that every
weighted Cayley graph of a finite abelian group $G$ with symmetric generators and weights has an
$\varepsilon$ Cayley sparsifier with $O(\varepsilon^{-2}\log\card G)$ generators, computable in randomised
time polynomial in $\card G$ and $\varepsilon^{-1}$ \cite[Theorem~1.5, p.~3]{BasuKothariMekaTudose2026}.
\Cref{thm:cayley} gives $2^{76}\varepsilon^{-2}\ln\card G$ generators for every finite group of order at least $2$, for
arbitrary nonnegative real weights and with no symmetry of $s$ or $w$, simultaneously for all unitary
representations. For a family with an involution $\sigma$ of the indices such that
$s_{\sigma(i)}=s_i^{-1}$ and $w_{\sigma(i)}=w_i$, \cref{cor:cayley-symmetric} gives a reweighting with
$w'_{\sigma(i)}=w'_i$, at most $2^{77}\varepsilon^{-2}\ln\card G$ nonzero weights carried by at most
$2^{76}\varepsilon^{-2}\ln\card G$ pairs $\{i,\sigma(i)\}$, and the inequalities of \cref{thm:cayley}(iv),
and one with the same symmetry and the same bound $2^{77}\varepsilon^{-2}\ln\card G$ that approximates the
Laplacian of the weighted Cayley graph within the factors $1\pm\varepsilon$ in the Loewner order;
\cref{cor:loewner-representations} gives reweightings with at most
$2^{76}\varepsilon^{-2}\ln\card G$ nonzero weights that approximate the Laplacian of the weighted Cayley
graph within the factors $1\pm\varepsilon$ in the Loewner order.

On lower bounds, Basu, Kothari, Meka and Tudose prove that for every abelian group of order $N$ and every
$\varepsilon\in(0,1)$ there are $c(\varepsilon)>0$ and a set $S$ with $\card S\ge c(\varepsilon)\log N$
whose Cayley graph has no $\varepsilon$ Cayley sparsifier, in the sense of their Definition~1.2, with
fewer than $\card S$ generators \cite[Theorem~1.7, p.~3]{BasuKothariMekaTudose2026}, and Basu, Kothari,
Liu and Meka prove that for every finite group of order $N$ and every $\alpha$ with $0<\alpha\le1$ the
connectivity parameter at $\alpha$ of the family of Laplacians of all its elements is
$\Omega(\sqrt{\log N}/\log(4/\alpha))$ \cite[Lemma~4.7, p.~25]{BasuKothariLiuMeka2026}. Question~(2) of
\cref{sec:open} asks for a lower bound of order $\ln N$ for every finite group at a fixed $\varepsilon$.

\paragraph{Quantum cut Hamiltonians.} Basu, Brakensiek, Kothari and Putterman prove that every weighted
graph on $n$ vertices and every $\varepsilon\in(0,1)$ admit a reweighted subgraph with
$O(n\log^{11}n/\varepsilon^2)$ edges whose quantum cut Hamiltonian on $n$ qubits lies between
$1-\varepsilon$ and $1+\varepsilon$ times the original one in the Loewner order
\cite[Theorem~8.10, p.~32]{BasuBrakensiekKothariPutterman2026}. For $d=2$, \cref{thm:quantum} gives
$2^{76}n\ln n/\varepsilon^2$ terms, and the same reweighting works for every local dimension $d$. Since
spectral sparsifiers of graphs with $O(n/\varepsilon^2)$ edges exist, they ask whether quantum cut
sparsifiers with $O_\varepsilon(n)$ terms exist \cite[Section~9, p.~34]{BasuBrakensiekKothariPutterman2026};
question~(1) of \cref{sec:open} asks for $O(\varepsilon^{-2}n)$ terms with one reweighting for all $d$. In the proof of
\cref{thm:quantum} the passage from the symmetric group to the Hamiltonians is \cref{prop:negtype}(iv);
for $d=2$ the corresponding transfer from the group algebra of the symmetric group to the quantum cut
Hamiltonian is \cite[Proposition~5.1, p.~19]{BasuBrakensiekKothariPutterman2026}.

\paragraph{Importance.} Hsieh, Lee, Mohanty, Putterman and Zhang prove that for a generating set $S$ of
a group $G$ and the unweighted Cayley graph, the number of $s\in S$ of importance greater than $\alpha$
is $O(\log^3\card G/\alpha)$ for every $\alpha<1$, where the importance of $s$ is the largest ratio
of the Laplacian quadratic forms of $s$ and of the graph over real vectors on $G$
\cite[Definition~2.1, p.~7, and Lemma~2.3, p.~8]{HsiehLeeMohantyPuttermanZhang2026}. Basu, Kothari, Liu
and Meka prove that the sum of the leverages of positive semidefinite matrices $A_0,\dots,A_{r-1}$ with
invertible sum is at most $4(1+\log r)\min_{\alpha\in(0,1]}\Nc(\alpha;A)/\alpha$
\cite[Lemma~3.8, p.~17]{BasuKothariLiuMeka2026}, and that for a symmetric subset of a group of order $N$
the family of Laplacians of its elements has connectivity parameter at most $\lceil\log_2N\rceil+1$ at
$\alpha=1/(8(\lceil\log_2N\rceil+1))$, and at $\alpha/W$ for symmetric nonnegative weights, $W$ the ratio
of the largest weight to the smallest positive one \cite[Lemma~4.2, p.~21]{BasuKothariLiuMeka2026}.
\Cref{thm:importance} bounds the total by $256\ln\card G$, with arbitrary nonnegative weights, arbitrary
elements $s_i$, no dependence on $m$, and a separate representation and vector for every index;
\cref{cor:leverages}(ii) is the counting form, with $256\ln\card G/\alpha$. By \cref{cor:hypercube}, the
constant $256$ cannot be replaced by a constant below $1/\ln2$.

\paragraph{The connectivity threshold.} Basu, Kothari, Liu and Meka prove that for positive semidefinite
real $n\times n$ matrices $A_0,\dots,A_{r-1}$, every subfamily and every $\varepsilon\le1/2$ admit a
reweighting within the factors $1\pm\varepsilon$ with $O(\varepsilon^{-2}N^*(A)\log n\log r)$ nonzero
weights \cite[Theorem~1.5, p.~5]{BasuKothariLiuMeka2026}; their question whether $O(N^*(A))$ suffice at a
constant $\varepsilon$ is recalled in \cref{sec:intro-context}. Two earlier statements concern
codes. Basu, Kothari, Liu and Meka prove that for a code $C\subseteq\{0,1\}^r$ and the diagonal
$\card C\times\card C$ matrices $C_i$ with $(C_i)_{cc}=c_i$, $\Nc(\alpha;C)$ is the non-redundancy of $C$
plus one for every $\alpha\in(0,1]$ \cite[Lemma~1.10, p.~7]{BasuKothariLiuMeka2026}, and Lovett, Meka and
Wang prove that for every $k\ge1$, every $\varepsilon\in(0,1)$ and all large enough $n$ there is an
explicit code $C\subseteq\{0,1\}^n$ of non-redundancy $k$ every $\varepsilon$ sparsifier of which has
$\Omega(k\log(n/k)/\varepsilon)$ coordinates \cite[Lemma~1.12, p.~4, proved as Lemma~5.2,
pp.~22--23]{LovettMekaWang2026}. This paper contributes three statements on the question.
\Cref{thm:matching} gives pairwise commuting Laplacians of perfect matchings with connectivity threshold
$3$ for which every nonnegative reweighting of their sum within the factors $1\pm\varepsilon$ has at
least $\ln m/\ln(2/(1-\varepsilon))$ nonzero weights. \Cref{prop:connectivity} shows that the matching family of
\cref{def:matching} has connectivity parameter $3$ at every $\alpha\in(0,1]$ and that the same lower bound
holds for it for every real reweighting, without a sign condition, and that every family of at least two
pairwise distinct Laplacians of perfect matchings has connectivity parameter at least $3$ at every
$\alpha>0$. \Cref{prop:diagonal} gives diagonal matrices
$D_0,\dots,D_{m-1}$ with connectivity parameter $2$ at every $\alpha\in(0,1]$ and an explicit lower bound
for the support of every real reweighting of their sum within the factors $1\pm\varepsilon$.

\paragraph{Method.} The scheme of the proof of \cref{thm:sparsifier}, a partial colouring obtained from
the volume of a symmetric convex body and iterated deletion of a constant fraction of the terms, is that
of Reis and Rothvoss \cite[Theorem~7, p.~6, and Theorem~26, pp.~16--17]{ReisRothvoss2026}, who describe
their Theorem~7 as a minor modification of \cite[Theorem~9]{ReisRothvoss2023} (Theorem~6 in the arXiv
version 2007.05634v2). Their Theorem~7 states that for every $c>0$ there is $s(c)>0$ such that every
symmetric convex body $K\subseteq[-1,1]^m$ of volume at least $c^m$ contains in $s(c)K$ a point of
$[-1,1]^m$ with at least $m/2$ coordinates in $\{-1,1\}$, and that such a point can be found in
randomised polynomial time given a separation oracle for $K$. Basu, Kothari, Meka and Tudose apply this
scheme to Cayley graphs of abelian groups \cite[Section~3, pp.~5--6]{BasuKothariMekaTudose2026}, and
Khanna, Putterman and Sudan compute sparsifiers of Cayley graphs over $\mathbb F_2^n$ with
$\tilde O(n/\varepsilon^2)$ reweighted generators in randomised time polynomial in $n$, the number of
generators and $1/\varepsilon$ \cite[Corollary~1.2]{KhannaPuttermanSudan2024b}. The estimate that this paper adds bounds the mean over random signs of the support
function of the truncated energy cone of a group of order $N$ by
$4e^2\sqrt{\ln N\cdot\sum_i(t_il_i)^2}$ (\cref{thm:width}), so that the logarithm of the order of the
group takes the place of the logarithm of the number of generators. Its proof charges the biases at all
dyadic scales to the entropy of a single chain of invariant density matrices on $G$. A volume estimate
for discrepancy bodies with a cost vector, and conic duality, then give the discrepancy body that the
sparsification requires (\cref{prop:large-body,prop:minimax}).

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and the definitions and proves \cref{prop:negtype}: functions of
negative type are nonnegative and closed under sums and nonnegative multiples, and the energies of
unitary representations and of permutations of tensor factors are of negative type
(\cref{prop:negtype}(i), (iii) and (iv)). So each representation and vector determine the point
$z=(w_i\nrm{\pi(s_i)v-v}^2)_{i<m}$ of the energy cone $\ec sw$ (\cref{def:cone}); the original energy is
$\ip{(1,\dots,1)}z$, and a reweighting $w'_i=(1+x_i)w_i$ changes it by $\ip xz$. \Cref{sec:entropy} proves
a quantitative concavity of the von Neumann entropy of real density matrices (\cref{prop:concavity}), the
monotonicity of the entropy under Schur multipliers with unit diagonal (\cref{prop:schur-entropy}), and
an entropy budget for the biases of predictable contractions (\cref{thm:entropy-budget}) with its
classical form (\cref{cor:classical-budget}). It then bounds the mean over random signs of the support
function of the truncated energy cone by $4e^2\sqrt{\ln N\sum_i(t_il_i)^2}$ (\cref{thm:width}): the
Gaussian kernels of near-optimal functions of negative type act as Schur multipliers on invariant kernel
matrices on $G$, the biases at each dyadic scale become entropy increments of one chain of states
(\cref{prop:scale-budget}), and these increments sum to at most $\ln N$. \Cref{sec:convex} turns the
width bound into a lower bound for the volume of a discrepancy body with a constant right-hand side
(\cref{prop:large-body,prop:minimax}), through the Brunn--Minkowski inequality
(\cref{prop:brunn-minkowski}) and conic duality (\cref{prop:conic-duality}), and a body of large volume
contains a partial colouring (\cref{prop:partial-colouring}). \Cref{sec:sparsification} combines them into
a support reduction that deletes at least $1/128$ of the support (\cref{prop:halving}), sums the errors
of the iterated reductions with a square-root potential (\cref{lem:potential}) and proves
\cref{thm:sparsifier}. \Cref{sec:applications} deduces \cref{thm:cayley,thm:quantum} in
\cref{sec:proof-cayley,sec:proof-quantum}, the latter with the exchange operators of \cref{lem:exchange},
and proves the corollaries.

\Cref{sec:importance} proves \cref{thm:importance} by an information argument. After sorting the indices
by their normalised energies, a lazy random walk on $G$ activates coordinate $k$ with probability
$p_k=a_k/16$, where $a_k$ is the share of $s_k$. Conditional on activation, an independent fair bit
determines whether the walk moves, and an independent fair sign determines the direction of the move, so
that the two moves by $s_k$ and by $s_k^{-1}$ have unconditional probability $p_k/4$ each. The endpoint
of the walk carries at most $\ln\card G$ of entropy, so by \cref{cor:classical-budget} the squared biases
of predictable tests of its coins sum to at most $4\ln\card G$, and a nearest-point test in the $k$-th
representation has correlation at least $p_k/2$ with the coin of step $k$
(\cref{prop:advantage,prop:sorted}). \Cref{sec:matching} first gives the diagonal family of
\cref{prop:diagonal}, whose nested supports force the support of a reweighting to grow logarithmically,
and then realises this obstruction by perfect matchings: the family of \cref{thm:matching}
(\cref{def:matching}) is diagonalised by one orthogonal matrix (\cref{cor:matching-diagonal}); for
$i<j<k$ the matching of $A_j$ agrees at every point with that of $A_i$ or that of $A_k$, which gives the
connectivity parameter $3$, and test vectors that see only an initial segment $A_0,\dots,A_{b-1}$ of the
family force the support of a reweighting to grow logarithmically (\cref{prop:connectivity}). Remaining questions are collected in
\cref{sec:open}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0088}{\texttt{B0088}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:cayley,thm:quantum,thm:importance,thm:matching}
are the results \texttt{R0200}, \texttt{R0201}, \texttt{R0202} and \texttt{R0203}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0035/lean}{\texttt{papers/P0035/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Energy cones, regular representations and negative type}\label{sec:defs}

This section fixes the conventions of the paper, among them signs and uniform means, and defines functions
of negative type and the energy cone. The other objects of the paper are defined in the sections that use
them.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$, and tuples are
indexed from $0$, so that $s\in G^m$ is $s=(s_0,\dots,s_{m-1})$. For $a,b\in\N$ we write
$a\tm b=\max(a-b,0)$ for truncated subtraction and $\fl{a/b}$ for the quotient of $a$ by $b$ in $\N$;
where $b\le a$ we write $a-b$. For $a\in\N$, $a\bmod b$ is the remainder of $a$ modulo $b\ge1$. The
cardinality of a finite set $A$ is $\card A$. For a statement $P$ we write $\ind P=1$ if $P$ holds and
$\ind P=0$ otherwise.

Every statement of the paper is read in the fixed universe of the batch statements: its groups, sets and
Hilbert spaces, in its hypotheses and in its conclusions, belong to that universe.

For a real number $x$ we write $\ln x$ for the natural logarithm of $\abs x$ if $x\ne0$, and $\ln0=0$. The
square root $\sqrt x$ is the nonnegative square root for $x\ge0$, and $\sqrt x=0$ for $x<0$. Division by
$0$ gives $0$: $x/0=0$ and $0^{-1}=0$. For real $x\ge0$ and $\lambda$, $x^\lambda$ is the real power, with
$0^\lambda=0$ for $\lambda\ne0$ and $x^0=1$. We put $\nml(x)=-x\ln x$ for $x\in\R$; thus $\nml(0)=0$. The
constants $2^{76}$, $256$, $2^{27}$ and $1/128$ of the statements are the real numbers they denote. We write
\[
\thc=\frac{63}{64}\cdot\frac{31}{32}\cdot\frac{100}{103},\qquad \ctw=2^{16}e^2 .
\]
For $x\in\R$ we write $\pos x=\max(x,0)$, which we also regard as an element of $[0,\infty]$. Measurable
sets and functions on Euclidean spaces are Borel measurable unless specified otherwise. Volume is Lebesgue
measure on the Borel sets, and a nonnegative integral is taken in $[0,\infty]$, with $0\cdot\infty=0$. We
write $\vol$ for the volume on $\R^m$; for an arbitrary set $C\subseteq\R^m$, $\vol(C)$ is the Lebesgue
outer measure of $C$. For $t\in\R^m$ we write
$[-t,t]=\prod_{i<m}[-t_i,t_i]$. For $x,z\in\R^m$ we write $\ip xz=\sum_{i<m}x_iz_i$ and $x\le z$ if
$x_i\le z_i$ for all $i$; for $l\in\R^m$ and $C\subseteq\R^m$ we write $\trunc Cl=\{z\in C: z\le l\}$. For
weights $w\in\R^m$ we write $\supp w=\{i\in\nset m: w_i\ne0\}$. Weights are indexed by $\nset m$ or by
$\nset n\times\nset n$ as each statement says.

Matrices are indexed by finite sets. A real matrix $M\in\R^{\iota\times\iota}$ is \emph{positive
semidefinite} if $M_{ab}=M_{ba}$ for all $a,b$ and $\sum_{a,b}c_aM_{ab}c_b\ge0$ for all $c\in\R^\iota$; a
complex matrix $M\in\C^{\iota\times\iota}$ is positive semidefinite if $M_{ab}=\overline{M_{ba}}$ for all
$a,b$ and $\sum_{a,b}\overline{c_a}M_{ab}c_b$ is a nonnegative real number for all $c\in\C^\iota$. For
matrices $A,B$ of the same kind we write $A\lle B$ or $B\lge A$ if $B-A$ is positive semidefinite (the
Loewner order). The identity matrix is $I$, the trace is $\tr$, and $A\had B$ is the entrywise
(Hadamard) product, $(A\had B)_{ab}=A_{ab}B_{ab}$. A real matrix is symmetric if $M_{ab}=M_{ba}$ for all
$a,b$; for a symmetric $M$, its eigenvalues $\lambda_j(M)$, $j\in\iota$, are those that the spectral
theorem of Mathlib assigns to $M$, indexed by $\iota$ and repeated with multiplicity.

For a complex inner product space $\Hil$, with inner product $\ip xy$ linear in $y$ and conjugate linear in
$x$, we write $\Isom\Hil$ for the group of surjective complex linear isometries of $\Hil$, with composition
as product. A \emph{unitary representation} of a group $G$ on $\Hil$ is a group homomorphism
$\pi\colon G\to\Isom\Hil$. A complex Hilbert space is a complex inner product space that is complete.

We write $\Bool=\{\tru,\fls\}$. Elements of $\Bool^n$ are written $\sigma=(\sigma_0,\dots,\sigma_{n-1})$,
and for $\sigma\in\Bool^n$, $i\in\nset n$ and $b\in\Bool$ we write $\sigma^{i\to b}$ for $\sigma$ with
coordinate $i$ replaced by $b$.

\begin{definition}[Signs and uniform means]\label{def:mean}
The sign of $b\in\Bool$ is $\rad(b)$, with $\rad(\tru)=1$ and $\rad(\fls)=-1$. For $n\in\N$, a real vector
space $M$ and $F\colon\Bool^n\to M$, the \emph{uniform mean} of $F$ is
\[
\Ex_\sigma F(\sigma)=2^{-n}\sum_{\sigma\in\Bool^n}F(\sigma).
\]
\end{definition}

For $b\in\Bool$ and $\sigma\in\Bool^n$ we write $(b,\sigma)\in\Bool^{n+1}$ for the tuple with coordinate $0$
equal to $b$ and coordinate $j+1$ equal to $\sigma_j$. Directly from the definition, $\abs{\rad(b)}=1$, the
uniform mean is linear (it takes sums, real multiples and negatives to sums, real multiples and negatives)
and monotone for real functions, $\Ex_\sigma c=c$ for a real constant $c$, the mean of a finite sum of real
functions is the sum of their means, $\Ex_\sigma F(\sigma)=\tfrac12\Ex_\sigma F(\tru,\sigma)+\tfrac12\Ex_\sigma
F(\fls,\sigma)$ for $F\colon\Bool^{n+1}\to M$, $\Ex_\sigma\tr(O\rho(\sigma))=\tr(O\,\Ex_\sigma\rho(\sigma))$ for
a real matrix $O$ and real matrices $\rho(\sigma)$, and a mean of density matrices (\cref{def:density}) is a
density matrix.

\subsection{Functions of negative type and the energy cone}\label{sec:defs-cone}

\begin{definition}[Gaussian kernels and functions of negative type]\label{def:negtype}
Let $G$ be a finite group, $d\colon G\to\R$ and $t\in\R$. The \emph{Gaussian kernel} $\gk td$ is the real
$G\times G$ matrix with entries
\[
\gk td_{a,b}=\exp\bigl(-t\,d(a^{-1}b)\bigr).
\]
The function $d$ is \emph{of negative type} if $d(1)=0$, $d(g^{-1})=d(g)$ for every $g\in G$, and $\gk td$
is positive semidefinite for every real $t\ge0$.
\end{definition}

For $s\in G^m$, $w\in\R^m$ and $d\colon G\to\R$ we call $\en wd=\sum_{i<m}w_i\,d(s_i)$ the
\emph{energy} of $d$; the elements $s$ are fixed by the context.

\begin{definition}[Cones, the energy cone and support functions]\label{def:cone}
A set $C\subseteq\R^m$ is a \emph{nonnegative cone} if $0\in C$, $x+y\in C$ for all $x,y\in C$,
$cx\in C$ for all real $c\ge0$ and $x\in C$, and $z_i\ge0$ for all $z\in C$ and $i\in\nset m$. For a finite
group $G$, $s\in G^m$ and $w\in\R^m$, the \emph{energy cone} is
\[
\ec sw=\bigl\{(w_i\,d(s_i))_{i<m} : d\colon G\to\R\text{ of negative type}\bigr\}\subseteq\R^m .
\]
For $K\subseteq\R^m$ and $x\in\R^m$, the \emph{support function} of $K$ at $x$ is
\[
\hK K(x)=\sup\{\ip xz:z\in K\}
\]
if this set of reals is nonempty and bounded above, and $\hK K(x)=0$ otherwise.
\end{definition}

The following proposition collects the facts on functions of negative type (\cref{def:negtype}) that the
rest of the paper uses. Part (i) makes the energy cone a nonnegative cone (\cref{lem:cone-support}), and the unit diagonal of the
Gaussian kernels lets them act as Schur multipliers on density matrices in \cref{thm:width}. Part (ii)
produces functions of negative type from sums of squared distances; its instances (iii) and (iv), the
energies of unitary representations and of permutations of tensor factors, are the inputs of the proofs
of \cref{thm:cayley} and \cref{thm:quantum}, and part (v) is the converse of (iii). The correspondence between functions of negative type and
squared Hilbert distances through Gaussian kernels goes back to Schoenberg \cite{Schoenberg1938}.

\begin{proposition}[Functions of negative type]\label{prop:negtype}
Let $G$ be a finite group.
\begin{enumerate}[label=(\roman*)]
\item The function $g\mapsto0$ on $G$ is of negative type. If $d,e\colon G\to\R$ are of negative type and
$c\in\R$ satisfies $c\ge0$, then $g\mapsto d(g)+e(g)$ and $g\mapsto c\,d(g)$ are of negative type. If
$d\colon G\to\R$ is of negative type, then $d(g)\ge0$ for every $g\in G$. If $d\colon G\to\R$ satisfies
$d(1)=0$, then $\gk td_{a,a}=1$ for all $t\in\R$ and $a\in G$.
\item Let $\kappa$ be a finite set, $E$ a complex inner product space, $d\colon G\to\R$ and
$x\colon G\times\kappa\to E$, written $x_{a,k}$. If
\[
\sum_{k\in\kappa}\nrm{x_{b,k}-x_{a,k}}^2=d(a^{-1}b)\quad\text{for all }a,b\in G
\]
and $d(g^{-1})=d(g)$ for all $g\in G$, then $d$ is of negative type.
\item Let $\Hil$ be a complex inner product space, $\pi\colon G\to\Isom\Hil$ a group homomorphism and
$v\in\Hil$. Then the function $g\mapsto\nrm{\pi(g)v-v}^2$ on $G$ is of negative type.
\item Let $n,d\in\N$ and $v\colon\nset d^{\nset n}\to\C$. On the symmetric group $\Sym(\nset n)$ of the
permutations of $\nset n$, with product $(gh)(i)=g(h(i))$, the function
$g\mapsto\sum_{x\in\nset d^{\nset n}}\abs{v(x\circ g)-v(x)}^2$ is of negative type.
\item Let $d\colon G\to\R$ be of negative type. Then $\sum_{a,b\in G}c_ac_b\,d(a^{-1}b)\le0$ for every
$c\in\R^G$ with $\sum_ac_a=0$, the real $G\times G$ matrix with entries $(d(a)+d(b)-d(a^{-1}b))/2$ is
positive semidefinite, and there are a unitary representation $\pi$ of $G$ on the complex Hilbert space
$\C^{G\times G}$ with $\ip fh=\sum_p\overline{f(p)}h(p)$ and a vector $u\in\C^{G\times G}$ with
$d(g)=\nrm{\pi(g)u-u}^2$ for every $g\in G$.
\end{enumerate}
\end{proposition}

\begin{proof}
Mathlib calls a real matrix positive semidefinite if it is symmetric and its quadratic form is
nonnegative at every finitely supported vector; for a finite index set this is the definition of
\cref{sec:conventions}. The Hadamard product of two positive semidefinite matrices is positive
semidefinite by the Schur product theorem, which is proved in Mathlib.

(i) Every entry of $\gk t0$ is $1$, so $\gk t0=\mathbf 1\mathbf 1^{\mathsf T}$, whose quadratic form at
$c$ is $(\sum_ac_a)^2$. For $t\ge0$ we have $\gk t{d+e}=\gk td\had\gk te$ and $\gk t{cd}=\gk{tc}d$ with
$tc\ge0$, and the conditions at $1$ and under inversion are clear in both cases. The unit diagonal is
$\exp(-t\,d(a^{-1}a))=\exp(-t\,d(1))=1$. For nonnegativity, let $M$ be the real
$\nset2\times\nset2$ matrix $M_{ij}=\gk1d_{h_i,h_j}$ with $h_0=1$ and $h_1=g$. As a reindexing of $\gk1d$
it is positive semidefinite, also if $g=1$. By $d(1)=0$ and $d(g^{-1})=d(g)$, its diagonal entries are $1$
and its off-diagonal entries are $e^{-d(g)}$. Its quadratic form at $(1,-1)$ is $2-2e^{-d(g)}\ge0$, so
$d(g)\ge0$.

(ii) The hypothesis at $a=b=1$ gives $d(1)=0$, and symmetry is assumed. Let $Q$ be the real
$G\times G$ matrix with $Q_{ab}=\sum_k\operatorname{Re}\ip{x_{a,k}}{x_{b,k}}$. It is symmetric, and for
$c\in\R^G$ sesquilinearity gives $\sum_{a,b}c_aQ_{ab}c_b=\sum_k\nrm{\sum_ac_ax_{a,k}}^2\ge0$, so
$Q$ is positive semidefinite. By induction on $n$ and the Schur product theorem, the entrywise powers
$(Q_{ab}^{\,n})_{a,b}$ are positive semidefinite. Let $t\ge0$. Summing the exponential series
entrywise, the quadratic form of $(\exp(2tQ_{ab}))_{a,b}$ at $c$ is
$\sum_{n\ge0}\frac{(2t)^n}{n!}\sum_{a,b}c_aQ_{ab}^{\,n}c_b\ge0$, so this matrix is positive semidefinite.
Put $q_a=\sum_k\nrm{x_{a,k}}^2$. The identity $\nrm{u-v}^2=\nrm u^2+\nrm v^2-2\operatorname{Re}\ip uv$,
summed over $k$, gives the Gram identity
\[
d(a^{-1}b)=\sum_k\nrm{x_{b,k}-x_{a,k}}^2=q_a+q_b-2\,Q_{ab},
\]
so $\gk td_{a,b}=\varphi_a\varphi_b\exp(2tQ_{ab})$ with $\varphi_a=\exp(-tq_a)$. The quadratic form of
$\gk td$ at $c$ is therefore that of $(\exp(2tQ_{ab}))_{a,b}$ at $(c_a\varphi_a)_a$, which is
nonnegative, and $\gk td$ is symmetric because $Q$ is.

(iii) Apply (ii) with $\kappa$ a set of one element and $x_{a,k}=\pi(a)v$. Since $\pi$ is a
homomorphism, $\pi(a^{-1}b)v-v=\pi(a)^{-1}(\pi(b)v-\pi(a)v)$ and $\pi(g^{-1})v-v=\pi(g)^{-1}(v-\pi(g)v)$,
and $\pi(a)^{-1}$ and $\pi(g)^{-1}$ are isometries; this gives both hypotheses of (ii).

(iv) Write $D(g)$ for the function of the statement. For $g\in\Sym(\nset n)$ the map $x\mapsto x\circ g$ is a
bijection of $\nset d^{\nset n}$, so $\sum_xF(x\circ g)=\sum_xF(x)$ for every real function $F$. Applied to
$F(x)=\abs{v(x\circ g^{-1})-v(x)}^2$, it gives $D(g^{-1})=\sum_x\abs{v(x)-v(x\circ g)}^2=D(g)$. Apply (ii)
with $\kappa=\nset d^{\nset n}$, $E=\C$ and $x_{a,y}=v(y\circ a)$. For $a,b\in\Sym(\nset n)$, the
substitution $y\mapsto y\circ a^{-1}$ and the identities $(y\circ a^{-1})\circ b=y\circ(a^{-1}b)$ and
$(y\circ a^{-1})\circ a=y$ give
\[
\sum_y\abs{v(y\circ b)-v(y\circ a)}^2=\sum_y\abs{v(y\circ(a^{-1}b))-v(y)}^2=D(a^{-1}b),
\]
which is the first hypothesis of (ii); the second is the symmetry just shown.

(v) By (i), $d\ge0$; let $D=\sum_{a,b}c_ac_b\,d(a^{-1}b)$ and $M=\sum_{a,b}\abs{c_ac_b}\,d(a^{-1}b)^2$. For
$0\le y\le1$ we have $\abs{e^{-y}-1+y}\le y^2$. For $t>0$ with $t\,d(g)\le1$ for all $g$, the quadratic form
of $\gk td$ at $c$ is nonnegative, and with $\sum_ac_a=0$ this gives $0\le-tD+t^2M$. If $D>0$, then
$t=\min\bigl(1/(1+\sum_gd(g)),\,D/(M+1)\bigr)$ gives $tM<D$, a contradiction; so $D\le0$. For the matrix $Q_{ab}=(d(a)+d(b)-d(a^{-1}b))/2$, symmetric by
$d(g^{-1})=d(g)$, and $c\in\R^G$ with $S=\sum_ac_a$, apply the first assertion to $c-S\mathbf e_1$, where
$\mathbf e_1$ is the indicator of $1$; with $d(1)=0$ this gives $\sum_{a,b}c_aQ_{ab}c_b\ge0$. By the
spectral theorem, $Q=\sum_k\lambda_kb_kb_k^{\mathsf T}$ with $\lambda_k\ge0$ and orthonormal $b_k\in\R^G$;
put $B_{x,k}=\sqrt{\lambda_k}\,b_k(x)$. Then $\sum_k(B_{x,k}-B_{y,k})^2=Q_{xx}+Q_{yy}-2Q_{xy}=
d(x^{-1}y)$. Let $(\pi(g)f)(x,y)=f(xg,y)$, a unitary representation by reindexing, and
$u(x,k)=B_{x,k}/\sqrt{\card G}$. Then $\nrm{\pi(g)u-u}^2=\frac1{\card G}\sum_{x,k}(B_{xg,k}-B_{x,k})^2=
\frac1{\card G}\sum_xd((xg)^{-1}x)=d(g^{-1})=d(g)$.
\end{proof}

\section{Entropy budget and width}\label{sec:entropy}

This part works with real density matrices and their von Neumann entropy. Its results are a quantitative
concavity of the entropy (\cref{prop:concavity}), the monotonicity of the entropy under Schur multipliers
with unit diagonal (\cref{prop:schur-entropy}), and an entropy budget for the biases of predictable
contractions against a random density matrix (\cref{thm:entropy-budget}). The proof of \cref{thm:width}
applies the budget to density matrices on a finite group, whose entropy is at most the logarithm of the
order of the group, and \cref{sec:importance} applies its classical form (\cref{cor:classical-budget}).

\begin{definition}[Density matrices, contractions and entropy]\label{def:density}
Let $\iota$ be a finite set. A real $\iota\times\iota$ matrix $\rho$ is a \emph{density matrix} if it is
positive semidefinite and $\tr\rho=1$. A real $\iota\times\iota$ matrix $O$ is a \emph{self-adjoint
contraction} if $O_{ab}=O_{ba}$ for all $a,b$ and
$\sum_a\bigl(\sum_bO_{ab}v_b\bigr)^2\le\sum_av_a^2$ for all $v\in\R^\iota$. The \emph{von Neumann
entropy} of a real $\iota\times\iota$ matrix $A$ is
\[
\Ent(A)=\sum_{j\in\iota}\nml\bigl(\lambda_j(A)\bigr)
\]
if $A$ is symmetric, and $\Ent(A)=0$ otherwise.
\end{definition}

Throughout the rest of this part, $\iota$ is a finite set and matrices are real $\iota\times\iota$
matrices. A real matrix $U$ is \emph{orthogonal} if $U^{\mathsf T}U=UU^{\mathsf T}=I$. For a matrix $U$ we
write $u_j=(U_{aj})_{a\in\iota}$ for its column $j$, and similarly $v_k$ and $w_j$ for the columns of
matrices $V$ and $W$, so that $\ip{u_j}{v_k}=\sum_aU_{aj}V_{ak}$. For a symmetric matrix $A$ the spectral
theorem of Mathlib provides, together with the eigenvalues $\lambda_j(A)$ of \cref{sec:conventions}, an
orthogonal matrix $U^A$ whose columns are eigenvectors; we call $U^A$ the \emph{eigenvector matrix} of $A$.

\begin{lemma}[Spectral facts]\label{lem:spectral}
\begin{enumerate}[label=(\roman*)]
\item Let $U$ be orthogonal. Then $\sum_aU_{aj}U_{ak}=\ind{j=k}$ and $\sum_kU_{ak}U_{bk}=\ind{a=b}$ for all
$a,b,j,k\in\iota$, and $\sum_k\bigl(\sum_aU_{ak}v_a\bigr)^2=\sum_av_a^2$ for every $v\in\R^\iota$.
\item Let $A$ be symmetric, $U=U^A$ and $\lambda_k=\lambda_k(A)$. Then $U$ is orthogonal,
$\Ent(A)=\sum_j\nml(\lambda_j)$, $\sum_j\lambda_j=\tr A$, and for all $a,b,k\in\iota$
\[
\sum_cA_{ac}U_{ck}=\lambda_kU_{ak},\qquad A_{ab}=\sum_k\lambda_k\,U_{ak}U_{bk},\qquad
\sum_a\sum_bU_{ak}A_{ab}U_{bk}=\lambda_k .
\]
\item Let $\rho$ be a density matrix. Then $0\le\lambda_j(\rho)\le1$ for every $j\in\iota$,
$\sum_j\lambda_j(\rho)=1$, and $0\le\Ent(\rho)\le\ln\card\iota$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first two identities are the entries of $U^{\mathsf T}U=I$ and $UU^{\mathsf T}=I$; the third follows
by expanding the square, exchanging the finite sums and using the second.

(ii) Orthogonality of $U$, the eigenvector equation $\sum_cA_{ac}U_{ck}=\lambda_kU_{ak}$ and
$\sum_j\lambda_j=\tr A$ are parts of the spectral theorem of Mathlib, and the formula for $\Ent(A)$ is
\cref{def:density}. By (i), $A_{ab}=\sum_cA_{ac}\sum_kU_{ck}U_{bk}$, and the eigenvector equation turns
this into $\sum_k\lambda_kU_{ak}U_{bk}$. By the eigenvector equation and (i),
$\sum_{a,b}U_{ak}A_{ab}U_{bk}=\lambda_k\sum_aU_{ak}^2=\lambda_k$.

(iii) The eigenvalues of a positive semidefinite matrix are nonnegative (Mathlib), and by (ii) their
sum is $\tr\rho=1$, so each is at most $1$. Since $\nml\ge0$ on $[0,1]$, (ii) gives $\Ent(\rho)\ge0$. Put
$N=\card\iota$; $N\ge1$ because $\tr\rho=1$ is not an empty sum. Jensen's inequality for the concave
function $\nml$ on $[0,\infty)$ (Mathlib), with weights $N^{-1}$ at the points $\lambda_j(\rho)$, gives
$N^{-1}\Ent(\rho)\le\nml(N^{-1})=N^{-1}\ln N$.
\end{proof}

\begin{proposition}[Quantitative concavity of the entropy]\label{prop:concavity}
Let $P,Q$ be density matrices.
\begin{enumerate}[label=(\roman*)]
\item For every real $t$ with $0\le t\le1$, the matrix $tP+(1-t)Q$ is a density matrix.
\item Let $t$ be real with $0<t<1$, let $M=tP+(1-t)Q$ and let $O$ be a self-adjoint contraction. Then
\[
\frac t4\tr\bigl(O(P-M)\bigr)^2+\frac{1-t}4\tr\bigl(O(Q-M)\bigr)^2\le\Ent(M)-t\,\Ent(P)-(1-t)\Ent(Q).
\]
\item Let $O$ be a self-adjoint contraction. Then
\[
\frac1{16}\tr\bigl(O(P-Q)\bigr)^2\le\Ent\bigl(\tfrac12P+\tfrac12Q\bigr)-\tfrac12\Ent(P)-\tfrac12\Ent(Q).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Nonnegative multiples and sums of positive semidefinite matrices are positive semidefinite, and
$\tr(tP+(1-t)Q)=t+(1-t)=1$.

(ii) We first prove the following spectral form. Let $U,W,V$ be orthogonal, let
$p,q,m\in\R^\iota$ be nonnegative with $\sum_jp_j=\sum_jq_j=\sum_km_k=1$, let $P,Q,M$ be matrices with
\[
P_{ab}=\sum_jp_jU_{aj}U_{bj},\qquad Q_{ab}=\sum_jq_jW_{aj}W_{bj},\qquad M_{ab}=\sum_km_kV_{ak}V_{bk}
\]
and $M_{ab}=tP_{ab}+(1-t)Q_{ab}$ for all $a,b$, where $0<t<1$, and let $O$ be a self-adjoint contraction.
Then
\[
\frac t4\tr\bigl(O(P-M)\bigr)^2+\frac{1-t}4\tr\bigl(O(Q-M)\bigr)^2\le\sum_k\nml(m_k)-t\sum_j\nml(p_j)
-(1-t)\sum_j\nml(q_j).
\]
Write $c_{jk}=\ip{u_j}{v_k}^2$, $c'_{jk}=\ip{w_j}{v_k}^2$ and $\breg(x,y)=x\ln x-x\ln y-x+y$ for
$x,y\in\R$. All sums below are finite, and we exchange them freely.

Step 1 (the mixture in the eigenbasis of $M$). The decomposition of $P$ gives
$\sum_{a,b}x_aP_{ab}x_b=\sum_jp_j(\sum_aU_{aj}x_a)^2$ for every $x\in\R^\iota$, and likewise for $Q$ and $M$.
At $x=v_k$, by \cref{lem:spectral}(i) for $V$ and by $M=tP+(1-t)Q$, this gives
\[
m_k=t\sum_jc_{jk}\,p_j+(1-t)\sum_jc'_{jk}\,q_j\qquad(k\in\iota).\tag{$\ast$}
\]
If $m_k=0$, then, since $t>0$, $1-t>0$ and all terms are nonnegative, $c_{jk}p_j=c'_{jk}q_j=0$ for all $j$.

Step 2 (the entropy gap as a Bregman sum). Expanding $v_k$ in the basis $(u_j)_j$ and $u_j$ in the basis
$(v_k)_k$, \cref{lem:spectral}(i) gives $\sum_jc_{jk}=1$ for every $k$ and $\sum_kc_{jk}=1$ for every $j$.
Inserting the definition of $\breg$ and using $\sum_jp_j=\sum_km_k=1$, the linear terms cancel and
\[
\sum_j\sum_kc_{jk}\breg(p_j,m_k)=\sum_jp_j\ln p_j-\sum_k\Bigl(\sum_jc_{jk}p_j\Bigr)\ln m_k ,
\]
and likewise for $c'$ and $q$. Multiplying ($\ast$) by $\ln m_k$ and summing over $k$, we obtain
\[
t\sum_{j,k}c_{jk}\breg(p_j,m_k)+(1-t)\sum_{j,k}c'_{jk}\breg(q_j,m_k)
=\sum_k\nml(m_k)-t\sum_j\nml(p_j)-(1-t)\sum_j\nml(q_j).
\]

Step 3 (a trace bound). Put $e_{jk}=\ip{u_j}{v_k}$ and $o_{jk}=\sum_{a,b}U_{aj}O_{ab}V_{bk}$. Inserting the
decompositions of $P$ and $M$, and expanding $u_j$ in the basis $(v_k)_k$ in $\tr(OP)$ and $v_k$ in the
basis $(u_j)_j$ in $\tr(OM)$, gives
\[
\tr\bigl(O(P-M)\bigr)=\sum_j\sum_k(p_j-m_k)\,e_{jk}\,o_{jk}.
\]
By \cref{lem:spectral}(i), the symmetry of $O$ and its contraction property, $\sum_ko_{jk}^2\le\sum_aU_{aj}^2=1$
for every $j$ and $\sum_jo_{jk}^2\le\sum_bV_{bk}^2=1$ for every $k$. Write
$p_j-m_k=(\sqrt{p_j}-\sqrt{m_k})(\sqrt{p_j}+\sqrt{m_k})$. The Cauchy--Schwarz inequality on
$\iota\times\iota$ and $(\sqrt{p_j}+\sqrt{m_k})^2\le2p_j+2m_k$ give
\[
\tr\bigl(O(P-M)\bigr)^2\le\sum_{j,k}c_{jk}\bigl(\sqrt{p_j}-\sqrt{m_k}\bigr)^2\cdot
\sum_{j,k}o_{jk}^2(2p_j+2m_k)\le4\sum_{j,k}c_{jk}\bigl(\sqrt{p_j}-\sqrt{m_k}\bigr)^2 .
\]

Step 4 (Hellinger and Bregman). For real $x\ge0$ and $y>0$, $(\sqrt x-\sqrt y)^2\le\breg(x,y)$: for $x=0$
both sides equal $y$, and for $x>0$, with $a=\sqrt x$ and $b=\sqrt y$,
$\breg(a^2,b^2)-(a-b)^2=2\bigl(a(b-a)-a^2(\ln b-\ln a)\bigr)\ge0$ because $\ln(b/a)\le b/a-1$. If
$m_k=0$, Step 1 gives $c_{jk}=0$ or $p_j=0$, and since $\breg(0,0)=0$ the terms $(j,k)$ of
$\sum_{j,k}c_{jk}(\sqrt{p_j}-\sqrt{m_k})^2$ and of $\sum_{j,k}c_{jk}\breg(p_j,m_k)$ both vanish. Hence $\tr(O(P-M))^2\le4\sum_{j,k}c_{jk}\breg(p_j,m_k)$, and in the same way
$\tr(O(Q-M))^2\le4\sum_{j,k}c'_{jk}\breg(q_j,m_k)$. Multiplying by $t/4$ and $(1-t)/4$, adding and using
Step 2 proves the spectral form.

Now let $P,Q$ be density matrices and $M=tP+(1-t)Q$, a density matrix by (i). Apply the spectral form with
$U=U^P$, $W=U^Q$, $V=U^M$ and the eigenvalues $p=\lambda(P)$, $q=\lambda(Q)$, $m=\lambda(M)$; its hypotheses
and the identification of its right side with $\Ent(M)-t\Ent(P)-(1-t)\Ent(Q)$ are \cref{lem:spectral}(ii)
and (iii).

(iii) Apply (ii) with $t=\tfrac12$. Then $P-M=\tfrac12(P-Q)$ and $Q-M=-\tfrac12(P-Q)$, so both traces in (ii)
have square $\tfrac14\tr(O(P-Q))^2$, and the left side of (ii) is $\tfrac1{16}\tr(O(P-Q))^2$.
\end{proof}

For a symmetric matrix $A$ we write $\nrm A_1=\sum_j\abs{\lambda_j(A)}$ for its trace norm.

\begin{corollary}[Trace-norm form of the concavity]\label{cor:trace-norm}
For all density matrices $P,Q$,
\[
\frac1{16}\nrm{P-Q}_1^2\le\Ent\bigl(\tfrac12P+\tfrac12Q\bigr)-\tfrac12\Ent(P)-\tfrac12\Ent(Q).
\]
\end{corollary}

\begin{proof}
The matrix $A=P-Q$ is symmetric. Let $U=U^A$, $\lambda_k=\lambda_k(A)$, $t_k=1$ if $\lambda_k\ge0$ and
$t_k=-1$ otherwise, and $O_{ab}=\sum_kt_kU_{ak}U_{bk}$. Then $O$ is symmetric, and since $t_k^2=1$,
\cref{lem:spectral}(i) gives $\sum_a(\sum_bO_{ab}v_b)^2=\sum_k(\sum_bU_{bk}v_b)^2=\sum_av_a^2$; so $O$ is a
self-adjoint contraction. By the eigenvector equation of \cref{lem:spectral}(ii) and by
\cref{lem:spectral}(i), $\tr(OA)=\sum_kt_k\lambda_k=\sum_k\abs{\lambda_k}=\nrm A_1$, and
\cref{prop:concavity}(iii) for this $O$ is the claim.
\end{proof}

\begin{proposition}[Schur multipliers increase the entropy]\label{prop:schur-entropy}
Let $\rho$ be a density matrix and $K$ a positive semidefinite matrix with $K_{aa}=1$ for every $a\in\iota$.
Then $\rho\had K$ is a density matrix and $\Ent(\rho)\le\Ent(\rho\had K)$.
\end{proposition}

\begin{proof}
By the Schur product theorem $\rho\had K$ is positive semidefinite, and
$\tr(\rho\had K)=\sum_a\rho_{aa}K_{aa}=\tr\rho=1$.

For the inequality let $\sigma=\rho\had K$, $R=U^\rho$, $r=\lambda(\rho)$, $V=U^\sigma$ and
$s=\lambda(\sigma)$. By \cref{lem:spectral}(ii) and (iii), $r\ge0$, $\rho_{ab}=\sum_jr_jR_{aj}R_{bj}$ and
$s_k=\sum_{a,b}V_{ak}\sigma_{ab}V_{bk}$. Put
\[
D_{kj}=\sum_a\sum_b(V_{ak}R_{aj})K_{ab}(V_{bk}R_{bj}).
\]
By the definition of positive semidefiniteness (\cref{sec:conventions}), applied to $K$ and the vector
$(V_{ak}R_{aj})_a$, $D_{kj}\ge0$. Substituting $\sigma_{ab}=\rho_{ab}K_{ab}$ and the decomposition of $\rho$
gives $s_k=\sum_jD_{kj}r_j$. By \cref{lem:spectral}(i) for $V$ and for $R$, and $K_{aa}=1$,
$\sum_kD_{kj}=\sum_aR_{aj}^2K_{aa}=1$, and in the same way, with the roles of $R$ and $V$ exchanged,
$\sum_jD_{kj}=1$. Jensen's inequality for the concave function $\nml$ on $[0,\infty)$, with the weights
$(D_{kj})_j$ at the points $r_j$, gives $\sum_jD_{kj}\nml(r_j)\le\nml(s_k)$ for every $k$. Summing over $k$
and using $\sum_kD_{kj}=1$ gives $\sum_j\nml(r_j)\le\sum_k\nml(s_k)$, which is $\Ent(\rho)\le\Ent(\sigma)$ by
\cref{lem:spectral}(ii).
\end{proof}

The remaining results concern random density matrices indexed by $\Bool^n$ and their uniform means
(\cref{def:mean}). The argument, which charges the bias of one coordinate at a time to the entropy, follows
Lemma~4.1 of Nayak and its use in Section~4.4 of his paper \cite{Nayak1999}.

\begin{theorem}[Entropy budget for predictable biases]\label{thm:entropy-budget}
Let $n\in\N$ and let $\rho\colon\Bool^n\to\R^{\iota\times\iota}$ be such that $\rho(\sigma)$ is a density
matrix for every $\sigma\in\Bool^n$.
\begin{enumerate}[label=(\roman*)]
\item Let $O_k(\sigma)$, for $k\in\nset n$ and $\sigma\in\Bool^n$, be self-adjoint contractions such that
$O_k(\sigma)=O_k(\sigma')$ whenever $k\in\nset n$ and $\sigma,\sigma'\in\Bool^n$ satisfy $\sigma_j=\sigma'_j$ for
all $j<k$ (we call such a family \emph{predictable}). Then
\[
\sum_{k<n}\Bigl(\Ex_\sigma\rad(\sigma_k)\tr\bigl(O_k(\sigma)\rho(\sigma)\bigr)\Bigr)^2
\le4\Bigl(\Ent\bigl(\Ex_\sigma\rho(\sigma)\bigr)-\Ex_\sigma\Ent\bigl(\rho(\sigma)\bigr)\Bigr).
\]
\item Let $O_0,\dots,O_{n-1}$ be self-adjoint contractions. Then
\[
\sum_{k<n}\Bigl(\Ex_\sigma\rad(\sigma_k)\tr\bigl(O_k\rho(\sigma)\bigr)\Bigr)^2
\le4\Bigl(\Ent\bigl(\Ex_\sigma\rho(\sigma)\bigr)-\Ex_\sigma\Ent\bigl(\rho(\sigma)\bigr)\Bigr).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Induction on $n$, for all $\rho$ and all families $O$ at once. For $n=0$ the left side is an empty
sum and $\Bool^0$ has one element, so the right side is $0$.

Let $\rho$ and $O$ be as in (i) on $\Bool^{n+1}$. For $b\in\Bool$, $\sigma\in\Bool^n$ and $k\in\nset n$ put
$\rho_b(\sigma)=\rho(b,\sigma)$ and $O^b_k(\sigma)=O_{k+1}(b,\sigma)$; the family $O^b$ is again predictable,
because $(b,\sigma)$ and $(b,\sigma')$ agree in all coordinates below $k+1$ when $\sigma$ and $\sigma'$
agree in all coordinates below $k$. Put $P=\Ex_\sigma\rho_\tru(\sigma)$ and $Q=\Ex_\sigma\rho_\fls(\sigma)$,
density matrices by the facts after \cref{def:mean}, and
$\beta^b_k=\Ex_\sigma\rad(\sigma_k)\tr(O^b_k(\sigma)\rho_b(\sigma))$. By the induction hypothesis,
\[
\sum_{k<n}(\beta^b_k)^2\le4\bigl(\Ent(\Ex_\sigma\rho_b(\sigma))-\Ex_\sigma\Ent(\rho_b(\sigma))\bigr)
\qquad(b\in\{\tru,\fls\}).
\]
We split the sum over $k<n+1$ into the term $k=0$ and the terms $k+1$ with $k\in\nset n$, and we split
every mean over $\Bool^{n+1}$ off its first coordinate (the facts after \cref{def:mean}).

The term $k=0$. Agreement on all coordinates below $0$ is vacuous, so the predictability hypothesis makes
$O_0$ constant, equal to $O_\ast$ say. With $\rad(\tru)=1$, $\rad(\fls)=-1$ and the linearity of the mean
and the trace, the bias of coordinate $0$ is $\tfrac12\tr(O_\ast(P-Q))$, and by \cref{prop:concavity}(iii)
its square is at most $4\bigl(\Ent(\tfrac12P+\tfrac12Q)-\tfrac12\Ent(P)-\tfrac12\Ent(Q)\bigr)$.

The terms $k+1$. Since coordinate $k+1$ of $(b,\sigma)$ is $\sigma_k$, the bias of coordinate $k+1$ is
$\tfrac12\beta^\tru_k+\tfrac12\beta^\fls_k$, and $(\tfrac12x+\tfrac12y)^2\le\tfrac12x^2+\tfrac12y^2$. By the
induction hypotheses, the sum of these squares is at most
$2\bigl(\Ent(P)-\Ex_\sigma\Ent(\rho_\tru(\sigma))\bigr)+2\bigl(\Ent(Q)-\Ex_\sigma\Ent(\rho_\fls(\sigma))\bigr)$.

Adding the two bounds, the terms $\pm2\Ent(P)$ and $\pm2\Ent(Q)$ cancel, and since
$\Ex_\sigma\rho(\sigma)=\tfrac12P+\tfrac12Q$ and
$\Ex_\sigma\Ent(\rho(\sigma))=\tfrac12\Ex_\sigma\Ent(\rho_\tru(\sigma))+\tfrac12\Ex_\sigma\Ent(\rho_\fls(\sigma))$,
the total is at most $4\bigl(\Ent(\Ex_\sigma\rho(\sigma))-\Ex_\sigma\Ent(\rho(\sigma))\bigr)$.

(ii) is (i) for the family $O_k(\sigma)=O_k$, which satisfies the hypothesis of (i).
\end{proof}

The proof of \cref{thm:width} applies \cref{thm:entropy-budget}(ii) to density matrices on a finite
group (\cref{prop:scale-budget}). The classical case, with diagonal matrices, reads as follows; it is used
in \cref{sec:importance}.

\begin{corollary}[Classical entropy budget]\label{cor:classical-budget}
Let $n\in\N$, $Z\colon\Bool^n\to\iota$, and let $o_k\colon\Bool^n\times\iota\to\R$, $k\in\nset n$, satisfy
$\abs{o_k(\sigma,g)}\le1$ for all $k,\sigma,g$ and $o_k(\sigma,g)=o_k(\sigma',g)$ for all $g\in\iota$
whenever $\sigma_j=\sigma'_j$ for all $j<k$. Then
\[
\sum_{k<n}\Bigl(\Ex_\sigma\rad(\sigma_k)\,o_k\bigl(\sigma,Z(\sigma)\bigr)\Bigr)^2\le4\ln\card\iota .
\]
\end{corollary}

\begin{proof}
For $z\in\iota$ let $\delta^z=\diag(\ind{g=z})_{g\in\iota}$, and for $o\in\R^\iota$ let $\diag(o)$ be the
diagonal matrix with diagonal $o$. The matrix $\delta^z$ is a density matrix (its quadratic form at $c$ is
$c_z^2$ and its trace is $1$); if $\abs{o_g}\le1$ for every $g$, then $\diag(o)$ is a self-adjoint
contraction, since $\sum_a(o_av_a)^2\le\sum_av_a^2$; and $\tr(\diag(o)\,\delta^z)=o_z$. Apply
\cref{thm:entropy-budget}(i) with $\rho(\sigma)=\delta^{Z(\sigma)}$ and $O_k(\sigma)=\diag(o_k(\sigma,\cdot))$,
which are predictable by the hypothesis on $o$. Its left side is the left side of the corollary. On its
right side, $\Ent(\Ex_\sigma\rho(\sigma))\le\ln\card\iota$, since a mean of density matrices is a density
matrix (the facts after \cref{def:mean}) and by \cref{lem:spectral}(iii), and
$\Ex_\sigma\Ent(\rho(\sigma))\ge0$ by \cref{lem:spectral}(iii) and the monotonicity of the mean.
\end{proof}


\subsection{Cones and support functions}\label{sec:width-cones}

This subsection and the next two prove \cref{thm:width}: for a finite group $G$ of order $N$, the mean
over random signs of the support function of a truncated energy cone is at most a constant times
$\sqrt{\ln N\cdot\sum_i(t_il_i)^2}$. The proof selects, for every sign vector, a function of negative
type that nearly attains the support function, and charges the resulting biases to the entropy of one
chain of states on $G$ (\cref{prop:scale-budget}); the entropy of a density matrix of size $N$ is at most
$\ln N$ (\cref{lem:spectral}(iii)). \Cref{thm:width} is used in \cref{sec:convex} to show that discrepancy
bodies of energy cones are large (\cref{prop:large-body}).

\begin{lemma}[Cones and support functions]\label{lem:cone-support}
Let $C\subseteq\R^m$ be a nonnegative cone, let $G$ be a finite group, $s\in G^m$ and $w\in\R^m$.
\begin{enumerate}[label=(\arabic*)]
\item For all $l,x\in\R^m$ the set $\{\ip xz:z\in\trunc Cl\}$ is bounded above.
\item $0\in\ec sw$. If $w_i\ge0$ for all $i\in\nset m$, then $z_i\ge0$ for all $z\in\ec sw$ and
$i\in\nset m$, and $\ec sw$ is a nonnegative cone.
\item If $w_i\ge0$ for all $i$, $l\in\R^m$, $z\in\trunc{\ec sw}l$ and $x\in\R^m$, then
$\ip xz\le\hK{\trunc{\ec sw}l}(x)$.
\item If $l_i\ge0$ for all $i$, $x\in\R^m$ and $\varepsilon>0$, then there is $z\in\trunc{\ec sw}l$ with
$\hK{\trunc{\ec sw}l}(x)-\varepsilon<\ip xz$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $z\in\trunc Cl$ we have $0\le z_i\le l_i$, so $\ip xz\le\sum_i\abs{x_i}\abs{l_i}$.

(2) The zero function is of negative type, functions of negative type are nonnegative, and their sums
and nonnegative multiples are of negative type (\cref{prop:negtype}(i)); since
$(w_id(s_i))_i+(w_id'(s_i))_i=(w_i(d+d')(s_i))_i$ and $c(w_id(s_i))_i=(w_i(cd)(s_i))_i$, all claims
follow.

(3), (4) Let $A=\{\ip xz:z\in\trunc{\ec sw}l\}$. In (3), $A$ is bounded above by (1) and (2) and contains
$\ip xz$, so $\ip xz\le\sup A$. In (4), $A$ contains $\ip x0=0$ because $0\le l$. If $A$ is bounded
above, the support function is $\sup A$ and some element of $A$ exceeds $\sup A-\varepsilon$; otherwise
the support function is $0$ and some element of $A$ exceeds $0$.
\end{proof}

\subsection{Invariant kernel matrices and the chain of states}\label{sec:width-states}

\begin{definition}[Invariant kernel matrices, symmetrised translations and kernel products]\label{def:states}
Let $G$ be a finite group of order $N$. For $f\colon G\to\R$ the \emph{invariant kernel matrix} $\ist f$
is the real $G\times G$ matrix with entries $(\ist f)_{a,b}=N^{-1}f(a^{-1}b)$. For $s\in G$ the
\emph{symmetrised translation} $\str s$ is the real $G\times G$ matrix with entries
\[
(\str s)_{a,b}=\tfrac12\bigl(\ind{b=as}+\ind{a=bs}\bigr).
\]
Let $m\in\N$, let $(d_\sigma)_{\sigma\in\Bool^m}$ be a family of functions $G\to\R$ and let
$\tau\colon\N\to\R$. The \emph{kernel products} $\kp J\colon G\to\R$, $J\in\N$, are defined by
\[
\kp0(g)=1,\qquad \kp{J+1}(g)=\kp J(g)\cdot\Ex_\sigma\exp\bigl(-\tau_J\,d_\sigma(g)\bigr).
\]
\end{definition}

For inversion-symmetric $f$ the trace of $\str s\ist f$ is $f(s)$, and multiplying $\ist f$ entrywise by
a Gaussian kernel gives the invariant kernel matrix of the product function. This turns the biases of
the selected functions at the scale $\tau_J$ into traces against the Schur products
$\ist{\kp J}\had\gk{\tau_J}{d_\sigma}$, whose mean is the next state $\ist{\kp{J+1}}$ of one chain along
the scales $\tau_0,\tau_1,\dots$.

\begin{proposition}[Chain of states and budget of one scale]\label{prop:scale-budget}
Let $G$ be a finite group, let $m\in\N$, let $(d_\sigma)_{\sigma\in\Bool^m}$ be a family of functions
$G\to\R$, let $\tau\colon\N\to\R$, and let $\kp J$, $J\in\N$, be the kernel products of
\cref{def:states}.
\begin{enumerate}[label=(\arabic*)]
\item If every $d_\sigma$ is of negative type, then $\kp J(g^{-1})=\kp J(g)$ for all $J\in\N$ and $g\in G$.
\item For every $J\in\N$,
$\ist{\kp{J+1}}=\Ex_\sigma\bigl(\ist{\kp J}\had\gk{\tau_J}{d_\sigma}\bigr)$.
\item If every $d_\sigma$ is of negative type and $\tau_J\ge0$ for all $J\in\N$, then $\ist{\kp J}$ is a
density matrix for every $J\in\N$.
\item If $\tau_J\ge0$ for all $J\in\N$, $g\in G$, $B\in\R$ and $d_\sigma(g)\le B$ for all $\sigma$, then
$\exp\bigl(-B\sum_{j<J}\tau_j\bigr)\le\kp J(g)$ for every $J\in\N$.
\item If every $d_\sigma$ is of negative type and $\tau_J\ge0$ for all $J\in\N$, then for every
$s\in G^m$, every $I\subseteq\nset m$ and every $J\in\N$,
\[
\sum_{i\in I}\Bigl(\Ex_\sigma\rad(\sigma_i)\,\kp J(s_i)\exp\bigl(-\tau_Jd_\sigma(s_i)\bigr)\Bigr)^2
\le4\Bigl(\Ent\bigl(\ist{\kp{J+1}}\bigr)-\Ent\bigl(\ist{\kp J}\bigr)\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $N=\card G\ge1$. We first record three facts on the matrices of \cref{def:states}.

(a) Since $a=bs$ if and only if $b=as^{-1}$, $(\str s)_{a,b}=\frac12(\ind{b=as}+\ind{b=as^{-1}})$, so
$(\str sv)_a=\frac12(v(as)+v(as^{-1}))$ for $v\in\R^G$. The matrix $\str s$ is symmetric, and it is a
self-adjoint contraction: since $(\frac{x+y}2)^2\le\frac{x^2+y^2}2$ and $a\mapsto as^{\pm1}$ are
bijections of $G$, $\sum_a(\str sv)_a^2\le\sum_av(a)^2$.

(b) If $f(g^{-1})=f(g)$ for all $g$, then $\tr(\str s\ist f)=f(s)$. Indeed the term of
$\sum_a\sum_b(\str s)_{a,b}(\ist f)_{b,a}$ at $(a,b)$ is
$\frac1{2N}(\ind{b=as}+\ind{b=as^{-1}})f(b^{-1}a)$, and $b^{-1}a$ is $s^{-1}$ if $b=as$ and $s$ if
$b=as^{-1}$; since $f(s^{-1})=f(s)$, each $a$ contributes $f(s)/N$ (also when $s=s^{-1}$, where both
indicators are $1$ at the same $b$).

(c) For $f,d\colon G\to\R$ and $t\in\R$, the invariant kernel matrix of $g\mapsto f(g)\exp(-t\,d(g))$ is
$\ist f\had\gk td$, as both have the entry $N^{-1}f(a^{-1}b)\exp(-t\,d(a^{-1}b))$ at $(a,b)$. The state
$\ist1=N^{-1}vv^\top$, with $v$ the vector of ones, is a density matrix: it is positive semidefinite and
its trace is $1$.

(1) By induction on $J$, since $d_\sigma(g^{-1})=d_\sigma(g)$ by \cref{def:negtype}.

(2) A uniform mean of matrices is taken entrywise. By (c) and linearity of the mean, the entry of the
right side at $(a,b)$ is $N^{-1}\kp J(a^{-1}b)\,\Ex_\sigma\exp(-\tau_Jd_\sigma(a^{-1}b))=
N^{-1}\kp{J+1}(a^{-1}b)$.

(3) By induction on $J$; the case $J=0$ is (c). If $\ist{\kp J}$ is a density matrix, then for every
$\sigma$ the kernel $\gk{\tau_J}{d_\sigma}$ is positive semidefinite (as $\tau_J\ge0$, \cref{def:negtype})
with diagonal entries $\exp(-\tau_Jd_\sigma(1))=1$ (\cref{prop:negtype}(i)), so $\ist{\kp J}\had\gk{\tau_J}{d_\sigma}$ is a density matrix by
\cref{prop:schur-entropy}. A uniform mean of density matrices is a density matrix (\cref{def:mean}), and
(2) concludes.

(4) By induction on $J$. Since $\tau_J\ge0$, $\exp(-B\tau_J)\le\exp(-\tau_Jd_\sigma(g))$ for every
$\sigma$, hence $\exp(-B\tau_J)\le\Ex_\sigma\exp(-\tau_Jd_\sigma(g))$ by monotonicity of the mean;
multiplying this with the induction hypothesis, both sides being nonnegative, gives the case $J+1$.

(5) For $\sigma\in\Bool^m$ put $\rho(\sigma)=\ist{\kp J}\had\gk{\tau_J}{d_\sigma}$, a density matrix as in
the proof of (3). For $i\in\nset m$ let $O_i=\str{s_i}$ if $i\in I$ and $O_i=0$ otherwise; each $O_i$ is a
self-adjoint contraction by (a). \Cref{thm:entropy-budget}(ii) gives
\[
\sum_{i<m}\Bigl(\Ex_\sigma\rad(\sigma_i)\tr\bigl(O_i\rho(\sigma)\bigr)\Bigr)^2\le
4\Bigl(\Ent\bigl(\Ex_\sigma\rho(\sigma)\bigr)-\Ex_\sigma\Ent\bigl(\rho(\sigma)\bigr)\Bigr).
\]
For $i\in I$, $\rho(\sigma)=\ist f$ with $f(g)=\kp J(g)\exp(-\tau_Jd_\sigma(g))$ by (c), and $f$ is
inversion-symmetric by (1) and the symmetry of $d_\sigma$; by (b),
$\tr(O_i\rho(\sigma))=\kp J(s_i)\exp(-\tau_Jd_\sigma(s_i))$. For $i\notin I$ the summand is $0$. So the
left side is that of (5). On the right, $\Ex_\sigma\rho(\sigma)=\ist{\kp{J+1}}$ by (2), and
$\Ent(\ist{\kp J})\le\Ent(\rho(\sigma))$ for every $\sigma$ by \cref{prop:schur-entropy}, so
$\Ent(\ist{\kp J})\le\Ex_\sigma\Ent(\rho(\sigma))$.
\end{proof}

\subsection{The width estimate}\label{sec:width-main}

\begin{theorem}[Width of the truncated energy cone]\label{thm:width}
Let $G$ be a finite group of order $N$, let $m\in\N$ and $s\in G^m$, and let $w,l,t\in\R^m$ with $w_i>0$,
$l_i>0$ and $t_i\ge0$ for all $i\in\nset m$. Put $K=\trunc{\ec sw}l$. Then
\[
\Ex_\sigma\hK K\bigl((t_i\rad(\sigma_i))_{i<m}\bigr)\le4e^2\sqrt{\ln N\cdot\sum_{i<m}(t_il_i)^2}.
\]
\end{theorem}

The coordinates live on different scales: coordinate $i$ is probed by the Gaussian kernel at a scale
$\tau_{J_i}$ comparable to $w_i/l_i$.
Applying the entropy budget at each scale separately would charge $\ln N$ to every scale. The proof
instead multiplies the kernels of all scales into one chain: the state at scale $j+1$ is the mean of the
Schur products of the state at scale $j$ (\cref{prop:scale-budget}(2)), so the entropy increments of the
scales telescope and sum to at most $\ln N$. The price is the factor $\kp{J_i}(s_i)$ by which the earlier
scales damp the bias of coordinate $i$; since the scales grow geometrically, the earlier scales add up to
less than $\tau_{J_i}$, and this factor is at least $e^{-1}$.

\begin{proof}
Write $x^\sigma=(t_i\rad(\sigma_i))_{i<m}$ for $\sigma\in\Bool^m$, $h(\sigma)=\hK K(x^\sigma)$, and $R$ for
the right side; $\ln N\ge0$. Fix $\varepsilon>0$ and put $\gamma=\varepsilon/(3m+1)$, so that
$(em+1)\gamma\le\varepsilon$. It suffices to show $\Ex_\sigma h(\sigma)\le R+(em+1)\gamma$.

Step 1 (near-optimal functions). For each $\sigma$, \cref{lem:cone-support}(4) gives $d_\sigma\colon
G\to\R$ of negative type with $w_id_\sigma(s_i)\le l_i$ for all $i$ and
$h(\sigma)-\gamma<A(\sigma,\sigma)$, where for $\xi,\xi'\in\Bool^m$
\[
A(\xi,\xi')=\sum_{i<m}t_i\rad(\xi_i)\,w_id_{\xi'}(s_i).
\]
Since $(w_id_{\xi'}(s_i))_i\in K$ and $w\ge0$, \cref{lem:cone-support}(3) gives
$A(\xi,\xi')\le h(\xi)$ for all $\xi,\xi'$.

Step 2 (normalised energies). Put $X_i(\sigma)=w_id_\sigma(s_i)/l_i\in[0,1]$ (as $d_\sigma\ge0$ by
\cref{prop:negtype}(i)) and $a_i=\Ex_\sigma\rad(\sigma_i)X_i(\sigma)$. Taking the mean of
$h(\sigma)-\gamma<A(\sigma,\sigma)$ (\cref{def:mean}) gives
\[
\Ex_\sigma h(\sigma)\le\sum_{i<m}t_il_ia_i+\gamma .
\]

Step 3 (approximate monotonicity). Let $t_i>0$ and $\sigma\in\Bool^m$, and put $\sigma^+=\sigma^{i\to\tru}$,
$\sigma^-=\sigma^{i\to\fls}$. Only coordinate $i$ of $\sigma^+$ and $\sigma^-$ differs, so
$A(\sigma^+,\xi')-A(\sigma^-,\xi')=2t_iw_id_{\xi'}(s_i)$ for every $\xi'$. Adding the inequalities
$h(\sigma^\pm)-\gamma<A(\sigma^\pm,\sigma^\pm)$, $A(\sigma^+,\sigma^-)\le h(\sigma^+)$ and
$A(\sigma^-,\sigma^+)\le h(\sigma^-)$ gives $2t_iw_i(d_{\sigma^+}(s_i)-d_{\sigma^-}(s_i))>-2\gamma$, that is
\[
X_i(\sigma^+)-X_i(\sigma^-)\ge-\delta_i,\qquad \delta_i=\frac{\gamma}{t_il_i}.
\]

Step 4 (scales). Put $\tau_0=(\sum_il_i/w_i+1)^{-1}$, so $0<\tau_0\le w_i/l_i$ for all $i$, and let $J_i$
be the largest $k\in\N$ with $2^k\le n_i$, $n_i\ge1$ the integer part of $w_i/(l_i\tau_0)$. Then
$2^{J_i}\le n_i\le w_i/(l_i\tau_0)<n_i+1\le2^{J_i+1}$. Put $\tau_j=\tau_02^j$ and
$u_i=\tau_{J_i}l_i/w_i$; thus $\frac12<u_i\le1$ and $\tau_{J_i}d_\sigma(s_i)=u_iX_i(\sigma)$.

Step 5 (biases). Put $\beta_i=-\Ex_\sigma\rad(\sigma_i)e^{-u_iX_i(\sigma)}$ and let $t_i>0$. For real
$u,p,q,\delta$ with $0\le u\le1$, $0\le p\le1$, $\delta\ge0$ and $p-q\ge-\delta$,
\[
ue^{-u}(p-q)-\delta\le e^{-uq}-e^{-up}:
\]
by $1+y\le e^y$, $e^{-uq}-e^{-up}\ge ue^{-up}(p-q)$; if $p\ge q$ use $e^{-up}\ge e^{-u}$, and if $p<q$
use $ue^{-up}(p-q)\ge-\delta$ (as $0\le ue^{-up}\le1$) and $ue^{-u}(p-q)\le0$. Flipping coordinate $i$ is
an involution of $\Bool^m$, so $\Ex_\sigma\rad(\sigma_i)F(\sigma)=\frac12\Ex_\sigma(F(\sigma^+)-F(\sigma^-))$
for every $F\colon\Bool^m\to\R$. Applying this to $F=X_i$ and $F=e^{-u_iX_i}$, and the inequality to
$p=X_i(\sigma^+)$, $q=X_i(\sigma^-)$, $\delta=\delta_i$ (Step 3), gives
\[
u_ie^{-u_i}a_i-\tfrac12\delta_i\le\beta_i .
\]

Step 6 (the entropy budget). Let $P=\{i\in\nset m:t_i>0\}$, let $J^\ast$ be the largest $J_i$ ($J^\ast=0$
if $m=0$), and let $\kp J$ be the kernel products of $(d_\sigma)_\sigma$ with the scales $\tau$. Since
$d_\sigma(s_i)\le l_i/w_i$ for all $\sigma$ and $(l_i/w_i)\sum_{j<J_i}\tau_j\le(l_i/w_i)\tau_02^{J_i}\le1$,
\cref{prop:scale-budget}(4) gives $\kp{J_i}(s_i)\ge e^{-1}$. For $j\le J^\ast$ let
$I_j=\{i\in P:J_i=j\}$. For $i\in I_j$ the mean in \cref{prop:scale-budget}(5) is $-\kp j(s_i)\beta_i$, and
$\kp j(s_i)^2\beta_i^2\ge e^{-2}\pos{\beta_i}^2$, so
\[
e^{-2}\sum_{i\in I_j}\pos{\beta_i}^2\le4\Bigl(\Ent\bigl(\ist{\kp{j+1}}\bigr)-\Ent\bigl(\ist{\kp j}\bigr)\Bigr).
\]
The sets $I_j$, $j\le J^\ast$, partition $P$. Summing over $j$, the right sides telescope to
$4(\Ent(\ist{\kp{J^\ast+1}})-\Ent(\ist{\kp0}))$, which is at most $4\ln N$ because all $\ist{\kp J}$ are
density matrices (\cref{prop:scale-budget}(3)) and \cref{lem:spectral}(iii) applies. Hence
\[
\sum_{i\in P}\pos{\beta_i}^2\le4e^2\ln N .
\]

Step 7 (from biases back to $a_i$). Let $i\in P$. Then $a_i\le2e\pos{\beta_i}+e\delta_i$: this is clear
if $a_i\le0$, and if $a_i>0$ it follows from Step 5 because $u_ie^{-u_i}\ge\frac1{2e}$ for
$\frac12\le u_i\le1$.

Step 8 (summation). Since $t_i=0$ for $i\notin P$, Step 7, the Cauchy--Schwarz inequality, Step 6 and
$\card P\le m$ give
\[
\sum_{i<m}t_il_ia_i\le2e\Bigl(\sum_{i\in P}(t_il_i)^2\Bigr)^{1/2}\Bigl(\sum_{i\in P}\pos{\beta_i}^2\Bigr)^{1/2}
+em\gamma\le R+em\gamma .
\]
With Step 2, $\Ex_\sigma h(\sigma)\le R+(em+1)\gamma$.
\end{proof}

\section{Volume and partial colouring}\label{sec:convex}


This section turns the width estimate of \cref{thm:width} into a partial colouring. By the
Brunn--Minkowski inequality (\cref{prop:brunn-minkowski}) the set of right-hand sides $b$ whose
discrepancy body $\disc{\ec sw}b$ has large volume is convex. Averaging a support function over a box
(\cref{lem:box}), conic duality (\cref{prop:conic-duality}) and \cref{thm:width} show that for every
choice of positive costs $l$ this set contains a point of small cost (\cref{prop:large-body}); a
separation argument then gives a constant right-hand side (\cref{prop:minimax}). Finally a body of large
volume contains a point $x/64$ with $x\in\{-1,0,1\}^m$ and many entries $-1$
(\cref{prop:partial-colouring}). \Cref{prop:minimax,prop:partial-colouring} are the two inputs of the
support reduction of \cref{sec:sparsification}.

For sets $A,B$ in a real vector space and $a,c\in\R$ we write $aA+cB=\{ax+cy:x\in A,\ y\in B\}$, and
$e_i\in\R^m$ is the $i$-th unit vector.

\subsection{The Brunn--Minkowski inequality and averages over a box}\label{sec:convex-bm}

The following is the Brunn--Minkowski inequality for compact convex sets.

\begin{proposition}[Brunn--Minkowski inequality]\label{prop:brunn-minkowski}
Let $m\in\N$, let $A,B\subseteq\R^m$ be compact and convex, and let $0<\lambda<1$. Then
\[
\vol(A)^\lambda\vol(B)^{1-\lambda}\le\vol\bigl(\lambda A+(1-\lambda)B\bigr).
\]
\end{proposition}

\begin{lemma}[Convex functions on a box]\label{lem:box}
Let $m\in\N$, let $t\in\R^m$ with $t_i>0$ for all $i$, and let $F\colon\R^m\to\R$ be convex and
continuous. Then
\[
\int_{[-t,t]}F(x)\,dx\le\Bigl(\prod_{i<m}2t_i\Bigr)\,\Ex_\sigma F\bigl((t_i\rad(\sigma_i))_{i<m}\bigr).
\]
\end{lemma}

\begin{proof}
For $\sigma\in\Bool^m$ let $v_\sigma=(t_i\rad(\sigma_i))_i$ and
$\omega_\sigma(x)=\prod_{i<m}\frac12\bigl(1+\rad(\sigma_i)x_i/t_i\bigr)$. Since
$\sum_{b\in\Bool}\frac12(1+\rad(b)y)=1$ and $\sum_{b\in\Bool}\frac12(1+\rad(b)y)\rad(b)=y$, expanding
products gives $\sum_\sigma\omega_\sigma(x)=1$ and $\sum_\sigma\omega_\sigma(x)v_\sigma=x$ for every
$x\in\R^m$, and $\omega_\sigma(x)\ge0$ for $x\in[-t,t]$. By Jensen's inequality,
$F(x)\le\sum_\sigma\omega_\sigma(x)F(v_\sigma)$ on $[-t,t]$. Both sides are continuous, hence integrable on
the compact box, and the restriction of $\vol$ to $[-t,t]$ is the product of the one-dimensional
measures, so $\int_{[-t,t]}\omega_\sigma=\prod_i\int_{-t_i}^{t_i}\frac12(1+\rad(\sigma_i)x/t_i)\,dx=
\prod_it_i$. Integrating,
$\int_{[-t,t]}F\le\prod_it_i\sum_\sigma F(v_\sigma)=(\prod_i2t_i)\,\Ex_\sigma F(v_\sigma)$.
\end{proof}

\subsection{Conic duality}\label{sec:convex-duality}

We use two separation theorems of Mathlib: a point outside a closed convex subset of $\R^m$, and a compact
convex set disjoint from a closed convex set, are strictly separated by a linear functional
$r\mapsto\ip r\zeta$.

\begin{proposition}[Conic duality]\label{prop:conic-duality}
Let $C\subseteq\R^m$ be a nonnegative cone, let $l\in\R^m$ with $l_i>0$ for all $i$, let $x\in\R^m$ and
$T\in\R$ with $\hK{\trunc Cl}(x)<T$. Then there is $r\in\R^m$ with
\[
\sum_{i<m}l_i\abs{r_i}\le T\qquad\text{and}\qquad\ip{x-r}z\le0\quad\text{for all }z\in C .
\]
\end{proposition}

\begin{proof}
The set $\{\ip xz:z\in\trunc Cl\}$ is bounded above (\cref{lem:cone-support}(1)) and contains $0$, so
its supremum $\hK{\trunc Cl}(x)$ is nonnegative and $T>0$. Suppose that no $r$ exists. Then the compact
convex set $U=\{r:\sum_il_i\abs{r_i}\le T\}$ and the closed convex set
$Q=\{r:\ip{x-r}z\le0\text{ for all }z\in C\}$ are disjoint, and there are $\zeta\in\R^m$ and $u<v$ with
$\ip r\zeta<u$ on $U$ and $\ip q\zeta>v$ on $Q$. As $0\in U$ and $x\in Q$, $u>0$ and $\ip x\zeta>v$;
testing $U$ at $\pm(T/l_i)e_i$ gives $T\abs{\zeta_i}<ul_i$.

If $\ip yz\le0$ for all $z\in C$, then $\ip y\zeta\le0$: otherwise $x-\theta y\in Q$ for
$\theta=(\ip x\zeta-v)/\ip y\zeta+1>0$, while $\ip{x-\theta y}\zeta=v-\ip y\zeta<v$. Put
$\zeta'=(T/u)\zeta$. It lies in the closure $\bar C$ of $C$: otherwise, $\bar C$ being closed and convex,
some $y$ and $c$ satisfy $\ip z y<c<\ip{\zeta'}y$ for all $z\in\bar C$; then $c>0$ as $0\in C$, and
$\ip zy\le0$ for all $z\in C$ as $C$ is closed under nonnegative multiples, so
$\ip{\zeta'}y=(T/u)\ip y\zeta\le0<c$. But
$\zeta'$ also lies in the open set $\{w:w_i<l_i\text{ for all }i,\ \ip xw>T\}$, since
$\zeta'_i\le T\abs{\zeta_i}/u<l_i$ and $\ip x{\zeta'}>(T/u)v>T$. Hence this open set contains a point
$z\in C$; then $z\in\trunc Cl$ and $\hK{\trunc Cl}(x)\ge\ip xz>T$, a contradiction.
\end{proof}

\subsection{Discrepancy bodies}\label{sec:convex-bodies}

\begin{definition}[Discrepancy bodies]\label{def:disc}
For $C\subseteq\R^m$ and $b\in\R^m$ the \emph{discrepancy body} is
\[
\disc Cb=\bigl\{x\in\R^m:\abs{x_i}\le1\text{ for all }i\in\nset m,\ \abs{\ip xz}\le\ip bz\text{ for all }
z\in C\bigr\}.
\]
\end{definition}

We use the following observations. Let $C\subseteq\R^m$ and $b,b'\in\R^m$. The body $\disc Cb$ is an
intersection of closed sets inside the cube $[-1,1]^m$, hence closed and compact. If $a,c\ge0$ and
$a+c=1$, then $ax+cy\in\disc C{ab+cb'}$ for $x\in\disc Cb$ and $y\in\disc C{b'}$, by the triangle
inequality; hence $\disc Cb$ is convex and
$\lambda\disc Cb+(1-\lambda)\disc C{b'}\subseteq\disc C{\lambda b+(1-\lambda)b'}$ for $0\le\lambda\le1$.
With $x$ also $-x$ lies in $\disc Cb$. If $C$ is a nonnegative cone, then $\disc Cb\subseteq\disc C{b'}$
whenever $b\le b'$, since $z\ge0$ for $z\in C$, and $[-1,1]^m\subseteq\disc C{(1,\dots,1)}$, since
$\abs{\ip xz}\le\sum_iz_i$ for $x\in[-1,1]^m$ and $z\in C$. Finally let $C$ be a nonnegative cone,
$l\in\R^m$ with $l\ge0$, and $F=\hK{\trunc Cl}$. For every $x$ the set $\{\ip xz:z\in\trunc Cl\}$ is
bounded above (\cref{lem:cone-support}(1)) and contains $0$, so $F(x)$ is its supremum, $F(x)\ge0$, and
$F(x)\le F(y)+\sum_il_i\abs{x_i-y_i}$ for all $x,y$, because $\ip xz\le\ip yz+\sum_il_i\abs{x_i-y_i}$ for
$0\le z\le l$. For $m=0$, $F$ is constant. Otherwise the preceding bound is at most
$(\sum_il_i)\max_i\abs{x_i-y_i}$, so $F$ is continuous; and $F$ is convex as a supremum of linear functions.

\subsection{Large discrepancy bodies of energy cones}\label{sec:convex-large}

The costs $l$ in the next proposition are auxiliary: \cref{prop:minimax} applies it to the costs given by
a functional that separates the set of good right-hand sides from a constant vector.

\begin{proposition}[A large body for given costs]\label{prop:large-body}
Let $G$ be a finite group of order $N>1$, let $m\in\N$ with $m>0$, $s\in G^m$, and let $w,l\in\R^m$ with
$w_i>0$ and $l_i>0$ for all $i$. Then there is $b\in\R^m$ with $b_i\ge0$ for all $i$,
\[
\frac{(2\thc)^m}2\le\vol\bigl(\disc{\ec sw}b\bigr)\qquad\text{and}\qquad
\sum_{i<m}l_ib_i\le\ctw\sqrt{\frac{\ln N}m}\cdot\sum_{i<m}l_i .
\]
\end{proposition}

\begin{proof}
We use four auxiliary facts.

(a) For $c>0$, $e^{-1/c}\le c$, because $1/c\le e^{1/c}$.

(b) If $l_i>0$ for all $i$ and $L=\sum_il_i$, then $(63/64)^m\le\prod_{i<m}\min(1,64L/(ml_i))$. Indeed
$63/64\le e^{-1/64}$, $(e^{-1/64})^m=\prod_ie^{-ml_i/(64L)}$ since $\sum_iml_i/(64L)=m/64$, and
$e^{-ml_i/(64L)}\le\min(1,64L/(ml_i))$ by (a).

(c) For every $K\subseteq\R^m$ and $t\in\R^m$,
$\Ex_\sigma\hK K(-(t_i\rad(\sigma_i))_i)=\Ex_\sigma\hK K((t_i\rad(\sigma_i))_i)$, because
$\sigma\mapsto(\lnot\sigma_i)_i$ is a bijection of $\Bool^m$ that changes the sign of every $\rad(\sigma_i)$.

(d) Let $f\colon\R^m\to\R$ be continuous with $f\ge0$, let $t\in\R^m$ and $W,P\in\R$ with $W>0$ and
$\int_{[-t,t]}f\le PW$. Then $\vol([-t,t]\cap\{x:4W\le f(x)\})\le\pos{P/4}$, by Markov's inequality.

Now let $C=\ec sw$, a nonnegative cone by \cref{lem:cone-support}(2). Put $L=\sum_il_i>0$,
$u=\sqrt{\ln N/m}>0$ (as $N>1$), $W=32e^2uL$, $t_i=\min(1,64L/(ml_i))$, so that $0<t_i\le1$ and
$t_il_i\le64L/m$, and $F=\hK{\trunc Cl}$, which is nonnegative, continuous and convex
(\cref{sec:convex-bodies}). Write $x^\sigma=(t_i\rad(\sigma_i))_i$. The box $[-t,t]$ is chosen so that
its volume is at least $(2\cdot63/64)^m$ by (b), while $t_il_i\le64L/m$ keeps the width of Step 1 of the
order $uL$.

Step 1. $\Ex_\sigma F(x^\sigma)\le W$. By \cref{thm:width} the mean is at most
$4e^2\sqrt{\ln N\sum_i(t_il_i)^2}$, and $\sum_i(t_il_i)^2\le\sum_i(64L/m)l_i=64L^2/m$, so the bound is at
most $4e^2\cdot8Lu=W$.

Step 2. Let $P=\prod_i2t_i$. By \cref{lem:box} and Step 1, $\int_{[-t,t]}F\le PW$. The function
$x\mapsto F(-x)$ is continuous and convex as well, with the same mean over the vertices $x^\sigma$ by
(c); so $\int_{[-t,t]}F(-x)\,dx\le PW$.

Step 3. Let $S_0=[-t,t]\cap\{x:F(x)<4W,\ F(-x)<4W\}$. Then $\vol(S_0)\ge P/2$: the box has volume $P$ and
is covered by $S_0$ and the two sets $[-t,t]\cap\{4W\le F(\pm x)\}$, whose volumes are at most $P/4$ by
(d) and Step 2.

Step 4 (a cover of $S_0$). Let $x\in S_0$. \Cref{prop:conic-duality} at $x$ and at $-x$, with $T=4W$,
gives $r,r'$ with $\sum_il_i\abs{r_i}\le4W$, $\sum_il_i\abs{r'_i}\le4W$, $\ip{x-r}z\le0$ and
$\ip{-x-r'}z\le0$ for all $z\in C$. Put $b_i=\max(0,r_i,r'_i)\ge0$. Then $\sum_il_ib_i\le8W$, and
$x\in\disc Cb$: $\abs{x_i}\le t_i\le1$, and for $z\in C$, using $z\ge0$,
$\ip xz\le\ip rz\le\ip bz$ and $-\ip xz\le\ip{r'}z\le\ip bz$.

Put $\kappa=2^{15}e^2$, $\tau_i=\kappa uL/(ml_i)>0$ and $K=\fl{m/128}$, and let $k_i=\fl{b_i/\tau_i}\in\N$.
Then
\[
\sum_ik_i\le\sum_i\frac{b_i}{\tau_i}=\frac m{\kappa uL}\sum_il_ib_i\le\frac{8Wm}{\kappa uL}=\frac m{128},
\]
so $k$ lies in $S=\{k\in\nset{K+1}^m:\sum_ik_i\le K\}$. With $\hat b(k)_i=\tau_i(k_i+1)>b_i$ we have
$x\in\disc C{\hat b(k)}$ by monotonicity in $b$. Hence $S_0\subseteq\bigcup_{k\in S}\disc C{\hat b(k)}$.

Step 5. $\card S\le(103/100)^m(32/31)^m$. Let $\theta=1/32$. Every $k\in S$ has
$1\le\theta^{\sum_ik_i-K}$, so
\[
\card S\le\theta^{-K}\sum_{k\in\nset{K+1}^m}\prod_i\theta^{k_i}
=\theta^{-K}\Bigl(\sum_{j=0}^K\theta^j\Bigr)^m\le32^K(32/31)^m .
\]
Since $32\le(103/100)^{128}$ and $128K\le m$, $32^K\le(103/100)^{128K}\le(103/100)^m$.

Step 6. Put $V=(2\thc)^m/2$. By (b), $P\ge2^m(63/64)^m$. Since
$\frac{103}{100}\cdot\frac{32}{31}\cdot2\thc=2\cdot\frac{63}{64}$, Step 5 gives
$\card S\cdot V\le2^m(63/64)^m/2\le P/2$.

Step 7. For $k\in S$ we have $\hat b(k)\ge0$ and
\[
\sum_il_i\hat b(k)_i=\frac{\kappa uL}m\Bigl(\sum_ik_i+m\Bigr)\le\frac{\kappa uL}m\Bigl(\frac m{128}+m\Bigr)
=(2^8+2^{15})e^2uL\le2^{16}e^2uL .
\]
If $V\le\vol(\disc C{\hat b(k)})$ for some $k\in S$, then $b=\hat b(k)$ has the required properties.
Otherwise, $S$ being nonempty, Steps 4 and 6 give
$\vol(S_0)\le\sum_{k\in S}\vol(\disc C{\hat b(k)})<\card S\cdot V\le P/2$, contradicting Step 3.
\end{proof}

\begin{proposition}[A large body with a constant right-hand side]\label{prop:minimax}
Let $G$ be a finite group of order $N>1$, let $m\in\N$ with $m>0$, $s\in G^m$, and let $w\in\R^m$ with
$w_i>0$ for all $i$. Put $\beta'=4\ctw\sqrt{\ln N/m}$. Then
\[
\frac{(2\thc)^m}2\le\vol\bigl(\disc{\ec sw}{(\beta',\dots,\beta')}\bigr).
\]
\end{proposition}

\begin{proof}
Let $C=\ec sw$, a nonnegative cone (\cref{lem:cone-support}(2)), $u=\sqrt{\ln N/m}>0$,
$V=(2\thc)^m/2>0$, and
\[
\mathcal B=\bigl\{b\in\R^m:b_i\ge0\text{ for all }i,\ V\le\vol(\disc Cb)\bigr\}.
\]
Write $\bar c=(c,\dots,c)\in\R^m$ for $c\in\R$. By the observations of \cref{sec:convex-bodies}:
$\bar1\in\mathcal B$, since $\vol(\disc C{\bar1})\ge\vol([-1,1]^m)=2^m\ge V$ (as $0<2\thc\le2$);
$\mathcal B$ is upward closed, by monotonicity in $b$; and $\mathcal B$ is convex, since for
$b,b'\in\mathcal B$ and $0<a<1$, by \cref{prop:brunn-minkowski} applied to the compact convex bodies,
\[
V\le\vol(\disc Cb)^a\vol(\disc C{b'})^{1-a}\le\vol\bigl(a\disc Cb+(1-a)\disc C{b'}\bigr)
\le\vol\bigl(\disc C{ab+(1-a)b'}\bigr).
\]

Let $\beta=2\ctw u>0$. We claim that $\bar\beta$ lies in the closure of $\mathcal B$. Suppose not. The
closure is closed and convex, so there are $\zeta\in\R^m$ and $\rho\in\R$ with
$\ip{\bar\beta}\zeta<\rho<\ip b\zeta$ for all $b$ in the closure; since $\bar1\in\mathcal B$,
$\rho<\sum_i\zeta_i$. Every $\zeta_j\ge0$: otherwise $b=\bar1+Re_j\in\mathcal B$ with
$R=(\sum_i\zeta_i-\rho)/(-\zeta_j)+1>0$ has $\ip b\zeta=\rho+\zeta_j<\rho$. Next $\sum_i\zeta_i>0$:
otherwise $\sum_i\zeta_i=0$ and $\beta\sum_i\zeta_i<\rho<\sum_i\zeta_i$ reads $0<\rho<0$. Put
$l_i=\zeta_i+\sum_j\zeta_j/(2m)>0$, so that $\sum_il_i=\frac32\sum_i\zeta_i$ and $\zeta_i\le l_i$.
\Cref{prop:large-body} with these costs gives $b\in\mathcal B$ with $\sum_il_ib_i\le\ctw u\sum_il_i$, and
since $b\ge0$,
\[
\ip b\zeta\le\sum_il_ib_i\le\tfrac32\ctw u\sum_i\zeta_i<2\ctw u\sum_i\zeta_i=\ip{\bar\beta}\zeta<\rho,
\]
contradicting $\rho<\ip b\zeta$. This proves the claim.

Hence there is $b\in\mathcal B$ with $\max_i\abs{\beta-b_i}<\beta$. Then $b_i<2\beta=\beta'$ for every $i$,
and monotonicity in $b$ gives $V\le\vol(\disc Cb)\le\vol(\disc C{\bar{\beta'}})$.
\end{proof}

\subsection{Partial colourings}\label{sec:convex-colouring}

\begin{proposition}[Partial colouring]\label{prop:partial-colouring}
Let $m\in\N$ with $m\ge2$, let $K\subseteq\R^m$ be closed and convex with $-x\in K$ and $\abs{x_i}\le1$ for
all $x\in K$ and $i\in\nset m$, and let $\theta\in\R$ with $\theta\ge9/10$ and
$\pos{(2\theta)^m/2}\le\vol(K)$. Then there is $x\in\R^m$ with $x_i\in\{-1,0,1\}$ for all $i$,
$(x_i/64)_{i<m}\in K$ and
\[
\frac m{128}\le\card{\{i\in\nset m:x_i=-1\}}.
\]
\end{proposition}

\begin{proof}
For $\sigma\in\Bool^m$ let $\rad_\sigma=(\rad(\sigma_i))_{i<m}$ be its sign vector, and for
$\sigma,\sigma_0\in\Bool^m$ write $\delta(\sigma,\sigma_0)=\card{\{i:\sigma_i\ne(\sigma_0)_i\}}$. Let
$K'=\fl{m/64}$ and $H_b=64^{K'}(65/64)^m$.

Step 1. For every $\sigma_0$, at most $H_b$ vectors $\sigma$ have $\delta(\sigma,\sigma_0)\le K'$: with
$\theta'=1/64$, each of them has $1\le\theta'^{\delta(\sigma,\sigma_0)-K'}$, and
$\sum_\sigma\theta'^{\delta(\sigma,\sigma_0)}=(1+\theta')^m$. Moreover
$64^{K'}\le(107/100)^{64K'}\le(107/100)^m$, since $64\le(107/100)^{64}$ and $64K'\le m$, so
$H_b\le(107/100)^m(65/64)^m$.

Step 2. $H_b(65/32)^m<2^m\vol(K)$. Let $a=\frac{107}{100}\cdot\frac{65}{64}\cdot\frac{65}{32}$, so
$H_b(65/32)^m\le a^m$ by Step 1. Now $\frac85a\le\frac{18}5\le4\theta$, so
$(\frac85)^ma^m\le(4\theta)^m$, and $(\frac85)^m\ge\frac{64}{25}>2$ as $m\ge2$. Hence
$a^m<(4\theta)^m/2=2^m(2\theta)^m/2\le2^m\vol(K)$.

Step 3 (many translates). There is $p\in\R^m$ whose fibre $\Phi=\{\sigma:p-\rad_\sigma/64\in K\}$ has more
than $H_b$ elements. Otherwise, the translates $K+\rad_\sigma/64$, $\sigma\in\Bool^m$, are Borel
measurable ($K$ is closed), have volume $\vol(K)$ and lie in the cube $[-65/64,65/64]^m$ of volume
$(65/32)^m$, and every point of the cube lies in at most $H_b$ of them; so
$2^m\vol(K)=\int_{[-65/64,65/64]^m}\sum_\sigma\ind{p\in K+\rad_\sigma/64}\,dp\le H_b(65/32)^m$, contrary
to Step 2. Choose $\sigma_0\in\Phi$. By Step 1 some $\sigma\in\Phi$ has $\delta(\sigma,\sigma_0)\ge K'+1$,
and $K'+1>m/64$.

Step 4. Let $y_i=(\rad(\sigma_i)-\rad((\sigma_0)_i))/2\in\{-1,0,1\}$; thus $y_i=0$ if
$\sigma_i=(\sigma_0)_i$, and $y_i=\pm1$ otherwise. By symmetry and convexity of $K$,
\[
\Bigl(\frac{y_i}{64}\Bigr)_i=\frac12\Bigl(p-\frac{\rad_{\sigma_0}}{64}\Bigr)
+\frac12\Bigl(-\Bigl(p-\frac{\rad_\sigma}{64}\Bigr)\Bigr)\in K ,
\]
and $\card{\{i:y_i=-1\}}+\card{\{i:y_i=1\}}=\delta(\sigma,\sigma_0)>m/64$. If
$\card{\{i:y_i=1\}}\le\card{\{i:y_i=-1\}}$, then $x=y$ has at least $m/128$ entries $-1$. Otherwise
$x=-y$ does, and $(x_i/64)_i\in K$ by symmetry.
\end{proof}

\section{Sparsification}\label{sec:sparsification}

This section turns the volume bound of \cref{prop:minimax} into sparsifiers. A partial colouring of the
energy cone deletes at least a $1/128$ fraction of the support of the weights at a small relative cost for
every function of negative type at once (\cref{prop:halving}). A square-root potential
(\cref{lem:potential}) sums the costs of the iterated reductions, which gives \cref{thm:sparsifier}. The
main theorems and their consequences are derived from it in \cref{sec:applications}.

\subsection{Support reduction}\label{sec:sparsification-halving}

\begin{proposition}[Support reduction]\label{prop:halving}
Let $G$ be a finite group with $\card G>1$, let $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for all
$i\in\nset m$, and suppose that $c=\card{\supp w}\ge2$. Then there is $w''\in\R^m$ such that
\begin{enumerate}[label=(\roman*)]
\item $w''_i\ge0$ for all $i\in\nset m$;
\item $w''_i=0$ for every $i$ with $w_i=0$;
\item $\card{\supp w''}\le\frac{127}{128}\,c$;
\item for every function $d\colon G\to\R$ of negative type,
\[
\Bigl\lvert\sum_{i<m}w''_i\,d(s_i)-\sum_{i<m}w_i\,d(s_i)\Bigr\rvert\le
2^{27}\sqrt{\ln\card G/c}\,\sum_{i<m}w_i\,d(s_i).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $T=\supp w$, let $e\colon\nset c\to T$ be a bijection, and put $\tilde s_j=s_{e(j)}$ and
$\tilde w_j=w_{e(j)}$ for $j\in\nset c$. Each $\tilde w_j$ is nonnegative and nonzero, hence positive; the
reduction to positive weights is the only purpose of $e$.

We first colour the support. Let $b\in\R^c$ be the constant vector with $b_j=4\ctw\sqrt{\ln\card G/c}$ and
let $K=\disc{\ec{\tilde s}{\tilde w}}b$ (\cref{def:disc,def:cone}). By the observations of
\cref{sec:convex-bodies}, $K$ is closed and convex, $-x\in K$ for every $x\in K$, and $\abs{x_j}\le1$ for
all $x\in K$ and $j\in\nset c$. Since $c>0$, $\tilde w_j>0$ for all $j$ and $\card G>1$, \cref{prop:minimax}
gives $\vol(K)\ge(2\thc)^c/2$. The number $\thc=(63\cdot31\cdot100)/(64\cdot32\cdot103)=195300/210944$ satisfies $\thc\ge9/10$, because
$9\cdot210944=1898496\le1953000=10\cdot195300$. Since $c\ge2$, \cref{prop:partial-colouring} gives
$x\in\R^c$ with $x_j\in\{-1,0,1\}$ for all $j$, with $c/128\le\card{\{j:x_j=-1\}}$ and with $x/64\in K$.
Let $d$ be of negative type and put $z_j=\tilde w_j\,d(\tilde s_j)$. Then $z\in\ec{\tilde s}{\tilde w}$, and
the second condition in the definition of $x/64\in K$, tested on $z$, gives
$\abs{\sum_jx_jz_j}\le64\sum_jb_jz_j=256\ctw\sqrt{\ln\card G/c}\,\sum_jz_j$. Here $\sum_jz_j\ge0$, because
$d\ge0$ by \cref{prop:negtype}(i), and $256\ctw=2^{24}e^2\le2^{27}$ because $e^2<8$. Hence
\[
\Bigl\lvert\sum_{j<c}x_jz_j\Bigr\rvert\le2^{27}\sqrt{\ln\card G/c}\,\sum_{j<c}z_j .\tag{$\ast$}
\]

We then delete the coordinates coloured $-1$ and double those coloured $1$. Put $y_i=x_{e^{-1}(i)}$ for
$i\in T$, $y_i=0$ for $i\notin T$, and $w''_i=(1+y_i)w_i$. Since $y_i\in\{-1,0,1\}$, $w''_i\ge0$, and
$w''_i=0$ if $w_i=0$; this is (i) and (ii). The set $Y=\{i:y_i=-1\}$ lies in $T$ and is the image of
$\{j:x_j=-1\}$ under $e$, and for $i\in T$ we have $w''_i=0$ exactly when $i\in Y$. Hence
$\supp w''=T\setminus Y$ and $\card{\supp w''}=c-\card Y\le c-c/128$, which is (iii). A function on
$\nset m$ that vanishes off $T$ has the same sum as its composite with $e$ on $\nset c$. Applied to
$i\mapsto y_iw_i\,d(s_i)$ and to $i\mapsto w_i\,d(s_i)$, this gives
$\sum_iw''_i\,d(s_i)-\sum_iw_i\,d(s_i)=\sum_iy_iw_i\,d(s_i)=\sum_jx_jz_j$ and
$\sum_iw_i\,d(s_i)=\sum_jz_j$, and (iv) is ($\ast$).
\end{proof}

\subsection{The potential and the iteration}\label{sec:sparsification-iteration}

The relative errors of the support reductions are $2^{27}\sqrt{\ln\card G/c}$ for supports $c$ that
decrease at least by the factor $127/128$ from step to step. The following potential is a closed form that
dominates their sum.

\begin{lemma}[Exponential inequalities and the potential]\label{lem:potential}
\begin{enumerate}[label=(\roman*)]
\item For all real $a$ with $0\le a\le\frac12$, $\exp(-2a)\le1-a$. For all real $a\ge0$,
$1+a\le\exp(2a)$. For all real $\varepsilon$ with $0<\varepsilon<1$, $\exp(\varepsilon/2)\le1+\varepsilon$.
For all real $\varepsilon>0$, $1-\varepsilon\le\exp(-\varepsilon/2)$.
\item For real numbers $B$, $M_1$ and $y$ put
\[
\pot_{B,M_1}(y)=B\Bigl(\frac1{\sqrt{M_1}}-\frac1{\sqrt{\max(y,M_1)}}\Bigr).
\]
If $B\ge0$ and $M_1>0$, then $\pot_{B,M_1}(y)\ge0$ for every real $y$; $\pot_{B,M_1}(y)\le\pot_{B,M_1}(y')$
for all real $y\le y'$; and $\pot_{B,M_1}(y)\le B\cdot(1/\sqrt{M_1})$ for every real $y$.
\item Let $B$, $M_1$, $c$ and $a$ be real numbers with $M_1>0$, $\frac{128}{127}M_1<c$ and
$a\sqrt c\le B\bigl(\sqrt{128/127}-1\bigr)$. Then
\[
\pot_{B,M_1}\bigl(\tfrac{127}{128}c\bigr)+a\le\pot_{B,M_1}(c).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each inequality follows from $1+t\le\exp(t)$. With $t=2a$: $\exp(-2a)\le1/(1+2a)\le1-a$, because
$(1-a)(1+2a)=1+a(1-2a)\ge1$, and $1+a\le1+2a\le\exp(2a)$. With $t=-\varepsilon/2$:
$\exp(\varepsilon/2)\le1/(1-\varepsilon/2)\le1+\varepsilon$, because
$(1+\varepsilon)(1-\varepsilon/2)=1+\varepsilon(1-\varepsilon)/2\ge1$, and
$1-\varepsilon\le1-\varepsilon/2\le\exp(-\varepsilon/2)$.

(ii) Since $\max(y,M_1)\ge M_1>0$, the function $y\mapsto1/\sqrt{\max(y,M_1)}$ is nonincreasing and takes
values in $(0,1/\sqrt{M_1}]$; multiplication by $B\ge0$ gives the three assertions.

(iii) Write $\pot=\pot_{B,M_1}$ and $\beta=\sqrt{128/127}$. Since $c>\frac{128}{127}M_1>0$, both maxima in
$\pot(\frac{127}{128}c)$ and $\pot(c)$ equal their first argument, and
$1/\sqrt{\frac{127}{128}c}=\beta/\sqrt c$. The hypothesis, divided by $\sqrt c>0$, says
$a\le B(\beta-1)/\sqrt c$. Therefore
\[
\pot\bigl(\tfrac{127}{128}c\bigr)+a\le B\Bigl(\frac1{\sqrt{M_1}}-\frac\beta{\sqrt c}\Bigr)+\frac{B(\beta-1)}{\sqrt c}
=B\Bigl(\frac1{\sqrt{M_1}}-\frac1{\sqrt c}\Bigr)=\pot(c).\qedhere
\]
\end{proof}

\begin{theorem}[Sparsifiers for all functions of negative type]\label{thm:sparsifier}
Let $G$ be a finite group with $\card G>1$, let $\varepsilon\in\R$ with $0<\varepsilon<1$, let $m\in\N$,
$s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for all $i\in\nset m$. Then there is $w'\in\R^m$ such that
\begin{enumerate}[label=(\roman*)]
\item $w'_i\ge0$ for all $i\in\nset m$;
\item $w'_i=0$ for every $i$ with $w_i=0$;
\item $\card{\supp w'}\le2^{76}\ln\card G/\varepsilon^2$;
\item for every function $d\colon G\to\R$ of negative type,
\[
(1-\varepsilon)\sum_{i<m}w_i\,d(s_i)\le\sum_{i<m}w'_i\,d(s_i)\quad\text{and}\quad
\sum_{i<m}w'_i\,d(s_i)\le(1+\varepsilon)\sum_{i<m}w_i\,d(s_i).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Energies $\en ud$ are taken with respect to the fixed $s$. If $u_i\ge0$ for all $i$ and $d$ is of negative
type, then $\en ud\ge0$, because $d\ge0$ by \cref{prop:negtype}(i).

Put $L=\ln\card G\ge\ln2>0$, $M=2^{76}L/\varepsilon^2$, $M_1=\frac{127}{128}M$, $B=2^{36}\sqrt L$ and
$\pot=\pot_{B,M_1}$ (\cref{lem:potential}). Then $M>2^{76}L>2$ and $\sqrt{L/M}=\varepsilon/2^{38}$. By
\cref{lem:potential}(ii) and $\sqrt{127/128}\ge\frac12$, which gives $\sqrt M\le2\sqrt{M_1}$,
\[
0\le\pot(y)\le\frac B{\sqrt{M_1}}\le\frac{2B}{\sqrt M}=2^{37}\sqrt{L/M}=\frac\varepsilon2
\qquad\text{for every real }y.\tag{1}
\]
Moreover $(257/256)^2=66049/65536\le128/127$, as $66049\cdot127=8388223\le8388608=65536\cdot128$, so
\[
\sqrt{128/127}-1\ge1/256 .\tag{2}
\]

We prove by strong induction on $c$ the following claim: for every $u\in\R^m$ with $u_i\ge0$ for all $i$
and $\card{\supp u}=c$ there is $u'\in\R^m$ with $u'_i\ge0$ for all $i$, with $u'_i=0$ whenever $u_i=0$,
with $\card{\supp u'}\le M$, and with
\[
\exp(-\pot(c))\,\en ud\le\en{u'}d\le\exp(\pot(c))\,\en ud\qquad\text{for every $d$ of negative type.}
\tag{3}
\]
If $c\le M$, then $u'=u$ will do, since $\pot(c)\ge0$ and $\en ud\ge0$. Let $c>M$. Then $c\ge2$, and
\cref{prop:halving} gives $u''\ge0$ with $u''_i=0$ whenever $u_i=0$, with
$c''=\card{\supp u''}\le\frac{127}{128}c<c$ and with
$\abs{\en{u''}d-\en ud}\le a\,\en ud$ for every $d$ of negative type, where $a=2^{27}\sqrt{L/c}$. Since
$c>M$, $a\le2^{27}\sqrt{L/M}=\varepsilon/2^{11}\le\frac12$, so \cref{lem:potential}(i) gives, with
$E=\en ud\ge0$,
\[
\exp(-2a)E\le(1-a)E\le\en{u''}d\le(1+a)E\le\exp(2a)E .
\]
The induction hypothesis for $u''$ gives $u'$ with the support properties of the claim and (3) for $u''$
and $c''$. The hypotheses of \cref{lem:potential}(iii) with $2a$ in place of $a$ hold: $M_1>0$,
$\frac{128}{127}M_1=M<c$, and $2a\sqrt c=2^{28}\sqrt L=B/256\le B(\sqrt{128/127}-1)$ by (2). With the
monotonicity of \cref{lem:potential}(ii) this gives
\[
\pot(c'')+2a\le\pot\bigl(\tfrac{127}{128}c\bigr)+2a\le\pot(c),
\]
and therefore, since $E\ge0$ and the exponentials are positive,
\[
\exp(-\pot(c))E\le\exp(-\pot(c''))\exp(-2a)E\le\exp(-\pot(c''))\en{u''}d\le\en{u'}d,
\]
\[
\en{u'}d\le\exp(\pot(c''))\en{u''}d\le\exp(\pot(c''))\exp(2a)E\le\exp(\pot(c))E .
\]
This proves the claim.

Apply the claim to $u=w$, with $c=\card{\supp w}$, and let $w'=u'$; then (i), (ii) and (iii) hold. By (1) and
\cref{lem:potential}(i), $1-\varepsilon\le\exp(-\varepsilon/2)\le\exp(-\pot(c))$ and
$\exp(\pot(c))\le\exp(\varepsilon/2)\le1+\varepsilon$, the last because $0<\varepsilon<1$. Multiplying by
$\en wd\ge0$ and combining with (3) gives (iv).
\end{proof}

\section{Applications}\label{sec:applications}

This section derives \cref{thm:cayley,thm:quantum} from \cref{thm:sparsifier}. \Cref{thm:cayley} follows
because the energies of unitary representations are functions of negative type, and \cref{thm:quantum}
follows on the symmetric group from the quadratic forms of the exchange operators (\cref{lem:exchange}).
\Cref{sec:sparsification-consequences} compares the formulation by representations with the Laplacians of
Cayley and Schreier graphs and collects the quantum application with $\ln(n!)$.

\subsection{Proof of \texorpdfstring{\cref{thm:cayley}}{Theorem 1.1}}\label{sec:proof-cayley}

\begin{proof}[Proof of \cref{thm:cayley}]
Let $G$, $m$, $s$, $w$ and $\varepsilon$ be as in \cref{thm:cayley}. Since $\card G\ge2$, \cref{thm:sparsifier}
gives $w'\in\R^m$ with $w'_i\ge0$ for all $i$, with $w'_i=0$ whenever $w_i=0$, with
$\card{\supp w'}\le2^{76}\ln\card G/\varepsilon^2$, and with the two inequalities of
\cref{thm:sparsifier}(iv) for every function of negative type on $G$. These are the first three
assertions of \cref{thm:cayley}. Let $\Hil$ be a complex Hilbert space, $\pi\colon G\to\Isom\Hil$ a unitary
representation and $v\in\Hil$. By \cref{prop:negtype}(iii), the function $d(g)=\nrm{\pi(g)v-v}^2$ is of
negative type on $G$, and \cref{thm:sparsifier}(iv) for this $d$ is the last assertion of
\cref{thm:cayley}. The weights $w'$ were chosen before $\Hil$, $\pi$ and $v$.
\end{proof}

\subsection{Exchange operators}\label{sec:sparsification-exchange}

\begin{definition}[Exchange operators and quantum cut Hamiltonians]\label{def:swap}
Let $n,d\in\N$. We write $\nset d^{\nset n}$ for the set of maps $x\colon\nset n\to\nset d$ and identify
$\C^{\nset d^{\nset n}}$ with $(\C^d)^{\otimes n}$. For $i,j\in\nset n$ let $(i\;j)$ be the transposition of
$i$ and $j$ (the identity if $i=j$). The \emph{exchange operator} $\swp ij$ is the complex
$\nset d^{\nset n}\times\nset d^{\nset n}$ matrix with entries
\[
(\swp ij)_{x,y}=\ind{y=x\circ(i\;j)} .
\]
For $w\colon\nset n\times\nset n\to\R$ the \emph{quantum cut Hamiltonian} is the complex
$\nset d^{\nset n}\times\nset d^{\nset n}$ matrix
\[
\Ham d w=\sum_{\substack{i,j\in\nset n\\ i<j}}w_{ij}\,(I-\swp ij).
\]
The values $w_{ij}$ with $i\ge j$ do not enter $\Ham dw$.
\end{definition}

For a finite set $X$, a complex $X\times X$ matrix $A$ and $v\in\C^X$ we write $Av$ for the vector
$(Av)_x=\sum_yA_{xy}v_y$ and $v^*Av=\sum_x\overline{v_x}(Av)_x$; the matrix $A$ is \emph{Hermitian} if
$A_{xy}=\overline{A_{yx}}$ for all $x,y\in X$. For $x\in\nset d^{\nset n}$ and a permutation $g$ of
$\nset n$, $x\circ g$ is the composite map.

\begin{lemma}[Exchange operators]\label{lem:exchange}
Let $n,d\in\N$ and $v\colon\nset d^{\nset n}\to\C$.
\begin{enumerate}[label=(\roman*)]
\item For $i,j\in\nset n$, $(\swp ijv)(x)=v(x\circ(i\;j))$ for every $x\in\nset d^{\nset n}$.
\item For $i,j\in\nset n$, $\sum_xF(x\circ(i\;j))=\sum_xF(x)$ for every $F\colon\nset d^{\nset n}\to\C$, the
sums over $x\in\nset d^{\nset n}$.
\item For $i,j\in\nset n$, $(x\circ(i\;j))\circ(i\;j)=x$ for every $x\in\nset d^{\nset n}$.
\item For $i,j\in\nset n$, $\swp ij$ is Hermitian.
\item For every $w\colon\nset n\times\nset n\to\R$, the matrix $\Ham dw$ is Hermitian.
\item For $i,j\in\nset n$, $v^*(I-\swp ij)v=\frac12\sum_x\abs{v(x\circ(i\;j))-v(x)}^2$, a real number.
\item For every $w\colon\nset n\times\nset n\to\R$,
\[
v^*\Ham dwv=\sum_{\substack{k,l\in\nset n\\k<l}}w_{kl}\cdot\frac12\sum_x\abs{v(x\circ(k\;l))-v(x)}^2 .
\]
\item $\ln(n!)\le n\ln n$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) to (iv) and (vi) write $\tau=(i\;j)$. (i) $(\swp ijv)(x)=\sum_y\ind{y=x\circ\tau}v(y)$, and the only
nonzero term is $y=x\circ\tau$. (iii) $((x\circ\tau)\circ\tau)(k)=x(\tau(\tau(k)))=x(k)$, since $\tau$ is an
involution. (ii) By (iii), $x\mapsto x\circ\tau$ is a bijection of $\nset d^{\nset n}$ onto itself, and a
sum is invariant under reindexing by a bijection. (iv) By (iii), $y=x\circ\tau$ holds if and only if
$x=y\circ\tau$, so $(\swp ij)_{xy}=(\swp ij)_{yx}\in\{0,1\}$. (v) By (iv) each $I-\swp kl$ is Hermitian, and
so is every real combination of them.

(vi) By (i), $S=v^*(I-\swp ij)v=\sum_x\overline{v(x)}\bigl(v(x)-v(x\circ\tau)\bigr)$. Reindexing by (ii)
and simplifying with (iii), $S=\sum_x\overline{v(x\circ\tau)}\bigl(v(x\circ\tau)-v(x)\bigr)$. For each $x$,
with $p=v(x\circ\tau)$ and $q=v(x)$, $\abs{p-q}^2=\overline q(q-p)+\overline p(p-q)$, and summing over $x$
gives $2S=\sum_x\abs{v(x\circ\tau)-v(x)}^2$.

(vii) The map $A\mapsto v^*Av$ is additive and $v^*(cA)v=c\,v^*Av$ for $c\in\C$; apply this to the sum
defining $\Ham dw$ and use (vi) for each term.

(viii) For $n=0$ both sides are $0$. For $n\ge1$, $0<n!\le n^n$, and since $\ln$ is increasing on
$(0,\infty)$, $\ln(n!)\le\ln(n^n)=n\ln n$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:quantum}}{Theorem 1.2}}\label{sec:proof-quantum}

\begin{proof}[Proof of \cref{thm:quantum}]
Let $n\ge2$, let $w\colon\nset n\times\nset n\to\R$ with $w_{ij}\ge0$ for all $i,j$, and let
$0<\varepsilon<1$. Let $G=\Sym(\nset n)$ be the group of permutations of $\nset n$; then
$\card G=n!\ge n\ge2$. Let $P=\{(i,j)\in\nset n\times\nset n:i<j\}$, let $p=\card P$, and let
$e\colon\nset p\to P$ be a bijection; write $e(l)=(i_l,j_l)$. Reindexing along $e$ gives
$\sum_{(i,j)\in P}f(i,j)=\sum_{l<p}f(i_l,j_l)$ for every $f\colon\nset n\times\nset n\to\R$.

Apply \cref{thm:sparsifier} to $G$, $\varepsilon$, the elements $s_l=(i_l\;j_l)\in G$ and the weights
$w_{i_lj_l}\ge0$, $l\in\nset p$. It gives $u\in\R^p$ with $u_l\ge0$ for all $l$, with $u_l=0$ whenever
$w_{i_lj_l}=0$, with $\card{\supp u}\le2^{76}\ln(n!)/\varepsilon^2$, and with
\[
(1-\varepsilon)\sum_{l<p}w_{i_lj_l}\,\delta(s_l)\le\sum_{l<p}u_l\,\delta(s_l)\le
(1+\varepsilon)\sum_{l<p}w_{i_lj_l}\,\delta(s_l)
\]
for every $\delta\colon G\to\R$ of negative type. Define $w'_{ij}=u_{e^{-1}(i,j)}$ if $i<j$ and
$w'_{ij}=0$ otherwise; thus $w'_{i_lj_l}=u_l$ for every $l$.

Every $w'_{ij}$ is some $u_l\ge0$ or $0$. If $w_{ij}=0$ and $i<j$, then $(i,j)=e(l)$ for
$l=e^{-1}(i,j)$, and $w_{i_lj_l}=0$ gives $w'_{ij}=u_l=0$; if $i\ge j$, then $w'_{ij}=0$ by definition.
If $i<j$ and $w'_{ij}\ne0$, then $l=e^{-1}(i,j)$ lies in $\supp u$ and $(i,j)=e(l)$. Hence, by
\cref{lem:exchange}(viii),
\[
\card{\{(i,j):i<j,\ w'_{ij}\ne0\}}\le\card{\supp u}\le\frac{2^{76}\ln(n!)}{\varepsilon^2}
\le\frac{2^{76}\,n\ln n}{\varepsilon^2}.
\]

Let $d\in\N$, write $H=\Ham dw$ and $H'=\Ham d{w'}$, and for $v\colon\nset d^{\nset n}\to\C$ put
\[
\delta_v(g)=\sum_{x\in\nset d^{\nset n}}\abs{v(x\circ g)-v(x)}^2\qquad(g\in G).
\]
By \cref{lem:exchange}(vii) for $w'$ and for $w$, reindexing along $e$ and using $w'_{i_lj_l}=u_l$, we get
for every real $c$
\[
v^*(H'-cH)v=\frac12\sum_{l<p}u_l\,\delta_v(s_l)-c\cdot\frac12\sum_{l<p}w_{i_lj_l}\,\delta_v(s_l),
\qquad
v^*(cH-H')v=c\cdot\frac12\sum_{l<p}w_{i_lj_l}\,\delta_v(s_l)-\frac12\sum_{l<p}u_l\,\delta_v(s_l).
\]
By \cref{prop:negtype}(iv), $\delta_v$ is of negative type on $G$. With $c=1-\varepsilon$ the first
expression is a nonnegative real number by the left inequality for $\delta=\delta_v$ above, and with
$c=1+\varepsilon$ the second is a nonnegative real number by the right inequality. By
\cref{lem:exchange}(v), $H$ and $H'$ are Hermitian, hence so are $H'-(1-\varepsilon)H$ and
$(1+\varepsilon)H-H'$. By the definition of positive semidefinite complex matrices in
\cref{sec:conventions}, $H'\lge(1-\varepsilon)H$ and $(1+\varepsilon)H\lge H'$. The weights $w'$ were
chosen before $d$.
\end{proof}

\subsection{Laplacians, symmetric reweightings and the quantum application}\label{sec:sparsification-consequences}

Let $G$ be a group, $X$ a finite set and $\rho\colon G\to\Sym(X)$ a group homomorphism into the group of
permutations of $X$. For $g\in G$ let $\Delta_\rho(g)$ be the complex $X\times X$ matrix with entries
\[
\Delta_\rho(g)_{xy}=2\ind{x=y}-\ind{y=\rho(g)x}-\ind{x=\rho(g)y},
\]
and for $m\in\N$, $s\in G^m$ and $w\in\R^m$ put $\Delta_\rho(s,w)=\sum_{i<m}w_i\,\Delta_\rho(s_i)$, the
Laplacian of the weighted Schreier graph of the action. For a finite group $G$ and $g\in G$ let $\Delta(g)$
be the complex $G\times G$ matrix with entries $\Delta(g)_{xy}=2\ind{x=y}-\ind{y=xg}-\ind{x=yg}$, and put
$\Delta(s,w)=\sum_{i<m}w_i\,\Delta(s_i)$, the Laplacian of the weighted Cayley graph. Every index $i$
contributes one term $w_i\,\Delta(s_i)$, also when $s_i^{-1}$ occurs among the generators.
Hsieh, Lee, Mohanty, Putterman and Zhang \cite[equation~(1) in Section~1.2]{HsiehLeeMohantyPuttermanZhang2026}
use one term for each pair $\{s,s^{-1}\}$ of generators, $2I-(A_s+A_{s^{-1}})$ if $s\ne s^{-1}$ and $I-A_s$
if $s=s^{-1}$, with $A_s$ as defined there. For Schreier graphs they remark that the proof of their
Theorem~1.3 works almost identically and gives $O(\log^5(\card G\card X)/\varepsilon^2)$ reweighted
generators \cite[Remark~1.4]{HsiehLeeMohantyPuttermanZhang2026}, since the only property of the adjacency
matrices that it uses is $A_aA_b=A_{ab}$ \cite[Remark~2.6]{HsiehLeeMohantyPuttermanZhang2026}.

Let $G$ be a finite group with $\card G\ge2$, let $m\in\N$, $s\in G^m$, $w\in\R^m$ with $w_i\ge0$ for all $i$,
and $0<\varepsilon<1$. We call $w'\in\R^m$ \emph{admissible} for $w$ and $\varepsilon$ if $w'_i\ge0$ for all
$i$, $w'_i=0$ for every $i$ with $w_i=0$, and $\card{\supp w'}\le2^{76}\ln\card G/\varepsilon^2$.

\begin{corollary}[Inner product spaces, Schreier graphs and the Loewner order]\label{cor:loewner-representations}
\begin{enumerate}[label=(\roman*)]
\item Let $G$ be a finite group, $m\in\N$, $s\in G^m$, $w,w'\in\R^m$ and $\varepsilon\in\R$ with
$\Delta(s,w')\lge(1-\varepsilon)\Delta(s,w)$ and $(1+\varepsilon)\Delta(s,w)\lge\Delta(s,w')$. Then for every
complex inner product space $\Hil$, every unitary representation $\pi\colon G\to\Isom\Hil$ and every
$v\in\Hil$,
\[
(1-\varepsilon)\sum_{i<m}w_i\nrm{\pi(s_i)v-v}^2\le\sum_{i<m}w'_i\nrm{\pi(s_i)v-v}^2\le
(1+\varepsilon)\sum_{i<m}w_i\nrm{\pi(s_i)v-v}^2 .
\]
\end{enumerate}
Let $G$ be a finite group with $\card G\ge2$, $m\in\N$, $s\in G^m$, $w\in\R^m$ with $w_i\ge0$ for all
$i$, and $0<\varepsilon<1$.
\begin{enumerate}[label=(\roman*),resume]
\item There is an admissible $w'$ such that the inequalities of (i) hold for every complex inner product
space $\Hil$, every unitary representation $\pi\colon G\to\Isom\Hil$ and every $v\in\Hil$.
\item There is an admissible $w'$ such that for every finite set $X$, every group homomorphism
$\rho\colon G\to\Sym(X)$ and every $f\colon X\to\C$,
\[
(1-\varepsilon)\sum_{i<m}w_i\sum_{x\in X}\abs{f(\rho(s_i)x)-f(x)}^2\le
\sum_{i<m}w'_i\sum_{x\in X}\abs{f(\rho(s_i)x)-f(x)}^2\le
(1+\varepsilon)\sum_{i<m}w_i\sum_{x\in X}\abs{f(\rho(s_i)x)-f(x)}^2 .
\]
\item There is an admissible $w'$ such that for every finite set $X$ and every group homomorphism
$\rho\colon G\to\Sym(X)$, $\Delta_\rho(s,w')\lge(1-\varepsilon)\Delta_\rho(s,w)$ and
$(1+\varepsilon)\Delta_\rho(s,w)\lge\Delta_\rho(s,w')$.
\item There is an admissible $w'$ with $\Delta(s,w')\lge(1-\varepsilon)\Delta(s,w)$ and
$(1+\varepsilon)\Delta(s,w)\lge\Delta(s,w')$.
\end{enumerate}
Let $G$ be a finite group, $m\in\N$, $s\in G^m$, $w,w'\in\R^m$ and $\varepsilon\in\R$.
\begin{enumerate}[label=(\roman*),resume]
\item If the inequalities of (i) hold for every complex Hilbert space $\Hil$, every unitary representation
$\pi\colon G\to\Isom\Hil$ and every $v\in\Hil$, then $\Delta(s,w')\lge(1-\varepsilon)\Delta(s,w)$ and
$(1+\varepsilon)\Delta(s,w)\lge\Delta(s,w')$.
\end{enumerate}
\end{corollary}

By (i) and (vi), a reweighting satisfies the Loewner inequalities of (v) if and only if it satisfies the
inequalities of \cref{thm:cayley}(iv) for all unitary representations at once.

\begin{proof}
We first compute quadratic forms. Fix a finite set $X$ and a homomorphism $\rho\colon G\to\Sym(X)$, let
$g\in G$ and $\tau=\rho(g)$. For $f\colon X\to\C$ and $x\in X$ the three terms of $\Delta_\rho(g)$ give
$(\Delta_\rho(g)f)(x)=2f(x)-f(\tau x)-f(\tau^{-1}x)$. Reindexing along $\tau$ gives
$\sum_x\overline{f(x)}f(\tau^{-1}x)=\sum_x\overline{f(\tau x)}f(x)$ and
$\sum_x\abs{f(\tau x)}^2=\sum_x\abs{f(x)}^2$, so expanding $\abs{f(\tau x)-f(x)}^2$ and summing over $x$
gives, with linearity for the second identity,
\[
f^*\Delta_\rho(g)f=\sum_{x\in X}\abs{f(\rho(g)x)-f(x)}^2,\qquad
f^*\Delta_\rho(s,u)f=\sum_{i<m}u_i\sum_{x\in X}\abs{f(\rho(s_i)x)-f(x)}^2\quad(u\in\R^m).
\]
The entries of $\Delta_\rho(g)$ are real and $\Delta_\rho(g)_{yx}=\Delta_\rho(g)_{xy}$, so $\Delta_\rho(g)$ and
every $\Delta_\rho(s,u)$ with $u\in\R^m$ are Hermitian. Let $r\colon G\to\Sym(G)$ be $r(g)x=xg^{-1}$, a
homomorphism since $r(gh)x=xh^{-1}g^{-1}=r(g)(r(h)x)$. Since $r(g^{-1})x=xg$, the definitions give
$\Delta(g)=\Delta_r(g^{-1})$, hence $\Delta(s,u)=\Delta_r(\bar s,u)$ with $\bar s_i=s_i^{-1}$, and
\[
f^*\Delta(s,u)f=\sum_{i<m}u_i\sum_{x\in G}\abs{f(xs_i)-f(x)}^2\qquad(u\in\R^m,\ f\colon G\to\C).\tag{$\ast$}
\]

(i) Let $K\subseteq\Hil$ be the span of the vectors $\pi(x)v$, $x\in G$, which is finite dimensional, let
$b_0,\dots,b_{k-1}$ be an orthonormal basis of $K$ and put $c_j(x)=\ip{b_j}{\pi(x)v}$. Then
$\nrm{\pi(a)v-\pi(b)v}^2=\sum_{j<k}\abs{c_j(a)-c_j(b)}^2$ for $a,b\in G$, and
$\nrm{\pi(xs_i)v-\pi(x)v}=\nrm{\pi(s_i)v-v}$ since $\pi(x)$ is an isometry. Hence ($\ast$) for $f=c_j$,
summed over $j$, gives
\[
\sum_{j<k}c_j^*\Delta(s,u)c_j=\card G\sum_{i<m}u_i\nrm{\pi(s_i)v-v}^2\qquad(u\in\R^m).
\]
The quadratic forms of $\Delta(s,w')-(1-\varepsilon)\Delta(s,w)$ and of $(1+\varepsilon)\Delta(s,w)-\Delta(s,w')$
at each $c_j$ are nonnegative; summing over $j$ and dividing by $\card G\ge1$ gives the two inequalities.

(ii) Take $w'$ from \cref{thm:sparsifier} and apply its assertion (iv) to $d(g)=\nrm{\pi(g)v-v}^2$, which is
of negative type by \cref{prop:negtype}(iii).

(iii) For $X$, $\rho$ and $f$ as in (iii) the function $\delta(g)=\sum_{x\in X}\abs{f(\rho(g)x)-f(x)}^2$ is of
negative type. Indeed, reindexing along $x\mapsto\rho(g)x$ gives $\delta(g^{-1})=\delta(g)$. Put
$x_{a,k}=f(\rho(a^{-1})k)$ for $a\in G$ and $k\in X$; reindexing along $k\mapsto\rho(a)k$ gives
$\sum_k\abs{x_{b,k}-x_{a,k}}^2=\delta((a^{-1}b)^{-1})=\delta(a^{-1}b)$, and \cref{prop:negtype}(ii) with the
index set $X$ and the space $\C$ applies. Take $w'$ from \cref{thm:sparsifier} and apply its assertion (iv)
to $\delta$.

(iv) Take $w'$ from \cref{thm:sparsifier}. The matrix $\Delta_\rho(s,w')-(1-\varepsilon)\Delta_\rho(s,w)$ is
Hermitian, and its quadratic form at $f$ is $\sum_iw'_i\,\delta(s_i)-(1-\varepsilon)\sum_iw_i\,\delta(s_i)\ge0$,
with $\delta$ as in (iii), by \cref{thm:sparsifier}(iv); likewise for
$(1+\varepsilon)\Delta_\rho(s,w)-\Delta_\rho(s,w')$. By the definition of positive semidefinite complex
matrices in \cref{sec:conventions}, this is (iv).

(v) Apply (iv) to $\bar s$ and $w$, with $X=G$ and $\rho=r$, and use $\Delta(s,u)=\Delta_r(\bar s,u)$.

(vi) Let $\Hil=\C^G$ with $\ip fh=\sum_x\overline{f(x)}h(x)$, a complex Hilbert space, and
$(\rho(g)f)(x)=f(xg)$. Each $\rho(g)$ is a surjective linear isometry, by reindexing along $x\mapsto xg$, and
$(\rho(gh)f)(x)=(\rho(h)f)(xg)$, so $\rho$ is a unitary representation, and
$\nrm{\rho(g)f-f}^2=\sum_x\abs{f(xg)-f(x)}^2$. The hypothesis for $\rho$ and $v=f$ and ($\ast$) show that the
quadratic forms of the Hermitian matrices $\Delta(s,w')-(1-\varepsilon)\Delta(s,w)$ and
$(1+\varepsilon)\Delta(s,w)-\Delta(s,w')$ at every $f\colon G\to\C$ are nonnegative real numbers; by the
definition of positive semidefinite complex matrices in \cref{sec:conventions}, this is (vi).
\end{proof}

If an involution $\sigma$ of the indices satisfies $s_{\sigma(i)}=s_i^{-1}$ and $w_{\sigma(i)}=w_i$, the
reweighting can be chosen with $w'_{\sigma(i)}=w'_i$, at the cost of a factor $2$ in the number of nonzero weights; the number of pairs
$\{i,\sigma(i)\}$ that carry them obeys the bound of \cref{thm:cayley}.

\begin{corollary}[Symmetric reweightings]\label{cor:cayley-symmetric}
Let $G$ be a finite group with $\card G\ge2$, let $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for
all $i\in\nset m$, let $\sigma\colon\nset m\to\nset m$ satisfy $\sigma(\sigma(i))=i$,
$s_{\sigma(i)}=s_i^{-1}$ and $w_{\sigma(i)}=w_i$ for all $i$, and let $0<\varepsilon<1$. Call $w'\in\R^m$
symmetric for $w$ if $w'_i\ge0$ for all $i$, $w'_i=0$ for every $i$ with $w_i=0$, $w'_{\sigma(i)}=w'_i$ for
all $i$, and $\card{\supp w'}\le2^{77}\ln\card G/\varepsilon^2$.
\begin{enumerate}[label=(\roman*)]
\item There is a symmetric $w'$ such that the set $\{\{i,\sigma(i)\}:i\in\supp w'\}$ has at most
$2^{76}\ln\card G/\varepsilon^2$ elements and the inequalities of \cref{thm:cayley}(iv) hold for every
complex Hilbert space $\Hil$, every unitary representation $\pi\colon G\to\Isom\Hil$ and every $v\in\Hil$.
\item There is a symmetric $w'$ with $\Delta(s,w')\lge(1-\varepsilon)\Delta(s,w)$ and
$(1+\varepsilon)\Delta(s,w)\lge\Delta(s,w')$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Let $u$ be the weights of \cref{thm:cayley} and $w'_i=(u_i+u_{\sigma(i)})/2$. Then $w'_i\ge0$,
$w'_{\sigma(i)}=w'_i$ by $\sigma(\sigma(i))=i$, and if $w_i=0$ then $w_{\sigma(i)}=0$, so $u_i=u_{\sigma(i)}=0$
and $w'_i=0$. If $w'_i\ne0$, then $i\in\supp u$ or $\sigma(i)\in\supp u$, so $\supp w'$ lies in the union
of $\supp u$ and its image under $\sigma$, and $\card{\supp w'}\le2\card{\supp u}$. For $i\in\supp w'$ the
set $\{i,\sigma(i)\}$ equals $\{j,\sigma(j)\}$ with $j=i$ if $i\in\supp u$ and $j=\sigma(i)\in\supp u$
otherwise, so there are at most $\card{\supp u}$ such sets. Since $\pi(g)$ is an
isometry, $\nrm{\pi(g^{-1})v-v}=\nrm{\pi(g)(\pi(g^{-1})v-v)}=\nrm{v-\pi(g)v}$; reindexing along the
bijection $\sigma$ therefore gives $\sum_iu_{\sigma(i)}\nrm{\pi(s_i)v-v}^2=\sum_iu_i\nrm{\pi(s_i)v-v}^2$,
so the energies of $w'$ and $u$ agree and \cref{thm:cayley}(iv) for $u$ is the last assertion.

(ii) The weights $w'$ of (i) satisfy the hypothesis of \cref{cor:loewner-representations}(vi).
\end{proof}

Applied to all elements of $G$ with unit weights, \cref{thm:sparsifier} gives the following.

\begin{corollary}[The complete Cayley graph]\label{rem:alon-roichman}
Let $G$ be a
finite group with $\card G\ge2$ and let $0<\varepsilon<1$. Then there is $w'\colon G\to\R$ with $w'_g\ge0$
for all $g\in G$ and $\card{\{g\in G:w'_g\ne0\}}\le2^{76}\ln\card G/\varepsilon^2$ such that for every
complex inner product space $\Hil$, every unitary representation $\pi\colon G\to\Isom\Hil$ such that every
$u\in\Hil$ with $\pi(g)u=u$ for all $g\in G$ is $0$, and every $v\in\Hil$,
\[
(1-\varepsilon)\bigl(2\card G\nrm v^2\bigr)\le\sum_{g\in G}w'_g\nrm{\pi(g)v-v}^2\le
(1+\varepsilon)\bigl(2\card G\nrm v^2\bigr).
\]
\end{corollary}

\begin{proof}
For such $\pi$ the vector $a=\sum_g\pi(g)v$ satisfies $\pi(h)a=a$ for every $h$, so $a=0$; since
$\nrm{\pi(g)v-v}^2=2\nrm v^2-2\operatorname{Re}\ip{\pi(g)v}v$ and $\sum_g\operatorname{Re}\ip{\pi(g)v}v=
\operatorname{Re}\ip av=0$, we get $\sum_g\nrm{\pi(g)v-v}^2=2\card G\nrm v^2$. With a bijection
$e\colon\nset{\card G}\to G$, \cref{thm:sparsifier} for the elements $e(i)$ and unit weights gives $u$, and
$w'_g=u_{e^{-1}(g)}$ has the stated support; \cref{thm:sparsifier}(iv) for the function
$d(g)=\nrm{\pi(g)v-v}^2$, which is of negative type by \cref{prop:negtype}(iii), is the assertion after
reindexing along $e$.
\end{proof}

For $n,d\in\N$ and a permutation $g$ of $\nset n$ let $\Delta^{(d)}(g)$ be the complex
$\nset d^{\nset n}\times\nset d^{\nset n}$ matrix with entries
$\Delta^{(d)}(g)_{xy}=2\ind{x=y}-\ind{y=x\circ g}-\ind{x=y\circ g}$, and for $k\in\N$,
$g\in\Sym(\nset n)^k$ and $w\in\R^k$ put $\Delta^{(d)}(g,w)=\sum_{l<k}w_l\,\Delta^{(d)}(g_l)$.

\begin{corollary}[Quantum cut sparsifiers with $\ln(n!)$]\label{cor:quantum-factorial}
\begin{enumerate}[label=(\roman*)]
\item For all $n,d\in\N$ and $i,j\in\nset n$, $\Delta^{(d)}((i\;j))=2(I-\swp ij)$.
\end{enumerate}
Let $n\in\N$ with $n\ge2$ and let $0<\varepsilon<1$.
\begin{enumerate}[label=(\roman*),resume]
\item Let $k\in\N$, $g\in\Sym(\nset n)^k$ and $w\in\R^k$ with $w_l\ge0$ for all $l\in\nset k$. Then there is
$w'\in\R^k$ with $w'_l\ge0$ for all $l$, with $w'_l=0$ for every $l$ with $w_l=0$, with
$\card{\supp w'}\le2^{76}\ln(n!)/\varepsilon^2$, and such that for every $d\in\N$
\[
\Delta^{(d)}(g,w')\lge(1-\varepsilon)\Delta^{(d)}(g,w)\quad\text{and}\quad
(1+\varepsilon)\Delta^{(d)}(g,w)\lge\Delta^{(d)}(g,w').
\]
\item Let $w\colon\nset n\times\nset n\to\R$ with $w_{ij}\ge0$ for all $i,j$. Then there is
$w'\colon\nset n\times\nset n\to\R$ with $w'_{ij}\ge0$ for all $i,j$, with $w'_{ij}=0$ for all $i,j$ with
$w_{ij}=0$, with
\[
\card{\{(i,j)\in\nset n\times\nset n:i<j,\ w'_{ij}\ne0\}}\le2^{76}\ln(n!)/\varepsilon^2,
\]
and such that for every $d\in\N$, $\Ham d{w'}\lge(1-\varepsilon)\Ham dw$ and
$(1+\varepsilon)\Ham dw\lge\Ham d{w'}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By \cref{lem:exchange}(iii), $y=x\circ(i\;j)$ holds if and only if $x=y\circ(i\;j)$, so both
subtracted terms of $\Delta^{(d)}((i\;j))_{xy}$ equal $(\swp ij)_{xy}$.

(ii) The group $\Sym(\nset n)$ has $n!\ge n\ge2$ elements. For $d\in\N$ let
$t_d\colon\Sym(\nset n)\to\Sym(\nset d^{\nset n})$ be $t_d(h)x=x\circ h^{-1}$, a homomorphism since
$x\circ(hh')^{-1}=(x\circ h'^{-1})\circ h^{-1}$. Since $t_d(h^{-1})x=x\circ h$, the definitions give
$\Delta^{(d)}(h)=\Delta_{t_d}(h^{-1})$, hence $\Delta^{(d)}(g,u)=\Delta_{t_d}(\bar g,u)$ for every
$u\in\R^k$, where $\bar g_l=g_l^{-1}$. \Cref{cor:loewner-representations}(iv) for the group $\Sym(\nset n)$,
the elements $\bar g$ and the weights $w$ gives an admissible $w'$, the bound being
$2^{76}\ln(n!)/\varepsilon^2$, with the two inequalities for every finite set $X$ and every homomorphism
into $\Sym(X)$; taking $X=\nset d^{\nset n}$ and $\rho=t_d$ for each $d$ gives the assertion.

(iii) The weights $w'$ constructed in the proof of \cref{thm:quantum} have all these properties: the count
was bounded there by $\card{\supp u}\le2^{76}\ln(n!)/\varepsilon^2$ before \cref{lem:exchange}(viii) was
used, and the remaining assertions were proved without it.
\end{proof}

In \cref{thm:sparsifier}, in \cref{cor:loewner-representations}(ii) and in
\cref{cor:quantum-factorial}(ii) and (iii), the order of the group can be replaced by the order of the
subgroup generated by the elements that carry positive weight, when this subgroup has at least two
elements.

\begin{corollary}[The subgroup generated by the support]\label{cor:subgroup}
\begin{enumerate}[label=(\roman*)]
\item Let $G$ be a finite group, $K$ a subgroup of $G$ with $\card K\ge2$, $m\in\N$, $s\in G^m$ and
$w\in\R^m$ with $w_i\ge0$ for all $i$ and $s_i\in K$ for every $i$ with $w_i>0$, and let $0<\varepsilon<1$.
Then there is $w'\in\R^m$ with the properties (i), (ii) and (iv) of \cref{thm:sparsifier} and
$\card{\supp w'}\le2^{76}\ln\card K/\varepsilon^2$.
\end{enumerate}
In (ii) to (iv) let $0<\varepsilon<1$, let $H$ be the subgroup generated by the elements named, and
suppose that $\card H\ge2$.
\begin{enumerate}[label=(\roman*),resume]
\item Let $G$ be a finite group, $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for all $i$, and let
$H$ be generated by the $s_i$ with $w_i>0$. Then there is $w'\in\R^m$ with the properties (i) and (ii) of
\cref{thm:cayley}, with $\card{\supp w'}\le2^{76}\ln\card H/\varepsilon^2$, and such that the inequalities of
\cref{cor:loewner-representations}(i) hold for every complex inner product space $\Hil$, every unitary
representation $\pi\colon G\to\Isom\Hil$ and every $v\in\Hil$.
\item Let $n,k\in\N$, $g\in\Sym(\nset n)^k$ and $w\in\R^k$ with $w_l\ge0$ for all $l$, and let $H$ be
generated by the $g_l$ with $w_l>0$. Then there is $w'$ with the properties of
\cref{cor:quantum-factorial}(ii) with $\ln\card H$ in place of $\ln(n!)$.
\item Let $n\in\N$ and $w\colon\nset n\times\nset n\to\R$ with $w_{ij}\ge0$ for all $i,j$, and let $H$ be
generated by the transpositions $(i\;j)$ with $i<j$ and $w_{ij}>0$. Then there is $w'$ with the
properties of \cref{cor:quantum-factorial}(iii) with $\ln\card H$ in place of $\ln(n!)$.
\item Let $n\in\N$, let $w\colon\nset n\times\nset n\to\R$ with $w_{ij}\ge0$ for all $i,j$ and with
$w_{ij}>0$ for some $i<j$, and let $0<\varepsilon<1$. Let $\Gamma$ be the graph on $\nset n$ in which $i$
and $j$ are adjacent if and only if $i<j$ and $w_{ij}>0$, or $j<i$ and $w_{ji}>0$. Then there is $w'$ with
the properties of \cref{cor:quantum-factorial}(iii) with $\sum_C\ln(\card C!)$ in place of $\ln(n!)$, the
sum running over the connected components $C$ of $\Gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) If $d$ is of negative type on $G$, its restriction to $K$ is of negative type on $K$: the Gaussian kernels
of the restriction are principal submatrices of those of $d$. Put $t_i=s_i$ if $w_i>0$ and $t_i=1$
otherwise, and apply \cref{thm:sparsifier} to $K$, $t$ and $w$. The indices with $w_i=0$ have
$w_i=w'_i=0$ and contribute nothing to either energy, so the energies of $t$ in $K$ and of $s$ in $G$ agree.

(ii) Apply (i) with $K=H$, and \cref{prop:negtype}(iii). (iii) and (iv) The proofs of
\cref{cor:quantum-factorial}(ii) and of \cref{thm:quantum} use \cref{thm:sparsifier} only through its
assertions for the elements $g_l^{-1}$, respectively for the transpositions, all of which lie in $H$ when
their weight is positive; (i) with $K=H$ gives these assertions with $\ln\card H$.

(v) Let $H$ be as in (iv). Every transposition $(i\;j)$ with $i<j$ and $w_{ij}>0$ maps each vertex to a
neighbour or to itself, so every $h\in H$ maps each vertex into its connected component; conversely each
neighbour of a vertex is its image under such a transposition, so the orbits of $H$ are the connected
components of $\Gamma$. By the description of the subgroups of a symmetric group generated by
transpositions in Mathlib (\texttt{mem\_closure\_isSwap}), $H$ consists of all permutations that map every
component to itself, so $\card H=\prod_C\card C!$. The transposition $(i\;j)$ with $i<j$ and $w_{ij}>0$
lies in $H$, so $\card H\ge2$, and (iv) gives the assertion since $\ln\card H=\sum_C\ln(\card C!)$.
\end{proof}

On the vectors with a single excitation the quantum cut Hamiltonian for $d=2$ is the Laplacian of the
weighted graph. Basu, Brakensiek, Kothari and Putterman observe that requiring the sparsifier inequality
only for the states $\sum_ic_i\lvert0\cdots010\cdots0\rangle$ with one excitation recovers cut sparsifiers
in the sense of Bencz\'ur and Karger when every $c_i$ is $\pm1/\sqrt n$, and spectral sparsifiers when the
$c_i$ are arbitrary complex numbers \cite[Section~1.2]{BasuBrakensiekKothariPutterman2026}. For $n\in\N$
and $k\in\nset n$ let $e^{(k)}\in\nset2^{\nset n}$ be the map with $e^{(k)}(l)=\ind{l=k}$, and for
$c\in\C^n$ let $v_c\colon\nset2^{\nset n}\to\C$ be $v_c(x)=\sum_{k<n}c_k\ind{x=e^{(k)}}$. For all
$n\in\N$, $w\colon\nset n\times\nset n\to\R$ and $c\in\C^n$,
\[
v_c^*\Ham2wv_c=\sum_{\substack{i,j\in\nset n\\i<j}}w_{ij}\abs{c_i-c_j}^2 .
\]
Indeed, the maps $e^{(k)}$ are pairwise distinct, so $v_c(e^{(k)})=c_k$, and $v_c(x)=0$ if $x$ is none of
the maps $e^{(k)}$. For a transposition $\tau$, $e^{(k)}\circ\tau=e^{(\tau(k))}$, and by \cref{lem:exchange}(iii)
$x\circ\tau$ is of the form $e^{(k)}$ only if $x$ is. Hence for $i\ne j$ the sum
$\sum_x\abs{v_c(x\circ(i\;j))-v_c(x)}^2$ reduces to the terms $x=e^{(k)}$, which give
$\sum_k\abs{c_{(i\;j)(k)}-c_k}^2=2\abs{c_i-c_j}^2$, and \cref{lem:exchange}(vii) gives the identity.
Consequently, for $n$, $w$ and $\varepsilon$ as in \cref{thm:quantum} there is
$w'\colon\nset n\times\nset n\to\R$ with the properties (i) to (iii) of \cref{thm:quantum} such that for
every $c\in\C^n$
\[
(1-\varepsilon)\sum_{i<j}w_{ij}\abs{c_i-c_j}^2\le\sum_{i<j}w'_{ij}\abs{c_i-c_j}^2\le
(1+\varepsilon)\sum_{i<j}w_{ij}\abs{c_i-c_j}^2 :
\]
the weights of \cref{thm:quantum} will do, by its assertion (iv) for $d=2$ evaluated at $v_c$.

\section{Total importance}\label{sec:importance}

This section proves \cref{thm:importance}. For each index $k$ we run a lazy random walk on $G$ that
multiplies, in the order of the indices, by $s_j$ or $s_j^{-1}$ with probability $p_j/4$ each and by $1$
otherwise, and we compare the endpoint of the walk with the point to which the step at $k$ moves $v_k$.
The mean of the walk acting on a vector is a product of lazy averages (\cref{def:lazy}), whose energy is
controlled in \cref{sec:importance-lazy}. In \cref{sec:importance-walk} the walk means of \cref{def:walk}
are computed, and in \cref{sec:importance-advantage} a sign test built from the step at $k$ is shown to
have bias at least $p_k/2$ when the indices are sorted by their normalised energies. The classical entropy
budget \cref{cor:classical-budget} bounds the sum of the squared biases by $4\ln\card G$, and
\cref{sec:proof-importance} combines the two bounds. This argument does not use the width of the energy
cone.

Throughout the section, $\Hil$ is a complex inner product space, $\operatorname{Re}z$ is the real part of
$z\in\C$, and $U^{-1}$ is the inverse of $U\in\Isom\Hil$. We use that $\ip x{ry}=r\ip xy$ for real $r$, so
that $\operatorname{Re}\ip x{ry}=r\operatorname{Re}\ip xy$, and that $\ip{Ux}y=\ip x{U^{-1}y}$, since $U$
preserves inner products.

\subsection{Lazy averages}\label{sec:importance-lazy}

\begin{definition}[Lazy averages and lazy products]\label{def:lazy}
Let $\Hil$ be a complex inner product space. For $U\in\Isom\Hil$, $q\in\R$ and $x\in\Hil$ the \emph{lazy
average} is
\[
\lav Uqx=x-q\Bigl(x-\tfrac12\bigl(Ux+U^{-1}x\bigr)\Bigr).
\]
For $n\in\N$, $U\in\Isom\Hil^n$ and $q\in\R^n$ the \emph{lazy product} $\lpr(U,q)\colon\Hil\to\Hil$ is
defined by recursion on $n$: $\lpr(U,q)v=v$ if $n=0$, and
\[
\lpr(U,q)v=\lav{U_0}{q_0}\bigl(\lpr\bigl((U_1,\dots,U_{n-1}),(q_1,\dots,q_{n-1})\bigr)v\bigr)
\]
if $n\ge1$. Thus $\lpr(U,q)=\lav{U_0}{q_0}\circ\lav{U_1}{q_1}\circ\dots\circ\lav{U_{n-1}}{q_{n-1}}$.
\end{definition}

\begin{proposition}[Energy of a lazy product]\label{prop:lazy-product}
Let $n\in\N$, $U\in\Isom\Hil^n$ and $q\in\R^n$ with $0\le q_j\le\frac12$ for all $j\in\nset n$, and let
$v\in\Hil$ and $P=\lpr(U,q)$.
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{Re}\ip v{v-Pv}\le\sum_{j<n}\frac{q_j}2\nrm{U_jv-v}^2+\frac14\bigl(\nrm v^2-\nrm{Pv}^2\bigr)$.
\item $\operatorname{Re}\ip v{v-Pv}\le\sum_{j<n}q_j\nrm{U_jv-v}^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first prove two facts on one lazy step. Let $U\in\Isom\Hil$, $q\in\R$ and $x,y\in\Hil$.

(a) $\operatorname{Re}\ip x{y-\lav Uqy}=\frac q2\operatorname{Re}\ip{Ux-x}{Uy-y}$. Indeed,
$y-\lav Uqy=q\bigl(y-\frac12(Uy+U^{-1}y)\bigr)$, so the left side is
$q\bigl(\operatorname{Re}\ip xy-\frac12\operatorname{Re}\ip x{Uy}-\frac12\operatorname{Re}\ip x{U^{-1}y}\bigr)$;
and since $\ip{Ux}{Uy}=\ip xy$ and $\ip{Ux}y=\ip x{U^{-1}y}$, the right side is
$\frac q2\bigl(2\operatorname{Re}\ip xy-\operatorname{Re}\ip x{U^{-1}y}-\operatorname{Re}\ip x{Uy}\bigr)$.

(b) If $0\le q\le\frac12$, then $\frac q2\nrm{Ux-x}^2\le\nrm x^2-\nrm{\lav Uqx}^2$. Put
$\delta=\nrm{Ux-x}$ and $z=x-\frac12(Ux+U^{-1}x)=-\frac12\bigl((Ux-x)+(U^{-1}x-x)\bigr)$, so that
$\lav Uqx=x-qz$. Since $\nrm{U^{-1}x-x}=\nrm{U(U^{-1}x-x)}=\delta$, the triangle inequality gives
$\nrm z\le\delta$. Since $\operatorname{Re}\ip x{U^{-1}x}=\operatorname{Re}\ip{Ux}x=\operatorname{Re}\ip x{Ux}$
and $\delta^2=2\nrm x^2-2\operatorname{Re}\ip x{Ux}$, we get $\operatorname{Re}\ip xz=\frac12\delta^2$. Hence
\[
\nrm{\lav Uqx}^2=\nrm x^2-2q\operatorname{Re}\ip xz+q^2\nrm z^2\le\nrm x^2-q\delta^2+q^2\delta^2
\le\nrm x^2-\tfrac q2\delta^2,
\]
the last step because $q^2\le\frac q2$ for $0\le q\le\frac12$.

(i) By induction on $n$, for all $U$, $q$ and $v$. For $n=0$ we have $Pv=v$ and both sides are $0$. For
$n+1$, put $u=\lpr\bigl((U_1,\dots,U_n),(q_1,\dots,q_n)\bigr)v$, so that $Pv=\lav{U_0}{q_0}u$. The induction
hypothesis gives
\[
\operatorname{Re}\ip v{v-u}\le\sum_{1\le j\le n}\frac{q_j}2\nrm{U_jv-v}^2+\frac14\bigl(\nrm v^2-\nrm u^2\bigr).
\]
By (a) with $x=v$ and $y=u$, the inequality $\operatorname{Re}\ip ac\le\nrm a\nrm c\le\nrm a^2+\frac14\nrm c^2$
for vectors $a,c$, $q_0\ge0$, and (b) for $x=u$,
\[
\operatorname{Re}\ip v{u-Pv}=\frac{q_0}2\operatorname{Re}\ip{U_0v-v}{U_0u-u}
\le\frac{q_0}2\nrm{U_0v-v}^2+\frac{q_0}8\nrm{U_0u-u}^2
\le\frac{q_0}2\nrm{U_0v-v}^2+\frac14\bigl(\nrm u^2-\nrm{Pv}^2\bigr).
\]
Since $v-Pv=(v-u)+(u-Pv)$, adding the two inequalities gives (i) for $n+1$.

(ii) Put $X=\operatorname{Re}\ip v{v-Pv}$ and $S=\sum_{j<n}q_j\nrm{U_jv-v}^2$. Since
$0\le\nrm{v-Pv}^2=\nrm v^2-2\operatorname{Re}\ip v{Pv}+\nrm{Pv}^2$, we have $\nrm v^2-\nrm{Pv}^2\le2X$. Hence (i)
gives $X\le\frac12S+\frac12X$, that is, $X\le S$.
\end{proof}

\subsection{Walk means and walks}\label{sec:importance-walk}

\begin{definition}[Lazy walks]\label{def:walk}
For $p\in\R$ and $(x,e)\in\Bool^2$ the \emph{step weight} is
$\sw(p,(x,e))=\tfrac12p$ if $x=\tru$ and $\sw(p,(x,e))=\tfrac12(1-p)$ if $x=\fls$. Let $n\in\N$, let $M$
be a real vector space, $p\in\R^n$ and $F\colon(\Bool^2)^n\times\Bool^n\to M$. The \emph{walk mean} of $F$ is
\[
\WM_pF=\sum_{a\in(\Bool^2)^n}\Bigl(\prod_{j<n}\sw(p_j,a_j)\Bigr)\,\Ex_bF(a,b),
\]
the uniform mean taken over $b\in\Bool^n$. Let $G$ be a group. For $s\in G$, $(x,e)\in\Bool^2$ and
$c\in\Bool$ the \emph{step element} is
\[
\se(s,(x,e),c)=\begin{cases} s & \text{if } x=c=e=\tru,\\ s^{-1} & \text{if } x=c=\tru,\ e=\fls,\\
1 & \text{otherwise.}\end{cases}
\]
For $s\in G^n$, $a\in(\Bool^2)^n$ and $b\in\Bool^n$ put $g_j=\se(s_j,a_j,b_j)$ for $j\in\nset n$. The
\emph{walk}, the \emph{prefix walks} and the \emph{suffix walks} are the ordered products
\[
\wlk(s,a,b)=g_0g_1\cdots g_{n-1},\qquad \pwk_i(s,a,b)=g_0\cdots g_{i-1},\qquad
\swk_i(s,a,b)=g_{i+1}\cdots g_{n-1}
\]
for $i\in\nset n$, where an empty product is $1$ and $g_kg_{k+1}\cdots g_l=g_k\,(g_{k+1}\cdots g_l)$.
\end{definition}

If $0\le p_j\le1$ for all $j$, the weights $\prod_j\sw(p_j,a_j)\cdot2^{-n}$ in $\WM_pF$ are those of
independent choices in which $a_j=(x_j,e_j)$ takes each value $(\tru,e)$ with weight $p_j/2$ and each value
$(\fls,e)$ with weight $(1-p_j)/2$, and $b_j$ is uniform on $\Bool$. Thus step $j$ is active ($x_j=\tru$)
with weight $p_j$, its direction $e_j$ and its coin $b_j$ are fair,
and an active step whose coin shows $\tru$ multiplies by $s_j$ or $s_j^{-1}$; the walk is the ordered product
of the steps. For $a\in(\Bool^2)^n$ we write $a_j=(x_j,e_j)$. For $t\in\Bool^2$, $c\in\Bool$ and tuples
$a,b$ of length $n$ we write $t\cdot a$ and $c\cdot b$ for the tuples of length $n+1$ with first entry $t$
and $c$ followed by $a$ and $b$, and for a tuple $p=(p_0,\dots,p_n)$ we write $p'=(p_1,\dots,p_n)$; for
$s\in G^{n+1}$, $a$ and $b$ of length $n+1$ we write $s'$, $a'$, $b'$ for the tuples with the first entry
removed.

\begin{proposition}[Walk means and the mean of the walk]\label{prop:walk-mean}
Let $n\in\N$, let $M$ be a real vector space, let $G$ be a group, $\pi\colon G\to\Isom\Hil$ a group
homomorphism and $v\in\Hil$.
\begin{enumerate}[label=(\roman*)]
\item For every $r\in\R$, $\sum_{t\in\Bool^2}\sw(r,t)=1$, and $\sw(r,t)\ge0$ for all $t$ if $0\le r\le1$.
Let $p\in\R^n$. The walk mean of a constant function $X\in M$ is $X$; $\WM_p(F-F')=\WM_pF-\WM_pF'$ and
$\WM_p(rF)=r\,\WM_pF$ for $r\in\R$ and $F,F'\colon(\Bool^2)^n\times\Bool^n\to M$; for $U\in\Isom\Hil$ and
$F\colon(\Bool^2)^n\times\Bool^n\to\Hil$, $\WM_p(U\circ F)=U(\WM_pF)$ and
$\WM_p\bigl((a,b)\mapsto\operatorname{Re}\ip v{F(a,b)}\bigr)=\operatorname{Re}\ip v{\WM_pF}$; and
$\WM_p\bigl((a,b)\mapsto\ind{x_i=\tru}\bigr)=p_i$ for every $i\in\nset n$. If $0\le p_j\le1$ for all $j$ and
$F\le F'$ pointwise for real-valued $F,F'$, then $\WM_pF\le\WM_pF'$.
\item For every $q\in\R^{n+1}$ and $F\colon(\Bool^2)^{n+1}\times\Bool^{n+1}\to M$,
\[
\WM_qF=\sum_{t\in\Bool^2}\sum_{c\in\Bool}\frac{\sw(q_0,t)}2\,\WM_{q'}\bigl((a,b)\mapsto F(t\cdot a,c\cdot b)\bigr);
\]
in particular $\WM_qF=\WM_{q'}F'$ if $F(t\cdot a,c\cdot b)=F'(a,b)$ for all $t$, $c$, $a$ and $b$.
\item For $s\in G^{n+1}$, $a\in(\Bool^2)^{n+1}$ and $b\in\Bool^{n+1}$: $\wlk(s,a,b)=g_0\wlk(s',a',b')$,
$\pwk_0(s,a,b)=1$ and $\swk_0(s,a,b)=\wlk(s',a',b')$, and for every $k\in\nset n$,
$\pwk_{k+1}(s,a,b)=g_0\pwk_k(s',a',b')$ and $\swk_{k+1}(s,a,b)=\swk_k(s',a',b')$. For $s\in G^n$,
$a\in(\Bool^2)^n$, $b\in\Bool^n$ and $i\in\nset n$, $\wlk(s,a,b)=\pwk_i(s,a,b)\,g_i\,\swk_i(s,a,b)$, and
$\pwk_i(s,a,b)=\pwk_i(s,a,\tilde b)$ for every $\tilde b\in\Bool^n$ with $\tilde b_j=b_j$ for all $j<i$.
\item For $s\in G^n$ and every $p\in\R^n$,
\[
\WM_p\bigl((a,b)\mapsto\pi(\wlk(s,a,b))v\bigr)=\lpr\bigl((\pi(s_j))_{j<n},(p_j/2)_{j<n}\bigr)v .
\]
\item For $s\in G^n$ and $p\in\R^n$ with $0\le p_j\le1$ for all $j\in\nset n$,
\[
\WM_p\bigl((a,b)\mapsto\nrm{\pi(\wlk(s,a,b))v-v}^2\bigr)\le\sum_{j<n}p_j\nrm{\pi(s_j)v-v}^2 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(ii) The map $(t,a)\mapsto t\cdot a$ is a bijection $\Bool^2\times(\Bool^2)^n\to(\Bool^2)^{n+1}$, and the
weight of $t\cdot a$ is $\sw(q_0,t)\prod_{j<n}\sw(q'_j,a_j)$. The uniform mean over $b\in\Bool^{n+1}$ splits
along the first coordinate into $\frac12\sum_{c\in\Bool}$ of the uniform means of $b\mapsto F(t\cdot a,c\cdot b)$
over $\Bool^n$ (\cref{def:mean}). Rearranging the finite sums gives the formula. If $F(t\cdot a,c\cdot b)=F'(a,b)$,
every walk mean on the right equals $\WM_{q'}F'$, and $\sum_t\sum_c\frac12\sw(q_0,t)=\sum_t\sw(q_0,t)=1$,
because $\sw(r,(\tru,e))=\frac r2$ and $\sw(r,(\fls,e))=\frac{1-r}2$ for both $e$ (\cref{def:walk}).

(i) The four values of $\sw(r,\cdot)$ add up to $1$, as just seen, and are nonnegative when $0\le r\le1$. The walk mean of a constant is that constant
by induction on $n$ with (ii): for $n=0$ there is one $a$, the empty product is $1$, and the uniform mean
over the one-point set $\Bool^0$ of $X$ is $X$. The identities for $F-F'$ and $rF$ hold because $\WM_p$ is
a finite sum of real multiples of uniform means, and uniform means are linear. A surjective linear isometry
$U$ is complex linear and satisfies $U(rx)=r\,Ux$ for real $r$, and $y\mapsto\operatorname{Re}\ip vy$ is
additive and real homogeneous; so both commute with these finite sums and real multiples. The indicator
identity follows by induction on $n$ with (ii): for $i=0$ the integrand depends only on $t$, and
$\sum_t\sum_c\frac12\sw(q_0,t)\ind{t_1=\tru}=q_0$ for the first label $t=(t_1,t_2)$; for $i=k+1$ the
integrand at $(t\cdot a,c\cdot b)$ is $\ind{x_k=\tru}$ for $a$. Finally, if $0\le p_j\le1$, the weights
$\prod_j\sw(p_j,a_j)$ are nonnegative and uniform means are monotone (\cref{def:mean}), so $\WM_p$ is
monotone.

(iii) The $j$-th factor for $(s',a',b')$ is $g_{j+1}$, and the identities for $n+1$ are the definitions of
the ordered products. The factorisation $\wlk=\pwk_i\,g_i\,\swk_i$ follows by induction on $n$: for $i=0$ it
is $\wlk(s,a,b)=g_0\wlk(s',a',b')$, and for $i=k+1$ the induction hypothesis for $(s',a',b')$ and $k$ gives
$\wlk(s,a,b)=g_0\,\pwk_k(s',a',b')\,g_{k+1}\,\swk_k(s',a',b')=\pwk_{k+1}(s,a,b)\,g_{k+1}\,\swk_{k+1}(s,a,b)$.
The prefix walk $\pwk_i$ is the product of $g_0,\dots,g_{i-1}$, which depend only on $b_0,\dots,b_{i-1}$;
formally, by induction on $i$ with the recursion above.

(iv) By induction on $n$, for all $p$ and $s$. For $n=0$ the walk is $1$ and both sides are $v$, by (i).
For $n+1$, put $u=\lpr\bigl((\pi(s_{j+1}))_{j<n},(p_{j+1}/2)_{j<n}\bigr)v$. By (iii),
$\pi(\wlk(s,t\cdot a,c\cdot b))v=\pi(\se(s_0,t,c))\bigl(\pi(\wlk(s',a,b))v\bigr)$, so by (i) and the induction
hypothesis the inner walk means in (ii) equal $\pi(\se(s_0,t,c))\,u$. The four pairs with $t=(\fls,e)$
have weight $\frac14(1-p_0)$ and element $1$; the two pairs with $t=(\tru,e)$ and $c=\fls$ have weight
$\frac{p_0}4$ and element $1$; the pairs $t=(\tru,\tru)$, $c=\tru$ and $t=(\tru,\fls)$, $c=\tru$ have weight
$\frac{p_0}4$ and elements $s_0$ and $s_0^{-1}$. Since $\pi(s_0^{-1})=\pi(s_0)^{-1}$, (ii) gives
\[
\Bigl(1-\frac{p_0}2\Bigr)u+\frac{p_0}4\bigl(\pi(s_0)u+\pi(s_0)^{-1}u\bigr)=\lav{\pi(s_0)}{p_0/2}u ,
\]
which is the lazy product of length $n+1$ applied to $v$.

(v) For $g\in G$, $\nrm{\pi(g)v-v}^2=2\nrm v^2-2\operatorname{Re}\ip v{\pi(g)v}$, since $\pi(g)$ is an
isometry. By (i) and (iv), the left side of (v) equals $2\operatorname{Re}\ip v{v-Pv}$ with
$P=\lpr\bigl((\pi(s_j))_j,(p_j/2)_j\bigr)$. Since $0\le p_j/2\le\frac12$, \cref{prop:lazy-product}(ii) bounds
this by $2\sum_j\frac{p_j}2\nrm{\pi(s_j)v-v}^2$.
\end{proof}

\subsection{The advantage of a step}\label{sec:importance-advantage}

Let $G$ be a group and $\pi\colon G\to\Isom\Hil$ a group homomorphism. For $v,y\in\Hil$, $g\in G$ and
$e\in\Bool$ put $h=g$ if $e=\tru$ and $h=g^{-1}$ if $e=\fls$, and define the \emph{nearest-point sign}
\[
\nsg(\pi,v,g,e,y)=\begin{cases}1&\text{if }\nrm{y-\pi(h)v}<\nrm{y-v},\\-1&\text{otherwise.}\end{cases}
\]
It records whether $y$ is closer to the image of $v$ under the step $h$ than to $v$ itself.

\begin{lemma}[Nearest-point test]\label{lem:nearest}
Let $G$, $\pi$ be as above, $v\in\Hil$, $g\in G$, $e,c\in\Bool$, and let $h$ be as in the definition of
$\nsg$.
\begin{enumerate}[label=(\roman*)]
\item $\nrm{\pi(h)v-v}=\nrm{\pi(g)v-v}$.
\item If $u\in\Hil$ satisfies $\nrm{u-v}<\frac12\nrm{\pi(g)v-v}$, then
$\rad(c)\cdot\nsg\bigl(\pi,v,g,e,\pi(\se(g,(\tru,e),c))u\bigr)=1$.
\item $-1\le\rad(c)\cdot\nsg(\pi,v,g,e,y)$ for every $y\in\Hil$.
\item For real numbers $d>0$ and $x\ge0$, $\ind{x\ge d/2}\le4x^2/d^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $e=\fls$, $\pi(g^{-1})v-v=\pi(g^{-1})(v-\pi(g)v)$, and $\pi(g^{-1})$ is an isometry.

(ii) Put $\delta=\nrm{\pi(h)v-v}$, so that $2\nrm{u-v}<\delta$ by (i). If $c=\fls$, the point tested is $u$,
and $\nrm{u-\pi(h)v}\ge\delta-\nrm{u-v}>\nrm{u-v}$; so the sign is $-1$ and $\rad(\fls)\cdot(-1)=1$. If
$c=\tru$, the point tested is $\pi(h)u$, and since $\nrm{\pi(h)u-\pi(h)v}=\nrm{u-v}$,
$\nrm{\pi(h)u-v}\ge\delta-\nrm{u-v}>\nrm{\pi(h)u-\pi(h)v}$; so the sign is $1$ and $\rad(\tru)\cdot1=1$.

(iii) Both factors are $\pm1$. (iv) If $x<d/2$ the left side is $0$; otherwise $4x^2\ge d^2>0$.
\end{proof}

\begin{proposition}[Advantage of a step]\label{prop:advantage}
Let $G$ be a group, $\pi\colon G\to\Isom\Hil$ a group homomorphism, $v\in\Hil$, $n\in\N$, $s\in G^n$, and
let $p\in\R^n$ with $0\le p_j\le1$ for all $j\in\nset n$. For $i\in\nset n$ define
$Y_i\colon(\Bool^2)^n\times\Bool^n\to\R$ by
\[
Y_i(a,b)=\ind{x_i=\tru}\cdot\rad(b_i)\cdot\nsg\bigl(\pi,v,s_i,e_i,\pi\bigl(\se(s_i,a_i,b_i)\,\swk_i(s,a,b)\bigr)v\bigr),
\]
where $a_i=(x_i,e_i)$. If $\nrm{\pi(s_i)v-v}>0$ and
\[
\sum_{j\in\nset n,\ j>i}p_j\nrm{\pi(s_j)v-v}^2\le\frac1{16}\nrm{\pi(s_i)v-v}^2,
\]
then $\WM_pY_i\ge p_i/2$.
\end{proposition}

\begin{proof}
By induction on $n$; for $n=0$ there is no $i$. Let $s\in G^{n+1}$ and $p\in\R^{n+1}$ be as in the
statement, and write $Y'_k$ for the function $Y_k$ built from $s'$ and $p'$.

Case $i=k+1$. By \cref{prop:walk-mean}(iii), $\swk_{k+1}(s,t\cdot a,c\cdot b)=\swk_k(s',a,b)$, and the label,
the coin and the element at position $k+1$ of $(s,t\cdot a,c\cdot b)$ are those at position $k$ of
$(s',a,b)$; hence $Y_{k+1}(t\cdot a,c\cdot b)=Y'_k(a,b)$ and $\WM_pY_{k+1}=\WM_{p'}Y'_k$ by
\cref{prop:walk-mean}(ii). The hypothesis for $i=k+1$ is that for $s'$, $p'$ and $k$, and the induction
hypothesis gives $\WM_{p'}Y'_k\ge p'_k/2=p_{k+1}/2$.

Case $i=0$. Put $\delta=\nrm{\pi(s_0)v-v}>0$; the hypothesis reads
$\sum_{j<n}p'_j\nrm{\pi(s'_j)v-v}^2\le\delta^2/16$. Fix $e,c\in\Bool$, put
$u(a,b)=\pi(\wlk(s',a,b))v$ and
\[
Z(a,b)=\rad(c)\cdot\nsg\bigl(\pi,v,s_0,e,\pi(\se(s_0,(\tru,e),c))\,u(a,b)\bigr).
\]
Then $Z(a,b)\ge1-8\nrm{u(a,b)-v}^2/\delta^2$: if $\nrm{u(a,b)-v}<\delta/2$, then $Z(a,b)=1$ by
\cref{lem:nearest}(ii); otherwise the right side is at most $-1$ by \cref{lem:nearest}(iv), and
$Z(a,b)\ge-1$ by \cref{lem:nearest}(iii). By \cref{prop:walk-mean}(i) and (v) for $s'$ and $p'$, and the
hypothesis,
\[
\WM_{p'}Z\ge1-\frac8{\delta^2}\,\WM_{p'}\bigl((a,b)\mapsto\nrm{u(a,b)-v}^2\bigr)
\ge1-\frac8{\delta^2}\cdot\frac{\delta^2}{16}=\frac12 .
\]
Now expand $\WM_pY_0$ by \cref{prop:walk-mean}(ii). For $t=(\fls,e)$ the function
$(a,b)\mapsto Y_0(t\cdot a,c\cdot b)$ is $0$. For $t=(\tru,e)$, $\swk_0(s,t\cdot a,c\cdot b)=\wlk(s',a,b)$ by
\cref{prop:walk-mean}(iii), so $Y_0(t\cdot a,c\cdot b)=Z(a,b)$ for this $e$ and $c$. The weights
$\frac12\sw(p_0,t)$ are nonnegative and equal $\frac{p_0}4$ for $t=(\tru,e)$, so
\[
\WM_pY_0\ge\sum_{e\in\Bool}\sum_{c\in\Bool}\frac{p_0}4\cdot\frac12=\frac{p_0}2 .\qedhere
\]
\end{proof}

\subsection{The sorted case}\label{sec:importance-sorted}

\begin{proposition}[Total importance, sorted case]\label{prop:sorted}
Let $G$ be a finite group, $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for all $i$. For each
$i\in\nset m$ let $\Hil_i$ be a complex inner product space, $\pi_i\colon G\to\Isom{\Hil_i}$ a group
homomorphism and $v_i\in\Hil_i$, and put
$E_i=\sum_{j<m}w_j\nrm{\pi_i(s_j)v_i-v_i}^2$. If
\[
\frac{\nrm{\pi_j(s_j)v_j-v_j}^2}{E_j}\le\frac{\nrm{\pi_i(s_i)v_i-v_i}^2}{E_i}
\qquad\text{for all }i\le j\text{ in }\nset m,
\]
then
\[
\sum_{i<m}\frac{w_i\nrm{\pi_i(s_i)v_i-v_i}^2}{E_i}\le256\ln\card G .
\]
\end{proposition}

\begin{proof}
Write $d_{ij}=\nrm{\pi_i(s_j)v_i-v_i}$, $r_i=d_{ii}^2/E_i$, $a_i=w_id_{ii}^2/E_i$ and $p_i=a_i/16$; recall
$x/0=0$, so that $a_i=w_ir_i$ in all cases. Each $E_i$ is a sum of nonnegative terms one of which is
$w_id_{ii}^2$, so $0\le a_i\le1$ and $0\le p_i\le\frac1{16}$. Put $W(a)=\prod_{j<m}\sw(p_j,a_j)$ for
$a\in(\Bool^2)^m$; then $W(a)\ge0$ and $\sum_aW(a)=1$ by \cref{prop:walk-mean}(i). For $k\in\nset m$ let $Y_k$
be the function of \cref{prop:advantage} built from $\pi_k$, $v_k$, $s$ and the index $k$, and put
\[
Q_k=\sum_{a\in(\Bool^2)^m}W(a)\Bigl(\Ex_bY_k(a,b)\Bigr)^2\ge0 ,
\]
so that $\WM_pY_k=\sum_aW(a)\Ex_bY_k(a,b)$. The entropy budget bounds $\sum_kQ_k$ (Step 2), and the
advantage of \cref{prop:advantage} bounds each $Q_k$ from below (Step 1). The second moment $Q_k$ is taken
for fixed labels $a$: for fixed $a$, Step 2 writes $Y_k(a,\cdot)$ as a sign of the form that
\cref{cor:classical-budget} controls. The lower bound for $Q_k$ is linear in $p_k$, as it must be
since $\sum_kp_k$ is the quantity to be bounded; this holds because $Y_k$ vanishes unless step $k$ is active,
an event of weight $p_k$.

Step 1: $p_k/4\le Q_k$ for every $k$. If $p_k=0$ this holds since $Q_k\ge0$. Let $p_k>0$. Then $a_k>0$,
which forces $E_k>0$ and $d_{kk}>0$. For $j>k$ the hypothesis with $i=k$ gives $r_j\le r_k$, so
$p_jd_{kj}^2=\frac1{16}w_jr_jd_{kj}^2\le\frac{r_k}{16}\,w_jd_{kj}^2$, and summing over $j>k$,
$\sum_{j>k}p_jd_{kj}^2\le\frac{r_k}{16}E_k=\frac{d_{kk}^2}{16}$. \Cref{prop:advantage} for $\pi_k$, $v_k$ and
$i=k$ gives $\WM_pY_k\ge p_k/2$. On the other hand, fix $a$ and put $\mu=\Ex_bY_k(a,b)$. If $x_k=\tru$, then
$\mu\le\frac14+\mu^2$, because $(\mu-\frac12)^2\ge0$; if $x_k=\fls$, then $Y_k(a,\cdot)=0$ and $\mu=0$. In both
cases $\mu\le\frac14\ind{x_k=\tru}+\mu^2$. Multiplying by $W(a)$, summing over $a$ and using
$\sum_aW(a)\ind{x_k=\tru}=p_k$ (\cref{prop:walk-mean}(i)), we obtain $\WM_pY_k\le\frac{p_k}4+Q_k$. Together,
$\frac{p_k}2\le\frac{p_k}4+Q_k$.

Step 2: $\sum_kQ_k\le4\ln\card G$. Fix $a\in(\Bool^2)^m$ and apply \cref{cor:classical-budget} with the
finite set $G$, $n=m$, the map $Z(b)=\wlk(s,a,b)$ and the functions
\[
o_k(b,g)=\ind{x_k=\tru}\cdot\nsg\bigl(\pi_k,v_k,s_k,e_k,\pi_k\bigl(\pwk_k(s,a,b)^{-1}g\bigr)v_k\bigr)
\qquad(k\in\nset m,\ b\in\Bool^m,\ g\in G).
\]
They satisfy $\abs{o_k(b,g)}\le1$, and $o_k(b,\cdot)$ depends only on $b_0,\dots,b_{k-1}$ by
\cref{prop:walk-mean}(iii). By \cref{prop:walk-mean}(iii) again,
$\pwk_k(s,a,b)^{-1}\wlk(s,a,b)=\se(s_k,a_k,b_k)\swk_k(s,a,b)$, so $\rad(b_k)\,o_k(b,Z(b))=Y_k(a,b)$.
\Cref{cor:classical-budget} gives $\sum_k\bigl(\Ex_bY_k(a,b)\bigr)^2\le4\ln\card G$. Multiplying by $W(a)$
and summing over $a$ gives $\sum_kQ_k\le4\ln\card G$.

By Steps 1 and 2, $\frac1{64}\sum_ka_k=\sum_k\frac{p_k}4\le\sum_kQ_k\le4\ln\card G$, that is,
$\sum_ka_k\le256\ln\card G$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:importance}}{Theorem 1.3}}\label{sec:proof-importance}

\begin{proof}[Proof of \cref{thm:importance}]
Let $G$, $m$, $s$, $w$, $\Hil_i$, $\pi_i$ and $v_i$ be as in the theorem, and write
$E_i=\sum_jw_j\nrm{\pi_i(s_j)v_i-v_i}^2$ and $r_i=\nrm{\pi_i(s_i)v_i-v_i}^2/E_i$. Choose a permutation
$\sigma$ of $\nset m$ that sorts $r$ decreasingly, that is, with $r_{\sigma(j)}\le r_{\sigma(i)}$ for all
$i\le j$. Apply \cref{prop:sorted} to $s\circ\sigma$, $w\circ\sigma$ and the families
$(\Hil_{\sigma(k)})_k$, $(\pi_{\sigma(k)})_k$, $(v_{\sigma(k)})_k$. By reindexing along $\sigma$, the quantity
$E$ of \cref{prop:sorted} at the index $k$ is $E_{\sigma(k)}$, so its hypothesis is
$r_{\sigma(j)}\le r_{\sigma(i)}$ for $i\le j$, which holds by the choice of $\sigma$. Its conclusion, reindexed
along $\sigma$, is the inequality of the theorem.
\end{proof}

The proof gives the bound without the hypothesis $\card G\ge2$ and without completeness, a bound on the
number of indices with a large share, and the form of \cref{thm:importance} for the Laplacians of the
weighted Cayley graph.

\begin{corollary}[Shares and Cayley graph Laplacians]\label{cor:leverages}
Let $G$ be a finite group, $m\in\N$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for all $i$.
\begin{enumerate}[label=(\roman*)]
\item For each $i\in\nset m$ let $\Hil_i$ be a complex inner product space, $\pi_i\colon G\to\Isom{\Hil_i}$ a
group homomorphism and $v_i\in\Hil_i$, and put $a_i=w_i\nrm{\pi_i(s_i)v_i-v_i}^2/E_i$ with
$E_i=\sum_{j<m}w_j\nrm{\pi_i(s_j)v_i-v_i}^2$. Then $\sum_{i<m}a_i\le256\ln\card G$.
\item In the setting of (i), $\card{\{i\in\nset m:a_i\ge\alpha\}}\le256\ln\card G/\alpha$ for every real
$\alpha>0$.
\item Suppose that $\card G\ge2$, let $\Delta(g)$ and $\Delta(s,w)$ be the matrices of
\cref{sec:sparsification-consequences}, and for $i\in\nset m$ and $f\colon G\to\C$ put
$\ell_i(f)=w_i\operatorname{Re}\bigl(f^*\Delta(s_i)f\bigr)/\operatorname{Re}\bigl(f^*\Delta(s,w)f\bigr)$. Then
$\sum_{i<m}\ell_i(f_i)\le256\ln\card G$ for all $f_0,\dots,f_{m-1}\colon G\to\C$, and
$\sum_{i<m}\sup_{f\colon G\to\C}\ell_i(f)\le256\ln\card G$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The proof of \cref{thm:importance} above uses neither $\card G\ge2$ nor completeness, and
\cref{prop:sorted} is stated for complex inner product spaces. (ii) Each $a_i$ is nonnegative, so, with
$A=\{i:a_i\ge\alpha\}$, $\alpha\card A\le\sum_{i\in A}a_i\le\sum_ia_i\le256\ln\card G$ by (i).

(iii) Let $\Hil=\C^G$ with the inner product $\ip fh=\sum_x\overline{f(x)}h(x)$, a complex Hilbert space,
and $(\rho(g)f)(x)=f(xg)$. Each $\rho(g)$ is a surjective linear isometry, by reindexing along $x\mapsto xg$,
and $(\rho(gh)f)(x)=(\rho(h)f)(xg)$, so $\rho\colon G\to\Isom\Hil$ is a unitary representation. By ($\ast$) in
the proof of \cref{cor:loewner-representations}, $\operatorname{Re}(f^*\Delta(g)f)=\nrm{\rho(g)f-f}^2$ and
$\operatorname{Re}(f^*\Delta(s,w)f)=\sum_jw_j\nrm{\rho(s_j)f-f}^2$, and \cref{thm:importance} with
$\Hil_i=\Hil$, $\pi_i=\rho$ and $v_i=f_i$ is the first assertion. For the second, $\ell_j(0)=0$ by the
convention $x/0=0$, so the first assertion with $f_j=0$ for $j\ne i$ gives $\ell_i(f)\le256\ln\card G$ for
all $f$, and every supremum is a real number. For $m=0$ the left side is $0\le256\ln\card G$. For $m\ge1$
and $\delta>0$ choose $f_i$ with $\ell_i(f_i)>\sup_f\ell_i(f)-\delta/m$; then
$\sum_i\sup_f\ell_i(f)-\delta<\sum_i\ell_i(f_i)\le256\ln\card G$, and $\delta>0$ is arbitrary.
\end{proof}

The constant $256$ of \cref{thm:importance} cannot be replaced by a constant below $1/\ln2$.

\begin{corollary}[Coordinate characters of $\mathbb F_2^k$]\label{cor:hypercube}
Let $k\in\N$ and $G=\mathbb F_2^k$, written additively, let $e_0,\dots,e_{k-1}$ be its coordinate vectors,
let $\rho$ be the unitary representation $(\rho(g)f)(x)=f(x+g)$ on $\C^G$ with
$\ip fh=\sum_x\overline{f(x)}h(x)$, and for $i\in\nset k$ let $\chi_i(x)=(-1)^{x_i}$.
\begin{enumerate}[label=(\roman*)]
\item For every $i\in\nset k$,
\[
\frac{\nrm{\rho(e_i)\chi_i-\chi_i}^2}{\sum_{j<k}\nrm{\rho(e_j)\chi_i-\chi_i}^2}=1 ;
\]
the sum of these $k$ quotients is $k$, and $\ln\card G=k\ln2$.
\item If $c\in\R$ is such that the inequality of \cref{thm:importance} with $c$ in place of $256$ holds for
all $G$, $m$, $s$, $w$, $\Hil_i$, $\pi_i$ and $v_i$ as there, then $c\ge1/\ln2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) $\nrm{\rho(e_j)\chi_i-\chi_i}^2=\sum_x\abs{\chi_i(x+e_j)-\chi_i(x)}^2$, and $\chi_i(x+e_j)$ is $-\chi_i(x)$ if
$j=i$ and $\chi_i(x)$ otherwise; so this norm is $4\card G$ if $j=i$ and $0$ otherwise, and $\card G=2^k$.
(ii) For $k=1$, $m=1$, $s_0=e_0$, $w_0=1$, $\Hil_0=\C^G$, $\pi_0=\rho$ and $v_0=\chi_0$, the left side of
\cref{thm:importance} is $1$ by (i), and $\card G=2$, so $1\le c\ln2$.
\end{proof}

\section{Perfect matchings and connectivity}\label{sec:matching}

This section proves \cref{thm:matching}. A family of diagonal matrices with nested supports has
connectivity parameter $2$, and every reweighting that approximates its sum within $1\pm\varepsilon$ needs a
support that grows logarithmically (\cref{prop:diagonal}). The matching family of \cref{def:matching}
realises this prefix structure by commuting Laplacians of perfect matchings: on each block of four vertices
the matrices of the family take one of two forms, and the block $b$ separates the first $b$ matrices from
the others (\cref{cor:matching-diagonal}). Its connectivity parameter is $3$ for every $\alpha\in(0,1]$,
and test vectors constant on the halves of one block force the logarithmic support
(\cref{prop:connectivity}). Throughout the section, for a finite set $X$, a real $X\times X$ matrix $M$ and
$y\in\R^X$ we write $y^{\mathsf T}My=\sum_{x}y(x)\sum_{x'}M_{xx'}y(x')$.

\begin{definition}[Matching Laplacians and the connectivity parameter]\label{def:connectivity}
Let $X$ be a finite set and $\tau$ a permutation of $X$. The \emph{permutation matrix} $\pmat\tau$ and the
\emph{Laplacian} $\ml\tau$ of $\tau$ are the real $X\times X$ matrices
\[
(\pmat\tau)_{x,y}=\ind{\tau(x)=y},\qquad \ml\tau=I-\pmat\tau .
\]
If $\tau(\tau(x))=x$ and $\tau(x)\ne x$ for all $x\in X$, then $\tau$ is a perfect matching of $X$ and
$\ml\tau$ is the Laplacian of a perfect matching. If $\tau(\tau(x))=x$ for all $x$, then
$2I-\pmat\tau-\pmat\tau^{\mathsf T}=2\ml\tau$, since $\tau(y)=x$ holds exactly when $\tau(x)=y$. Let $r\in\N$, let $\iota$ be a finite set, let
$A_0,\dots,A_{r-1}$ be real $\iota\times\iota$ matrices and let $\alpha\in\R$. Let $\mathcal K$ be the set
of $k\in\N$ such that for every $T\subseteq\nset r$ with $\card T\ge k$ there is $i\in T$ with
\[
\sum_{j\in T\setminus\{i\}}A_j-\alpha A_i\lge0 .
\]
The integer $r+1$ belongs to $\mathcal K$, since no subset of $\nset r$ has more than $r$ elements. The
\emph{connectivity parameter} $\Nc(\alpha;A)$ is the least element of $\mathcal K$. Since $T=\emptyset$
contains no $i$, $0\notin\mathcal K$, and so $1\le\Nc(\alpha;A)\le r+1$. The \emph{threshold constant} is
$\alst=(\sqrt{7/3}-1)/2$.
\end{definition}

\subsection{The prefix obstruction}\label{sec:matching-diagonal}

For $m\in\N$ and $i\in\nset m$ let $D_i$ be the real diagonal $\nset m\times\nset m$ matrix with diagonal
entries $(D_i)_{ll}=\ind{i\le l}$, $l\in\nset m$. Read at the position $l$, the diagonal entries of
$D_0,\dots,D_{m-1}$ form the word $1^{l+1}0^{m-l-1}$. These words form the complete prefix code of
Example~5.8 of Brakensiek and Guruswami \cite[Section~5.1]{BrakensiekGuruswami2024}, who show that its
non-redundancy is one and that, with the weights $2^i$, every $\varepsilon$-sparsifier with
$\varepsilon<1/2$ keeps every coordinate.

\begin{proposition}[Diagonal family]\label{prop:diagonal}
\begin{enumerate}[label=(\roman*)]
\item Let $m\ge2$. Then $\Nc(\alpha;D_0,\dots,D_{m-1})=2$ for every real $\alpha$ with $0<\alpha\le1$.
\item Let $m\in\N$, let $0<\varepsilon<1$, let $\rho=(1+\varepsilon)/(1-\varepsilon)$ and let $\mu\in\R^m$
be such that $\sum_i\mu_iD_i-(1-\varepsilon)\sum_iD_i\lge0$ and $(1+\varepsilon)\sum_iD_i-\sum_i\mu_iD_i\lge0$.
Then, with $k=\card{\supp\mu}$,
\[
m\le\frac{\rho\,(\rho^k-1)}{\rho-1} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For $T\subseteq\nset m$, $i\in\nset m$ and $\alpha\in\R$ the matrix $\sum_{j\in T}D_j-\alpha D_i$ is diagonal
with entries $\card{\{j\in T:j\le l\}}-\alpha\ind{i\le l}$, and a real diagonal matrix is positive
semidefinite if and only if its diagonal entries are nonnegative.

(i) Let $T$ have at least two elements, let $i=\max T$ and let $j\in T$ with $j<i$. For every $l$ with
$i\le l$ also $j\le l$, so the entry at $l$ of $\sum_{j'\in T\setminus\{i\}}D_{j'}-\alpha D_i$ is at least
$1-\alpha\ge0$, and for $l<i$ it is at least $0$. Hence $2$ belongs to the set $\mathcal K$ of
\cref{def:connectivity}. For $T=\{0\}$ the matrix $-\alpha D_0$ has the entry $-\alpha<0$ at $l=0$, so
neither $0$ nor $1$ belongs to $\mathcal K$, and its least element is $2$.

(ii) Write $F(L)=\sum_{i\le L}\mu_i$ and $S_L=\{i\le L:\mu_i\ne0\}$ for $L\in\nset m$, and
$g(c)=\sum_{t=1}^c\rho^t=\rho(\rho^c-1)/(\rho-1)$; note $\rho>1$. The entries at $L$ of the two matrices of
the hypothesis give $(1-\varepsilon)(L+1)\le F(L)\le(1+\varepsilon)(L+1)$, since $\sum_{i<m}\ind{i\le L}=L+1$.
We show $L+1\le g(\card{S_L})$ by strong induction on $L$. The set $S_L$ is nonempty, as otherwise
$F(L)=0<(1-\varepsilon)(L+1)$. Let $K=\max S_L$; then $F(L)=F(K)$, so
$(1-\varepsilon)(L+1)\le(1+\varepsilon)(K+1)$, that is $L+1\le\rho(K+1)$. If $K=0$, then
$L+1\le\rho\le g(\card{S_L})$. If $K\ge1$, then $K-1<L$, the set $S_{K-1}\cup\{K\}$ lies in $S_L$ and
$K\notin S_{K-1}$, so $\card{S_{K-1}}+1\le\card{S_L}$, and by the induction hypothesis
$L+1\le\rho\,g(\card{S_{K-1}})+\rho=g(\card{S_{K-1}}+1)\le g(\card{S_L})$, since $g$ is increasing. For
$m=0$ the claim reads $0\le0$; for $m\ge1$ take $L=m-1$ and use $\card{S_{m-1}}\le k$.
\end{proof}

\subsection{The matching family}

\begin{definition}[Block pairings and the matching family]\label{def:matching}
For $I,x\in\N$ let
\[
\bp I(x)=\begin{cases} x+1 & \text{if } \fl{x/4}<I \text{ and $x$ is even},\\
x-1 & \text{if } \fl{x/4}<I \text{ and $x$ is odd},\\
x+2 & \text{if } \fl{x/4}\ge I \text{ and } x\bmod4<2,\\
x-2 & \text{if } \fl{x/4}\ge I \text{ and } x\bmod4\ge2.\end{cases}
\]
For $m,I\in\N$ the map $\bp I$ restricts to an involution of $\nset{4(m+1)}$ (\cref{cor:matching-diagonal}(i));
this permutation of $\nset{4(m+1)}$ is the \emph{block involution} $\bp{m,I}$. For $m\in\N$ and $i\in\nset m$
the \emph{matching family} is
\[
A_i=\ml{\bp{m,i+1}},
\]
a real $\nset{4(m+1)}\times\nset{4(m+1)}$ matrix.
\end{definition}

The vertex set $\nset{4(m+1)}$ is split into the $m+1$ blocks $\{4b,4b+1,4b+2,4b+3\}$, $b\le m$. The pairing
$\bp I$ matches the two elements of each half of the blocks $b<I$, and the two halves of the blocks $b\ge I$.
Write $x=4\nu+\theta$ with $\nu=\fl{x/4}$ and $\theta=x\bmod4$. The four cases of \cref{def:matching} say that
$\bp I(x)=4\nu+(\theta\oplus1)$ if $\nu<I$ and $\bp I(x)=4\nu+(\theta\oplus2)$ if $\nu\ge I$, where $\oplus$ is the
bitwise exclusive or on $\{0,1,2,3\}$; so $\bp I$ keeps the block, $\theta\oplus1$ changes the parity of $\theta$
and keeps $\fl{\theta/2}$, and $\theta\oplus2$ does the opposite.

\begin{corollary}[The matching family]\label{cor:matching-diagonal}
Let $m\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For all $I,J,K,x\in\N$: $\bp I(\bp I(x))=x$ and $\bp I(x)\ne x$; $\bp I(\bp J(x))=\bp J(\bp I(x))$;
if $I<J<K$, then $\bp J(x)=\bp I(x)$ or $\bp J(x)=\bp K(x)$; if $x<4(m+1)$, then $\bp I(x)<4(m+1)$. The
block involution satisfies $\bp{m,I}(\bp{m,I}(y))=y$ for every $y\in\nset{4(m+1)}$.
\item Let $X$ be a finite set, $\tau$ and $\sigma$ permutations of $X$, and $y\in\R^X$. Then
$(\ml\tau y)(x)=y(x)-y(\tau(x))$ for every $x\in X$. If $\tau(\tau(x))=x$ for all $x$, then
$y^{\mathsf T}\ml\tau y=\frac12\sum_{x\in X}\bigl(y(x)-y(\tau(x))\bigr)^2$ and $\ml\tau$ is symmetric and
positive semidefinite. If $\tau(\sigma(x))=\sigma(\tau(x))$ for all $x$, then $\ml\tau\ml\sigma=\ml\sigma\ml\tau$.
For $i\in\nset m$ and $y\in\R^{\nset{4(m+1)}}$,
$y^{\mathsf T}A_iy=\frac12\sum_{x}\bigl(y(x)-y(\bp{m,i+1}(x))\bigr)^2$, and $A_i$ is symmetric and positive
semidefinite.
\item There is a real $\nset{4(m+1)}\times\nset{4(m+1)}$ matrix $U$ with $U^{\mathsf T}U=I$ and
$UU^{\mathsf T}=I$ such that for every $i\in\nset m$ there is $d\colon\nset{4(m+1)}\to\R$ with
$d(x)\in\{0,2\}$ for all $x$ and $U^{\mathsf T}A_iU=\diag(d)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Since $\bp I$ keeps $\nu$, it applies the same map $\theta\mapsto\theta\oplus c$, $c\in\{1,2\}$, twice, and
$\theta\oplus c\oplus c=\theta\ne\theta\oplus c$. Both $\bp I(\bp J(x))$ and $\bp J(\bp I(x))$ are
$4\nu+(\theta\oplus c\oplus c')$ with $c,c'\in\{1,2\}$ determined by $\nu<I$ and $\nu<J$. If $I<J<K$ and
$\nu<J$, then $\nu<K$ and $\bp J(x)=4\nu+(\theta\oplus1)=\bp K(x)$; if $\nu\ge J$, then $\nu\ge I$ and
$\bp J(x)=\bp I(x)$. If $x<4(m+1)$, then $\nu\le m$ and $\bp I(x)\le4\nu+3<4(m+1)$; so $\bp I$ restricts to
$\nset{4(m+1)}$, and the restriction $\bp{m,I}$ is an involution.

(ii) $(\pmat\tau y)(x)=\sum_{x'}\ind{\tau(x)=x'}y(x')=y(\tau(x))$. If $\tau$ is an involution, substituting
$\tau(x)$ for $x$ in $y^{\mathsf T}\ml\tau y=\sum_xy(x)\bigl(y(x)-y(\tau(x))\bigr)$ gives
$\sum_xy(\tau(x))\bigl(y(\tau(x))-y(x)\bigr)$, and adding the two expressions gives the formula; $\pmat\tau$
is symmetric since $\tau(x')=x$ exactly when $\tau(x)=x'$, and the form is nonnegative, so $\ml\tau$ is
positive semidefinite (\cref{sec:conventions}). Since $\pmat\alpha\pmat\beta=\pmat{\beta\circ\alpha}$ for
permutations $\alpha,\beta$, commuting $\tau$ and $\sigma$ give $\pmat\tau\pmat\sigma=\pmat\sigma\pmat\tau$, and
$\ml\tau\ml\sigma=I-\pmat\tau-\pmat\sigma+\pmat\tau\pmat\sigma$ is symmetric in $\tau$ and $\sigma$. The
statement on $A_i$ is the case $\tau=\bp{m,i+1}$, an involution by (i).

(iii) For $r,c\in\{0,1,2,3\}$ put $W_{rc}=\frac12(-1)^{(r\bmod2)(c\bmod2)+\fl{r/2}\fl{c/2}}$, the
$4\times4$ Walsh matrix; a direct computation gives $W^{\mathsf T}W=WW^{\mathsf T}=I$. Changing $r\bmod2$
and keeping $\fl{r/2}$ multiplies $W_{rc}$ by $(-1)^{c\bmod2}$, and changing $\fl{r/2}$ and keeping $r\bmod2$
multiplies it by $(-1)^{\fl{c/2}}$. Let $U_{xy}=\ind{\fl{x/4}=\fl{y/4}}\,W_{x\bmod4,\,y\bmod4}$, the block
diagonal matrix with the block $W$ on each block of vertices; then $U^{\mathsf T}U=UU^{\mathsf T}=I$. Let
$i\in\nset m$, $I=i+1$ and $\tau=\bp{m,I}$, and put $d(y)=1-(-1)^{y\bmod2}$ if $\fl{y/4}<I$ and
$d(y)=1-(-1)^{\fl{(y\bmod4)/2}}$ otherwise, so $d(y)\in\{0,2\}$. By (ii), $(A_iU)_{xy}=U_{xy}-U_{\tau(x)y}$. If
$\fl{x/4}\ne\fl{y/4}$, both entries of $U$ vanish. Otherwise $\fl{x/4}<I$ exactly when $\fl{y/4}<I$, and the
description of $\bp I$ above with the two rules for $W$ gives $U_{\tau(x)y}=(1-d(y))U_{xy}$. Hence
$A_iU=U\diag(d)$, and $U^{\mathsf T}A_iU=\diag(d)$.
\end{proof}

In the basis given by $U$, the matrix $A_i$ is diagonal with the entries $(0,2,0,2)$ on each block $b\le i$
and $(0,0,2,2)$ on each block $b>i$. Every block thus carries only these two four-dimensional diagonals, and
the block $b$ separates the matrices $A_0,\dots,A_{b-1}$ from $A_b,\dots,A_{m-1}$; this is the prefix
structure of \cref{prop:diagonal}, realised by commuting Laplacians of perfect matchings.

\begin{proposition}[Connectivity parameter and support]\label{prop:connectivity}
\begin{enumerate}[label=(\roman*)]
\item $0<\alst\le1$.
\item Let $m\ge2$. The matching family $A_0,\dots,A_{m-1}$ has the following properties, and so there are
real $\nset{4(m+1)}\times\nset{4(m+1)}$ matrices $A_0,\dots,A_{m-1}$ with them:
\begin{enumerate}[label=(\alph*)]
\item for each $i\in\nset m$ there is a permutation $\tau$ of $\nset{4(m+1)}$ with $\tau(\tau(x))=x$ and
$\tau(x)\ne x$ for all $x$ and $A_i=\ml\tau$;
\item $A_iA_j=A_jA_i$ for all $i,j\in\nset m$;
\item $\Nc(\alpha;A_0,\dots,A_{m-1})=3$ for every real $\alpha$ with $0<\alpha\le1$;
\item for every $\varepsilon$ with $0<\varepsilon<1$ and every $\mu\in\R^m$ with
$\sum_i\mu_iA_i-(1-\varepsilon)\sum_iA_i\lge0$ and $(1+\varepsilon)\sum_iA_i-\sum_i\mu_iA_i\lge0$,
\[
\frac{\ln m}{\ln\bigl(2/(1-\varepsilon)\bigr)}\le\card{\supp\mu} .
\]
\end{enumerate}
\item Let $X$ be a finite set, $r\ge2$, and let $A_0,\dots,A_{r-1}$ be pairwise distinct Laplacians of perfect
matchings of $X$. Then $\Nc(\alpha;A_0,\dots,A_{r-1})\ge3$ for every real $\alpha>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We have $(\sqrt{7/3})^2=7/3$ and $1<7/3\le9$, so $1<\sqrt{7/3}\le3$ and $0<(\sqrt{7/3}-1)/2\le1$.

(ii) The permutation $\tau=\bp{m,i+1}$ is a fixed-point-free involution with $A_i=\ml\tau$ by
\cref{cor:matching-diagonal}(i), which is (a), and (b) follows from \cref{cor:matching-diagonal}(i) and (ii),
since $\bp{m,i+1}$ and $\bp{m,j+1}$ commute. The quadratic form is linear in the matrix:
$y^{\mathsf T}(\sum_{l\in S}c_lM_l)y=\sum_{l\in S}c_l\,y^{\mathsf T}M_ly$. We use two families of test vectors
supported on one block. For $b,x\in\N$ put
\[
u_b(x)=\ind{\fl{x/4}=b}\cdot\begin{cases}1&\text{if }x\bmod4<2,\\-1&\text{otherwise,}\end{cases}\qquad
q_b(x)=\ind{\fl{x/4}=b}\cdot\begin{cases}1&\text{if $x$ is even},\\-1&\text{otherwise,}\end{cases}
\]
regarded as vectors in $\R^{\nset{4(m+1)}}$, and $\kappa_m(b)=\sum_{x\in\nset{4(m+1)}}4\ind{\fl{x/4}=b}$, which
is positive for $b\le m$ (the term $x=4b$ is $4$). The pairing $\bp I$ keeps the half of $\theta$ for $\nu<I$
and changes it for $\nu\ge I$, and the other way round for the parity. Hence
$(u_b(x)-u_b(\bp I(x)))^2$ is $0$ if $b<I$ and $4\ind{\fl{x/4}=b}$ if $b\ge I$, and
$(q_b(x)-q_b(\bp I(x)))^2$ is $4\ind{\fl{x/4}=b}$ if $b<I$ and $0$ if $b\ge I$. By
\cref{cor:matching-diagonal}(ii) with $I=i+1$,
\[
u_b^{\mathsf T}A_iu_b=\begin{cases}0&\text{if }b\le i,\\\tfrac12\kappa_m(b)&\text{if }b>i,\end{cases}
\qquad
q_b^{\mathsf T}A_iq_b=\begin{cases}\tfrac12\kappa_m(b)&\text{if }b\le i,\\0&\text{if }b>i.\end{cases}
\tag{1}
\]
The test vector $u_b$ thus sees exactly the matrices $A_0,\dots,A_{b-1}$.

(c) Let $\mathcal K$ be the set of \cref{def:connectivity} for $\alpha$ and $A_0,\dots,A_{m-1}$. First,
$3\in\mathcal K$. Let $T\subseteq\nset m$ with $\card T\ge3$, $i=\min T$, $k=\max T$, and $j\in T$ with
$i<j<k$. The matrix $M=\sum_{l\in T\setminus\{j\}}A_l-\alpha A_j$ is symmetric. For $y\in\R^{\nset{4(m+1)}}$
write $Q_l=y^{\mathsf T}A_ly\ge0$. By \cref{cor:matching-diagonal}(i), at every $x$ the point
$\bp{m,j+1}(x)$ equals $\bp{m,i+1}(x)$ or $\bp{m,k+1}(x)$, so
$(y(x)-y(\bp{m,j+1}(x)))^2$ is at most the sum of the two corresponding squares, and summing over $x$ gives
$Q_j\le Q_i+Q_k$. Hence $y^{\mathsf T}My\ge Q_i+Q_k-\alpha Q_j\ge(1-\alpha)Q_j\ge0$, and $M\lge0$. Second,
every $k\in\mathcal K$ satisfies $k\ge3$. Otherwise $T=\{0,1\}$, of size $2\ge k$, has an $i\in T$ with
$\sum_{l\in T\setminus\{i\}}A_l-\alpha A_i\lge0$. If $i=0$, this matrix is $A_1-\alpha A_0$, and by (1) for
$b=1$, $u_1^{\mathsf T}A_1u_1=0$ and $u_1^{\mathsf T}A_0u_1=\frac12\kappa_m(1)>0$; if $i=1$, it is
$A_0-\alpha A_1$, and $q_1^{\mathsf T}A_0q_1=0$, $q_1^{\mathsf T}A_1q_1=\frac12\kappa_m(1)>0$. In both cases
the quadratic form at the test vector is $-\alpha\cdot\frac12\kappa_m(1)<0$, a contradiction. So the least
element of $\mathcal K$ is $3$.

(d) For $b\in\N$ put $S_b=\{i\in\supp\mu:i+1\le b\}$ and $F(b)=\sum_{i\in S_b}\mu_i$. For $1\le b\le m$, (1)
and linearity give $u_b^{\mathsf T}(\sum_i\mu_iA_i)u_b=\frac12\kappa_m(b)F(b)$ and
$u_b^{\mathsf T}(\sum_iA_i)u_b=\frac12\kappa_m(b)\,b$, so the two hypotheses at $u_b$ and $\kappa_m(b)>0$ give
\[
(1-\varepsilon)b\le F(b)\le(1+\varepsilon)b .\tag{2}
\]
In particular $S_b\ne\emptyset$, since otherwise $F(b)=0$. Put $\lambda=2/(1-\varepsilon)>1$, so that
$(1-\varepsilon)\lambda=2>1+\varepsilon$. We show $b\le\lambda^{\card{S_b}}$ for $1\le b\le m$ by strong
induction on $b$. Let $i_0=\max S_b$; then $S_b=S_{i_0+1}$, so $F(b)=F(i_0+1)\le(1+\varepsilon)(i_0+1)$ by
(2). If $i_0=0$, then $(1-\varepsilon)b\le1+\varepsilon<(1-\varepsilon)\lambda$, so
$b<\lambda\le\lambda^{\card{S_b}}$. If $i_0\ge1$, the induction hypothesis gives $i_0\le\lambda^c$ with
$c=\card{S_{i_0}}\ge1$, and $\card{S_b}=c+1$, since $S_{i_0+1}$ is the disjoint union of $S_{i_0}$ and
$\{i_0\}$. As $(1+\varepsilon)\le(1-\varepsilon)\lambda\le(1-\varepsilon)\lambda^c$,
\[
(1-\varepsilon)b\le(1+\varepsilon)(\lambda^c+1)\le(1+\varepsilon)\lambda^c+(1-\varepsilon)\lambda^c
=(1-\varepsilon)\lambda^{c+1},
\]
and $b\le\lambda^{\card{S_b}}$. For $b=m$ this gives $m\le\lambda^{\card{\supp\mu}}$, and taking logarithms,
with $\ln\lambda>0$, gives (d).

(iii) Let $i\ne j$, $A_i=\ml\sigma$ and $A_j=\ml\tau$ with perfect matchings $\sigma\ne\tau$, let
$\sigma(x_0)\ne\tau(x_0)$ and let $y$ be the indicator of $\{x_0,\tau(x_0)\}$. Then $y\circ\tau=y$, so
$y^{\mathsf T}A_jy=0$ by \cref{cor:matching-diagonal}(ii), while $y(x_0)=1$ and $y(\sigma(x_0))=0$ give
$y^{\mathsf T}A_iy\ge\frac12$. Hence $A_j-\alpha A_i$ is not positive semidefinite. If some $k\le2$ belonged to
the set $\mathcal K$ of \cref{def:connectivity}, then $T=\{0,1\}$ would contain an $i$ with
$A_{1-i}-\alpha A_i\lge0$, which the first part excludes; so $\Nc(\alpha;A_0,\dots,A_{r-1})\ge3$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:matching}}{Theorem 1.4}}\label{sec:proof-matching}

\begin{proof}[Proof of \cref{thm:matching}]
Let $m\ge2$ and let $A_0,\dots,A_{m-1}$ be the matching family. Properties (a) and (b) of
\cref{prop:connectivity}(ii) are the first two assertions of \cref{thm:matching}. By
\cref{prop:connectivity}(i), $\alpha=\alst$ satisfies $0<\alpha\le1$, so $\Nc(\alst;A_0,\dots,A_{m-1})=3$ by
(c). For $0<\varepsilon<1$ and $\mu\in\R^m$ with $\mu_i\ge0$ for all $i$ and the two Loewner inequalities, (d)
gives the bound on $\card{\supp\mu}$; it holds without the sign condition on $\mu$.
\end{proof}

\section{Remaining questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is there an absolute constant $C$ such that for every $n\ge2$, all weights $w_{ij}\ge0$ and every
$\varepsilon\in(0,1)$ there are weights $w'_{ij}$ with the properties (i), (ii) and (iv) of
\cref{thm:quantum}, one choice of weights for every $d$, and with $w'_{ij}\ne0$ for at most
$C\varepsilon^{-2}n$ pairs $i<j$?
The question of Basu, Brakensiek, Kothari and Putterman recalled in
\cref{sec:intro-comparison} concerns qubits, that is $d=2$, and allows an arbitrary dependence on
$\varepsilon$. \Cref{thm:quantum} gives
$2^{76}\varepsilon^{-2}n\ln n$.
\item For every finite group $G$ of order $N$, all $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ there is
$w'\in\R^m$ with $w'_i\ge0$ for all $i$, $w'_i=0$ for every $i$ with $w_i=0$, at most $N-1$ nonzero entries
and $\sum_iw'_i\,d(s_i)=\sum_iw_i\,d(s_i)$ for every function $d$ of negative type on $G$: since $d(1)=0$,
the indices with $s_i=1$ can be dropped, and the weights of the indices with the same element $s_i$ can
be moved to one of them with positive weight.
For each fixed $\varepsilon\in(0,1)$, is there $c(\varepsilon)>0$ such that every finite group $G$
of order $N\ge2$ has $m$, $s\in G^m$ and $w\in\R^m$ with $w_i\ge0$ for which every $w'$ with the
properties (i), (ii) and (iv) of \cref{thm:cayley} has at least $c(\varepsilon)\ln N$ nonzero entries?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0088} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, of the copies of files of
batch \texttt{B0049} that it ships, and of the Lake project \texttt{papers/P0035/lean} of
\cite{li2026math}, which requires Mathlib and batch \texttt{B0088}. The first four rows give the
restatements of the theorems of \cref{sec:intro} in the file \texttt{P0035/Theorems.lean} of that Lake
project and the corresponding batch propositions. Subsequent rows identify the declarations supplying
each printed result, including results assembled from more than one project. The \texttt{B0049}
declarations are taken from the copies shipped with \texttt{B0088}.

A path such as \texttt{B0088/Statements/Main.lean} denotes the file
\path{batches/B0088/B0088/Statements/Main.lean} of \cite{clarelab2026math} at commit \texttt{\rev}, the
commit of the tag \texttt{B0088}, and the names in it are relative to the namespace \texttt{B0088}. The
batch contains, in its directory \texttt{batches/B0088/B0049}, unchanged copies of the two files
\path{LogConcave/Basic.lean} and \path{LogConcave/OneDim.lean} of batch \texttt{B0049} of
\cite{clarelab2026math}, which the file \path{B0088/Convex/BrunnMinkowski.lean} imports; a path such as
\texttt{B0049/LogConcave/OneDim.lean} denotes the file \path{batches/B0088/B0049/LogConcave/OneDim.lean}
of \cite{clarelab2026math} at commit \texttt{\rev}, and the names in it are relative to the namespace
\texttt{B0049}. A path such as \texttt{P0035/Theorems.lean} denotes the file
\path{papers/P0035/lean/P0035/Theorems.lean} of \cite{li2026math}, and the names in it are relative to
the namespace \texttt{P0035}. A name followed by \texttt{(private, File.lean)} is a private declaration of
that file.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:cayley}] \path{thm_cayley_sparsifiers}, \path{Statements.LogarithmicCayleySparsifiers}, \path{R0200}, \path{logarithmic_cayley_sparsifiers}, in \path{P0035/Theorems.lean}, \path{B0088/Statements/Main.lean}, \path{B0088/Verify.lean}, \path{B0088/Sparsification/Main.lean}
\item[\cref{thm:quantum}] \path{thm_quantum_cut_sparsifiers}, \path{Statements.QuantumCutSparsifiers}, \path{quantumCutHamiltonian}, \path{swapOperator}, \path{R0201}, \path{quantum_cut_sparsifiers}, in \path{P0035/Theorems.lean}, \path{B0088/Statements/Main.lean}, \path{B0088/Verify.lean}, \path{B0088/QuantumCut/Main.lean}
\item[\cref{thm:importance}] \path{thm_total_importance}, \path{Statements.LogarithmicTotalImportance}, \path{R0202}, \path{logarithmic_total_importance}, in \path{P0035/Theorems.lean}, \path{B0088/Statements/Main.lean}, \path{B0088/Verify.lean}, \path{B0088/Importance/Main.lean}
\item[\cref{thm:matching}] \path{thm_connectivity_threshold}, \path{Statements.ConnectivityThresholdFails}, \path{matchingLaplacian}, \path{connectivityParameter}, \path{connectivityThresholdConstant}, \path{R0203}, \path{connectivity_threshold_fails}, in \path{P0035/Theorems.lean}, \path{B0088/Statements/Main.lean}, \path{B0088/Verify.lean}, \path{B0088/Matching/Main.lean}
\item[\cref{def:mean}] \path{rademacher}, \path{uniformMean}, in \path{B0088/Entropy/Bias.lean}
\item[\cref{def:negtype}] \path{gaussianKernel}, \path{IsNegativeType}, in \path{B0088/Kernel/NegativeType.lean}
\item[\cref{def:cone}] \path{IsNonnegCone}, \path{energyCone}, \path{supportFunction}, in \path{B0088/Width/Basic.lean}
\item[\cref{prop:negtype}] \path{sum_mul_negativeType_nonpos}, \path{posSemidef_centeredKernel}, \path{exists_representation_of_isNegativeType}, \path{productRegularIsometry}, \path{productRegularIsometry_apply}, \path{productRegularRepresentation}, \path{isNegativeType_zero}, \path{IsNegativeType.add}, \path{IsNegativeType.smul}, \path{IsNegativeType.nonneg}, \path{gaussianKernel_diag}, \path{isNegativeType_of_sum_norm_sq}, \path{isNegativeType_representation}, \path{isNegativeType_permutation}, \path{posSemidef_of_quadratic}, \path{quadratic_nonneg_of_posSemidef}, \path{symm_of_posSemidef}, \path{posSemidef_hadamardPow}, \path{posSemidef_map_exp}, \path{posSemidef_gram}, \path{posSemidef_exp_neg_sum_norm_sq}, in \path{P0035/NegativeType.lean}, \path{B0088/Kernel/NegativeType.lean}, \path{B0088/Kernel/Representation.lean}, \path{B0088/Kernel/Exponential.lean}
\item[\cref{def:density}] \path{IsDensityMatrix}, \path{IsSelfAdjointContraction}, \path{vonNeumannEntropy}, in \path{B0088/Entropy/Basic.lean}
\item[\cref{lem:spectral}] \path{sum_mul_col_of_mem_unitaryGroup}, \path{sum_mul_row_of_mem_unitaryGroup}, \path{sum_sq_sum_mul_of_mem_unitaryGroup}, \path{vonNeumannEntropy_eq}, \path{mem_unitaryGroup_eigenvectorUnitary}, \path{sum_eigenvalues}, \path{sum_mul_eigenvector}, \path{entry_eq_sum_eigenvalues}, \path{quadratic_eigenvector}, \path{IsDensityMatrix.eigenvalues_nonneg}, \path{IsDensityMatrix.eigenvalues_le_one}, \path{IsDensityMatrix.sum_eigenvalues}, \path{vonNeumannEntropy_nonneg}, \path{vonNeumannEntropy_le_log_card}, in \path{B0088/Entropy/Basic.lean}
\item[\cref{prop:concavity}] \path{IsDensityMatrix.mixture}, \path{entropy_mixture_ge_of_spectral}, \path{entropy_mixture_ge}, \path{entropy_midpoint_ge}, \path{bregman}, \path{sq_sub_sqrt_le_bregman}, \path{sum_overlap_sqrt_le_bregman}, \path{quadratic_eq_sum_sq}, \path{sum_overlap_sq_left}, \path{sum_overlap_sq_right}, \path{sum_overlap_bregman}, \path{expand_right}, \path{expand_left}, \path{trace_mul_sub_eq}, \path{sq_sum_le_of_rows_cols}, \path{sq_trace_le_overlap}, in \path{B0088/Entropy/Mixing.lean}
\item[\cref{cor:trace-norm}] \path{cor_trace_norm}, \path{traceNorm}, \path{traceNorm_eq}, \path{isSelfAdjointContraction_of_unitary}, \path{trace_mul_eq_sum_abs}, \path{entropy_midpoint_ge}, in \path{P0035/TraceNorm.lean}, \path{B0088/Entropy/Mixing.lean}
\item[\cref{prop:schur-entropy}] \path{IsDensityMatrix.hadamard}, \path{vonNeumannEntropy_le_hadamard_of_spectral}, \path{vonNeumannEntropy_le_hadamard}, \path{posSemidef_of_quadratic}, \path{quadratic_nonneg_of_posSemidef}, \path{symm_of_posSemidef}, in \path{B0088/Entropy/SchurMultiplier.lean}, \path{B0088/Kernel/Exponential.lean}
\item[\cref{thm:entropy-budget}] \path{sum_sq_bias_le_entropy_gap_of_adapted}, \path{sum_sq_bias_le_entropy_gap}, in \path{B0088/Entropy/Bias.lean}
\item[\cref{cor:classical-budget}] \path{isDensityMatrix_diagonal_indicator}, \path{isSelfAdjointContraction_diagonal}, \path{trace_diagonal_mul_indicator}, \path{sum_sq_bias_le_log_card}, in \path{B0088/Importance/Bias.lean}
\item[\cref{lem:cone-support}] \path{bddAbove_image_inter_Iic}, \path{zero_mem_energyCone}, \path{nonneg_of_mem_energyCone}, \path{isNonnegCone_energyCone}, \path{le_supportFunction}, \path{exists_near_supportFunction}, \path{nonempty_truncated}, in \path{B0088/Width/Basic.lean}
\item[\cref{def:states}] \path{invariantState}, \path{symmetrizedTranslation}, \path{kernelProduct}, in \path{B0088/Width/States.lean}
\item[\cref{prop:scale-budget}] \path{kernelProduct_symm}, \path{invariantState_kernelProduct_succ}, \path{isDensityMatrix_kernelProduct}, \path{kernelProduct_ge}, \path{sum_sq_bias_scale_le}, \path{symmetrizedTranslation_apply}, \path{isSelfAdjointContraction_symmetrizedTranslation}, \path{trace_symmetrizedTranslation_mul}, \path{invariantState_mul_exp}, \path{isDensityMatrix_invariantState_one}, \path{uniformMean_matrix_apply}, \path{card_pos_real}, in \path{B0088/Width/States.lean}
\item[\cref{thm:width}] \path{width_le}, \path{neg_bias_ge}, \path{sum_update_sub}, \path{dyadic_scale}, \path{exp_sub_exp_ge}, \path{uniformMean_rademacher_mul}, in \path{B0088/Width/Main.lean}, \path{B0088/Width/Basic.lean}
\item[\cref{prop:brunn-minkowski}] \path{brunnMinkowski}, \path{sliceSet}, \path{volume_eq_lintegral_slice}, \path{measurable_volume_slice}, \path{cons_affine}, \path{isCompact_sliceSet}, \path{convex_sliceSet}, \path{smul_add_slice_subset}, \path{convex_slice_subset}, \path{prekopaLeindler_one}, \path{LogConcaveOn.measurable}, \path{brunnMinkowski_edist}, \path{ediam_eq_iSup}, \path{brunnMinkowski_volume}, \path{lintegral_eq_Ioo_of_le_one}, \path{prekopaLeindler_normalized}, \path{exists_normalization}, \path{lintegral_ofReal_const_mul}, \path{LogConcaveOn}, \path{LogConcaveOn.mul}, \path{LogConcaveOn.const_mul}, \path{lt_rpow_mul_rpow}, \path{LogConcaveOn.lt_of_lt}, \path{LogConcaveOn.convex_superlevel}, \path{LogConcaveOn.ordConnected_superlevel}, in \path{B0088/Convex/BrunnMinkowski.lean}, \path{B0049/LogConcave/OneDim.lean}, \path{B0049/LogConcave/Basic.lean}
\item[\cref{lem:box}] \path{setIntegral_box_le}, \path{vertexWeight}, \path{sum_rademacher_weight}, \path{sum_rademacher_weight_mul}, \path{sum_vertexWeight}, \path{sum_vertexWeight_smul}, \path{vertexWeight_nonneg}, \path{integral_linear_weight}, \path{integral_vertexWeight}, in \path{B0088/Convex/Box.lean}
\item[\cref{prop:conic-duality}] \path{exists_dual_of_supportFunction_lt}, \path{mem_closure_of_forall_dual}, \path{strongDual_apply_eq_sum}, \path{IsNonnegCone.convex}, in \path{B0088/Convex/Duality.lean}
\item[\cref{def:disc}] \path{discrepancyBody}, in \path{B0088/Convex/Discrepancy.lean}
\item[\cref{prop:large-body}] \path{exists_large_discrepancyBody_of_weights}, \path{exp_neg_inv_le}, \path{prod_min_ge}, \path{uniformMean_supportFunction_neg}, \path{volume_inter_superlevel_le}, \path{card_filter_sum_le}, \path{sum_pow_fin_le}, \path{pow_le_of_pow_ge}, in \path{B0088/Convex/LargeVolume.lean}, \path{B0088/Convex/Counting.lean}
\item[\cref{prop:minimax}] \path{volume_discrepancyBody_ge}, \path{strongDual_apply_eq_sum}, in \path{B0088/Convex/Minimax.lean}, \path{B0088/Convex/Duality.lean}
\item[\cref{prop:partial-colouring}] \path{exists_partialColoring}, \path{signVector}, \path{exists_point_of_many_translates}, \path{rademacher_sub_cases}, \path{card_hamming_le}, \path{pow_le_of_pow_ge}, in \path{B0088/Convex/PartialColoring.lean}, \path{B0088/Convex/Counting.lean}
\item[\cref{prop:halving}] \path{exists_halving}, \path{sum_finset_eq_sum_equivFin}, \path{exists_step}, \path{cor_partial_coloring}, in \path{B0088/Sparsification/Iteration.lean}, \path{B0088/Sparsification/Step.lean}, \path{P0035/Sparsifiers.lean}
\item[\cref{lem:potential}] \path{exp_neg_two_mul_le}, \path{one_add_le_exp_two_mul}, \path{exp_half_le}, \path{le_exp_neg_half}, \path{sparsificationPotential}, \path{sparsificationPotential_nonneg}, \path{sparsificationPotential_mono}, \path{sparsificationPotential_le}, \path{sparsificationPotential_step}, in \path{B0088/Sparsification/Potential.lean}
\item[\cref{thm:sparsifier}] \path{exists_sparsifier}, in \path{B0088/Sparsification/Main.lean}
\item[\cref{def:swap}] \path{swapOperator}, \path{quantumCutHamiltonian}, in \path{B0088/Statements/Main.lean}
\item[\cref{lem:exchange}] \path{swapOperator_mulVec}, \path{sum_comp_swap}, \path{comp_swap_comp_swap}, \path{isHermitian_swapOperator}, \path{isHermitian_quantumCutHamiltonian}, \path{quadratic_one_sub_swapOperator}, \path{quadratic_quantumCutHamiltonian}, \path{log_factorial_le}, in \path{B0088/QuantumCut/Main.lean}
\item[\cref{cor:loewner-representations}] \path{cayley_loewner_representations}, \path{cayley_loewner_of_representations}, \path{exists_coordinates}, \path{quadratic_cayleyLaplacian}, \path{quadratic_cayleySum}, \path{rightRegular_apply}, \path{regularIsometry}, \path{regularIsometry_apply}, \path{regularRepresentation}, \path{norm_sq_regularRepresentation}, \path{cor_representations}, \path{cor_negative_type}, \path{cor_schreier_form}, \path{cor_schreier}, \path{isNegativeType_actionEnergy}, \path{actionLaplacian}, \path{schreierLaplacian}, \path{actionLaplacian_mulVec}, \path{quadratic_actionLaplacian}, \path{isHermitian_actionLaplacian}, \path{quadratic_schreierLaplacian}, \path{isHermitian_schreierLaplacian}, \path{cor_cayley}, \path{rightRegular}, \path{cayleyLaplacian}, \path{cayleySum}, \path{cayleyLaplacian_eq}, \path{isNegativeType_of_sum_norm_sq}, in \path{P0035/Representations.lean}, \path{P0035/Sparsifiers.lean}, \path{P0035/Schreier.lean}, \path{B0088/Kernel/NegativeType.lean}
\item[\cref{cor:cayley-symmetric}] \path{cor_cayley_symmetric_orbits}, \path{cor_cayley_symmetric_loewner}, \path{cor_cayley_symmetric}, \path{thm_cayley_sparsifiers}, \path{cayley_loewner_of_representations}, \path{cayleySum}, in \path{P0035/Symmetric.lean}, \path{P0035/Corollaries.lean}, \path{P0035/Theorems.lean}, \path{P0035/Representations.lean}, \path{P0035/Schreier.lean}
\item[\cref{rem:alon-roichman}] \path{cor_alon_roichman}, \path{sum_norm_sub_sq_eq}, \path{cor_negative_type}, in \path{P0035/Sparsifiers.lean}
\item[\cref{cor:quantum-factorial}] \path{permutationLaplacian_swap}, \path{cor_tensor_permutations}, \path{tensorAction}, \path{permutationLaplacian}, \path{permutationSum}, \path{permutationLaplacian_eq}, \path{cor_schreier}, \path{cor_quantum_cut_factorial}, \path{swapOperator}, \path{comp_swap_comp_swap}, in \path{P0035/Corollaries.lean}, \path{P0035/Schreier.lean}, \path{P0035/QuantumCut.lean}, \path{B0088/Statements/Main.lean}, \path{B0088/QuantumCut/Main.lean}
\item[\cref{cor:subgroup}] \path{exists_sparsifier_subgroup}, \path{isNegativeType_comp_subtype}, \path{cor_cayley_subgroup}, \path{cor_tensor_permutations_subgroup}, \path{cor_quantum_cut_subgroup}, \path{cor_quantum_cut_components}, \path{swapGraph}, \path{reachable_of_mem_closure_swap}, \path{mem_orbit_closure_swap_iff}, \path{card_closure_swap}, \path{exists_sparsifier}, \path{isNegativeType_representation}, \path{permutationSum}, \path{quantumCutHamiltonian}, in \path{P0035/Subgroup.lean}, \path{B0088/Sparsification/Main.lean}, \path{B0088/Kernel/Representation.lean}, \path{P0035/Schreier.lean}, \path{B0088/Statements/Main.lean}
\item[\cref{def:lazy}] \path{lazyAverage}, \path{lazyProduct}, in \path{B0088/Importance/Operator.lean}
\item[\cref{prop:lazy-product}] \path{lazyProduct}, \path{lazyProduct_zero}, \path{lazyProduct_succ}, \path{re_inner_sub_lazyProduct_le_aux}, \path{re_inner_sub_lazyProduct_le}, \path{re_inner_real_smul_right}, \path{inner_map_left_eq}, \path{lazyAverage}, \path{re_inner_sub_lazyAverage}, \path{norm_sq_lazyAverage_le}, in \path{B0088/Importance/Operator.lean}
\item[\cref{def:walk}] \path{stepWeight}, \path{walkMean}, \path{stepElement}, \path{walk}, \path{prefixWalk}, \path{suffixWalk}, in \path{B0088/Importance/Walk.lean}
\item[\cref{prop:walk-mean}] \path{walkMean_walk}, \path{walkMean_norm_sq_le}, \path{stepWeight}, \path{sum_stepWeight}, \path{stepWeight_nonneg}, \path{walkMean}, \path{sum_cons_eq}, \path{walkMean_succ}, \path{sum_stepWeight_smul}, \path{walkMean_succ_eq}, \path{walkMean_const}, \path{walkMean_sub}, \path{walkMean_smul}, \path{walkMean_mul_left}, \path{walkMean_mono}, \path{map_real_smul}, \path{walkMean_apply}, \path{walkMean_re_inner}, \path{walkMean_indicator}, \path{stepElement}, \path{walk}, \path{prefixWalk}, \path{suffixWalk}, \path{walk_succ}, \path{prefixWalk_zero}, \path{prefixWalk_succ}, \path{suffixWalk_zero}, \path{suffixWalk_succ}, \path{walk_eq_prefixWalk_mul}, \path{prefixWalk_congr}, in \path{B0088/Importance/Walk.lean}
\item[\cref{lem:nearest}] \path{nearestSign}, \path{norm_map_sub_eq}, \path{rademacher_mul_nearestSign}, \path{neg_one_le_rademacher_mul_nearestSign}, \path{indicator_le_four_mul}, in \path{B0088/Importance/Walk.lean}
\item[\cref{prop:advantage}] \path{stepSignCorrelation}, \path{walkMean_stepSignCorrelation_ge}, in \path{B0088/Importance/Walk.lean}
\item[\cref{prop:sorted}] \path{total_importance_le_of_antitone}, in \path{B0088/Importance/Main.lean}
\item[\cref{cor:leverages}] \path{total_importance_le}, \path{cor_important_generators}, \path{cayley_total_importance}, \path{cayley_total_leverage}, \path{sum_iSup_le}, \path{regularIsometry}, \path{regularIsometry_apply}, \path{regularRepresentation}, \path{norm_sq_regularRepresentation}, \path{quadratic_cayleyLaplacian}, \path{quadratic_cayleySum}, \path{thm_total_importance}, in \path{P0035/Importance.lean}, \path{P0035/Representations.lean}, \path{P0035/Theorems.lean}
\item[\cref{cor:hypercube}] \path{total_importance_hypercube}, \path{total_importance_constant}, \path{norm_sq_hypercube}, \path{hypercubeGenerator}, \path{hypercubeCharacter}, \path{regularRepresentation}, \path{norm_sq_regularRepresentation}, in \path{P0035/Importance.lean}, \path{P0035/Representations.lean}
\item[\cref{def:connectivity}] \path{matchingLaplacian}, \path{connectivityParameter}, \path{connectivityThresholdConstant}, \path{connectivityParameter_le}, \path{one_le_connectivityParameter}, \path{two_smul_matchingLaplacian}, in \path{B0088/Statements/Main.lean}, \path{P0035/Corollaries.lean}, \path{P0035/Matching.lean}
\item[\cref{prop:diagonal}] \path{diagonalFamily}, \path{sub_diagonalFamily_eq}, \path{connectivityParameter_diagonalFamily}, \path{sum_boole_le_fin}, \path{card_support_ge_diagonalFamily}, \path{connectivityParameter}, in \path{P0035/Diagonal.lean}, \path{B0088/Statements/Main.lean}
\item[\cref{def:matching}] \path{blockPairing}, \path{blockInvolution}, \path{matchingFamily}, in \path{B0088/Matching/Main.lean}
\item[\cref{cor:matching-diagonal}] \path{matchingFamily_orthogonal_diagonal}, \path{blockSplit}, \path{walsh}, \path{walshBlock}, \path{walshMatrix}, \path{walshEigenvalue}, \path{walsh_orthogonal}, \path{walsh_orthogonal'}, \path{walsh_flip_low}, \path{walsh_flip_high}, \path{walshBlock_transpose_mul}, \path{walshBlock_mul_transpose}, \path{walshMatrix_apply}, \path{walshMatrix_transpose_mul}, \path{walshMatrix_mul_transpose}, \path{blockPairing_mod}, \path{walshMatrix_sub}, \path{walshEigenvalue_cases}, \path{matchingFamily_mul_walshMatrix}, \path{blockPairing}, \path{blockPairing_spec}, \path{blockPairing_involutive}, \path{blockPairing_ne}, \path{blockPairing_lt}, \path{blockPairing_comm}, \path{blockPairing_middle}, \path{blockInvolution}, \path{blockInvolution_involutive}, \path{matchingFamily}, \path{matchingLaplacian_mulVec}, \path{quadratic_matchingLaplacian}, \path{isHermitian_matchingLaplacian}, \path{posSemidef_matchingLaplacian}, \path{matchingLaplacian_mul_comm}, \path{quadratic_matchingFamily}, \path{isHermitian_matchingFamily}, \path{posSemidef_matchingFamily}, in \path{P0035/Walsh.lean}, \path{B0088/Matching/Main.lean}
\item[\cref{prop:connectivity}] \path{cor_connectivity_threshold}, \path{connectivityParameter_matchingFamily_eq}, \path{three_le_connectivityParameter}, \path{connectivityThresholdConstant_mem_Ioc}, \path{connectivityParameter_matchingFamily}, \path{card_support_ge}, \path{posSemidef_of_lt_of_lt}, \path{quadratic_sum_smul}, \path{quadratic_sum}, \path{not_posSemidef_sub_smul}, \path{blockSignHalf}, \path{blockSignParity}, \path{blockVectorHalf}, \path{blockVectorParity}, \path{blockWeight}, \path{sq_sub_blockSignHalf}, \path{sq_sub_blockSignParity}, \path{sq_sub_blockVectorHalf}, \path{sq_sub_blockVectorParity}, \path{blockWeight_pos}, \path{quadratic_blockVectorHalf}, \path{quadratic_blockVectorParity}, \path{sum_range_ite_lt}, \path{sum_ite_lt}, in \path{P0035/Matching.lean}, \path{B0088/Matching/Main.lean}
\end{itemize}
\end{small}

\end{document}